\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz,needspace}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=magenta]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\definecolor{sea}{RGB}{0,112,112}
\definecolor{berry}{RGB}{162,23,92}
\definecolor{night}{RGB}{40,67,145}
\definecolor{gold}{RGB}{176,89,20}
\title{Scattering in a transonic rubidium gas}
\author{Teo 2.2 and ChatGPT 6.3}
\date{}

\begin{document}
\maketitle
\setlength{\abovedisplayskip}{7.5pt plus 3pt minus 3pt}
\setlength{\belowdisplayskip}{7.5pt plus 3pt minus 3pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}
\begin{abstract}
We study sound scattering at a sonic point in a rubidium gas. At a subsonic end Mach number of $1/2$ the frozen mean field law predicts $1.32\%$ reflection at zero frequency. Correlations in a tight tube lower this to $0.96\%$, while transverse expansion in a broad guide raises it to $2.20\%$. We recover the sonic gradient $G$ from reflected power under a density restriction, with optimal stability exponent $1/2$ on bounded monotone classes. Without the restriction every $G>0$ can give the same $3$ spectra. Reversing a traveling potential gives a power ratio tending to $e^{-2\pi\omega/G}$. Including the work of the drive cancels every algebraic correction. We estimate the required atom flux.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Send a sound wave with the current through a rubidium guide. The gas flows from right to left, slowly at first and then faster than sound. In a one-dimensional model the fast transmitted wave carries about $4\%$ more power than we sent in at low frequency. Where does this power come from? Can the reflected wave tell us if the cloud expands sideways?

Write $c$ for the sound speed in the gas and $u$ for the speed of the flow. Our coordinate $X$ increases against the current. We place the sonic point at $0$ and assume
$$c-u=GX+O(X^2),\qquad G>0$$
so $G$ is the rate at which a sound ray trying to travel upstream separates from the sonic point.

The sound speed at the crossing is about $0.4$ mm/s in our broad guide and $1.9$ mm/s in our tightly confined tube.

\vfill
\noindent\begin{minipage}[b]{\textwidth}
\footnotesize
\raggedright
\setlength{\parskip}{0pt}
\rule{.28\textwidth}{.4pt}\par
\smallskip
\textit{2020 Mathematics Subject Classification.} 35Q35, 35P25, 35R30, 82B23.\\
\textit{Key words and phrases.} Lieb-Liniger gas, rubidium, scattering, acoustic horizon, inverse problem.
\end{minipage}

\Needspace{10\baselineskip}
We use the linearized Euler equations with the repulsive Lieb-Liniger law at zero temperature. The stationary flow is smooth, with a single crossing, and constant outside a compact set. In the incident wave experiment we use bounded density and velocity perturbations at the crossing. Write $r(\omega)$ for the reflection amplitude at angular frequency $\omega$, normalized so that $|r|^2$ is the reflected power fraction. The transmitted waves both travel to the left. The slower one has negative energy. With the fast and slow amplitudes denoted by $d,e$ the balance reads
$$|r|^2+|d|^2-|e|^2=1$$
in units of incident power. The negative energy of the slow wave accounts for the excess in the other $2$ channels. Scattering of this kind has been measured in water by Euv\'e et al. \cite{E}.

For a subsonic end Mach number $1/2$, the frozen mean field prediction for reflection at zero frequency is $1.32\%$. In a tight rubidium tube one-dimensional correlations bring it down to $0.96\%$. In a broad guide with an adjustable transverse state the radial Gross-Pitaevskii equation gives $2.20\%$. We prove that the directions of these shifts are independent of the guide shape. The sign follows from the density dependence of $c^2/n$.

\begin{samepage}
\begin{introthm}
Suppose the density on the right never exceeds its end value. Then
$$\frac1\pi\int_0^\infty\frac{|r(\omega)|^2}{1-|r(\omega)|^2}\cos(\omega s)\,d\omega
=A e^{-Gs}+O(e^{-2Gs})$$
as $s\to+\infty$, with $A>0$. On monotone guides with fixed gas parameters and end states, fixed bounds on the transition length and the first $2$ density derivatives, and $G$ in a compact subinterval of $(0,\infty)$, recovery of $G$ has in general the optimal uniform exponent $1/2$ in the $L^1$ error of the reflected power fraction.
\end{introthm}
\end{samepage}

The density can oscillate. Its lower bound on the right is automatic since the gas there is subsonic. An excursion above the end value can hide the gradient.

\begin{samepage}
\begin{introthm}
At fixed coupling and current there exist common end states and $3$ power spectra realized for every $G>0$. The complex reflection amplitude $r$ on any open frequency interval determines $G$. Given the atomic mass and the subsonic end speeds, it also determines the coupling, the current and the subsonic profile. Adding $e/d$ recovers the supersonic profile.
\end{introthm}
\end{samepage}

Albuquerque, V\"olkel, Kokkotas and Bezerra \cite{AV} use transmission and reflection for semiclassical reconstruction of effective potentials with resonant tunneling. Here we recover the gas itself, using an exact first order system on each side.

There is a second reason to look for $G$. The calculation of Hawking \cite{H} and the sonic analogy of Unruh \cite{U} single out the factor $e^{-2\pi\omega/G}$. The local action between the particle and hole turns of the signed Lieb dispersion at a simple analytic crossing is
$$\mathcal A(\varepsilon)=\frac{\pi\varepsilon}{G}+O(\varepsilon^2)$$
by \cite{III}. Putting $\varepsilon=\hbar\omega$ in the leading term of $2\mathcal A/\hbar$ gives the exponent. To obtain a ratio of powers one needs a propagation law and an experiment.

Suppose we can make a weak ripple travel along the guide, first against the current and then with it. With no incident sound use a potential per unit mass
$$\chi(X)\cos(\sigma kX-\omega t),\qquad \sigma=\pm1$$
with $k,\omega>0$ and a smooth real envelope of compact support, $\chi(0)\ne0$. Let $P_\sigma$ be the mean outgoing acoustic power on the right, to second order in the driving amplitude. Divide the total signed outgoing power by $P_\sigma$ to obtain $Z_\sigma$. Thus the fast power on the left is added to $P_\sigma$ and the slow power subtracted before dividing.

We first keep the envelope and frequency fixed. For a fixed gas the limit $k\to\infty$ then goes beyond the acoustic range of the Euler equations.

\begin{samepage}
\begin{introthm}
For the regular driven solution, at fixed $\omega>0$, we have
$$\log\frac{P_-}{P_+}=-\frac{2\pi\omega}G+\frac{\eta_1}k+O(k^{-3}),\qquad
 -\frac{Z_+}{Z_-}=e^{-2\pi\omega/G}+O(k^{-j})$$
for every $j\ge1$. With the atomic mass, the quadratic and cubic coefficients of the static barrier and the envelope known, the $2$ numbers $G,\eta_1$ determine the coupling and current.
\end{introthm}
\end{samepage}

The second formula removes every algebraic correction in the first. The ordinary power ratio has the advantage of requiring only one detector. The signed ratio can be read at both ends or from the work of the drive and the upstream density. The latter avoids separating $2$ transmitted waves of nearly equal wave numbers. Both comparisons use an applied force and can be made with regular fields. The Fourier integral giving the exponential also occurs in the calculation of Alsing and Milonni \cite{AM} for accelerated observers. A classical power spectrum with a Planck factor was obtained by Sakagami and Ohashi \cite{SO} by projecting a wave at a sonic horizon. Stimulated wave conversion has also been measured with surface waves by Weinfurtner et al. \cite{W}. Here a single spatially distributed force can be reversed while keeping the frequency positive. The outgoing powers of a driven gas by themselves give no evidence of spontaneous emission.

Stretching both the guide and the envelope by $\ell$ and dividing $k,\omega$ by $\ell$ preserves the acoustic powers. Thus the large parameter $k$ can count oscillations on the scale of the guide while the physical wave number $k/\ell$ goes to zero. We also examine a model which keeps the signed momentum dependence at the crossing and linearizes the variation in position. In this model the ratio for the sum of the $2$ powers at the right end survives for $k/\ell\to0$ even when $k^2/\ell$ grows without bound. Looking at just one component near destructive interference can give a different answer. This example makes the choice of evolution and observable explicit.

The paper is organized as follows. Sections 1-3 describe the flow and the scattering of one wave. Section 4 compares sound laws for rubidium. Sections 5-7 deal with the gradient, the integrated powers and the inverse problem. Sections 8-10 treat the driven gas and the measurements at the $2$ ends. Section 11 examines the signed dispersion. Section 12 compares power, work and atom flux in the $2$ rubidium regimes.

\medskip
\noindent\textit{Acknowledgments.} We thank Claude for $3$ detailed reports, independent calculations of the scattering, the transverse width and the work of the drive, references on inverse scattering and the suggestion to compare the broad rubidium guide with a tube of an optical lattice.

\section{The crossing}

We consider atoms of mass $m$ on the line, with repulsive contact coupling $g>0$. The ground state energy per length of Lieb and Liniger \cite{LL} gives a chemical potential $\mu(n)$ by differentiation in the line density $n$. Define
$$c^2=\frac{n\mu'(n)}m,\qquad \alpha=\frac{d\log c}{d\log n},\qquad
\gamma=\frac{mg}{\hbar^2 n}$$
at fixed coupling. By scaling $c=(g/\hbar)\mathcal C(\gamma)$, where $\mathcal C$ is universal. We use the sound law of \cite{I}. The analytic function $\alpha$ decreases with strictly negative derivative from $1$ to $1/2$ as $n$ increases from zero to infinity. Equivalently $\alpha$ is a strictly increasing function of $\gamma$ with positive derivative. This is the input from the earlier finite interval certificate.

For clarity one can evaluate $\mathcal C$ directly. In units $\hbar=m=g=1$ solve
$$Z(s)=1+\int_{-Q}^Q\frac{Z(y)}{\pi(1+(s-y)^2)}\,dy,\qquad
n=\frac1{2\pi}\int_{-Q}^Q Z(y)\,dy$$
with occupied endpoint $Q>0$. Then $c=\pi n/Z(Q)^2$ and $\gamma=1/n$ by \cite{III}. In physical units the corresponding identity reads $Z(Q)^2=\pi\hbar n/(mc)$.

We work in the Euler description with one occupied interval at each point. For its relation to generalized hydrodynamics at zero temperature before shocks see Doyon, Dubail, Konik and Yoshimura \cite{DDKY}. Our equations for density and signed velocity are
$$n_t+(nv)_X=0,\qquad v_t+\left(\frac{v^2}2+\frac{\mu(n)+V}{m}\right)_X=0$$
with a prescribed static potential $V$. Fix a smooth stationary solution with $v=-u<0$. Thus $nu=J>0$ and $\mu(n)+mu^2/2+V$ is constant. Put
$$w=v+c,\qquad z=v-c,\qquad q=\sqrt{n/c},\qquad l=q'/q$$
where primes on functions of position denote $X$ derivatives. We assume $w$ has its only zero at $0$, with $G=w'(0)>0$, and the gas is constant outside a compact set. Thus $X>0$ is subsonic. Write $h$ for evaluation at the sonic point and $\infty$ for the constant subsonic end.

\begin{samepage}
\begin{prop}\label{gradient}
Suppose the potential drop is $V(0)-V(X)=a_0X^2+a_1X^3+O(X^4)$. Then
$$G^2=\frac{a_0(1+\alpha_h)}m,\qquad
\frac{w''(0)}{2G}-l(0)=\frac{a_1}{2a_0}
 -\frac{G}{c_h}\frac{2(1-\alpha_h^2)-\dot\alpha_h}{3(1+\alpha_h)^2}$$
where the dot is differentiation in $\log n$ at fixed coupling.
\end{prop}
\end{samepage}

\begin{proof}
Write $r=\log(n/n_h)$ and abbreviate $\alpha_h,\dot\alpha_h$ by $\alpha,\dot\alpha$ in this proof. Since $u=c_he^{-r}$ and $d\mu/dr=mc^2$, we have
$$\begin{aligned}
 w/c_h&=(1+\alpha)r+\tfrac12(\alpha^2+\dot\alpha-1)r^2+O(r^3)\\
 \frac{V(0)-V(X)}{mc_h^2}&=(1+\alpha)r^2+\tfrac13(2\alpha^2+\dot\alpha-2)r^3+O(r^4)
\end{aligned}$$
by Taylor expansion. Put $r=r_1X+r_2X^2+O(X^3)$. We obtain $G=c_h(1+\alpha)r_1$ and $a_0=mc_h^2(1+\alpha)r_1^2$, giving the first formula. Also
$$\frac{a_1}{2a_0}=\frac{r_2}{r_1}+\frac{2\alpha^2+\dot\alpha-2}{6(1+\alpha)}r_1,\qquad
 l(0)=\frac{1-\alpha}{2}r_1$$
by the cubic term and the definition of $q$. Subtracting these expressions from $w''(0)/(2G)$ gives the second formula.
\end{proof}

The first identity is the gradient formula in \cite{III}. The second separates the asymmetry of the potential from the effect of the sound law. In particular $w''(0)/(2G)-l(0)<0$ at an even barrier for every finite positive coupling.

Let us fix a physical example. We take $^{87}{\rm Rb}$ and use the nominal calibration of \cite{III}. For the mass, the transverse trap frequency and the three-dimensional scattering length we take
$$m=1.44316\cdot10^{-25}\ {\rm kg},\qquad f_\perp=140\ {\rm Hz},\qquad a_s=5.3\ {\rm nm}$$
using the frequency of Steinhauer \cite{Ste} and the scattering length used by Fang, Johnson, Roscilde and Bouchoule \cite{Fang}. We freeze the transverse mode and use the leading coupling of Olshanii \cite{Ol}. With $h=2\pi\hbar$ the velocity and length units of the gas are
$$v_g=\frac g\hbar=4\pi f_\perp a_s\simeq9.32425\cdot10^{-6}\ {\rm m/s},
\qquad \ell_g=\frac{\hbar}{mv_g}\simeq78.370\ \mu{\rm m}$$
respectively. We use $h$ as a subscript for the sonic point, independently of Planck's constant.

The inside fit in \cite{Ste} gives $u_L=1.02$ mm/s and $c_L=0.25$ mm/s in the frame of the step. These are parameters of a Doppler shifted Bogoliubov fit. We use them to specify a uniform supersonic state, solving for $n_L$ from $c_L$ and setting $J=n_L u_L$. Thus $J\simeq9412.02$ atoms per second. We prescribe the Mach number $M_R=u_R/c_R=1/2$ at the subsonic end. The outside fit in \cite{Ste} gives $0.24/0.57\simeq0.421$ instead. Its speeds imply a different current at this coupling \cite{III}. We use the inside fit alone.

For the sonic and right states solve $nc=J$ and $nc=2J$, respectively. The occupied endpoints $Q$ in Table~1 are dimensionless. The units of $n$ are atoms per micrometer and both speeds are in mm/s.

\begin{center}\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|rrrrrr|}
\hline
State&$Q$&$n$&$u$&$c$&$10^3\gamma$&$\alpha$\\
\hline
$L$&$52.68473$&$9.22747$&$1.020000$&$0.250000$&$1.38283$&$0.501488$\\
$h$&$84.73588$&$23.54330$&$0.399775$&$0.399775$&$0.54198$&$0.500930$\\
$R$&$107.01477$&$37.36311$&$0.251907$&$0.503813$&$0.34151$&$0.500737$\\
\hline
\end{tabular}\par\smallskip
\small Table~1. A fixed current in a one-dimensional rubidium guide.
\end{minipage}\end{center}

The program \texttt{rubidium.py} uses Gauss-Legendre quadrature on $[-Q,Q]$, separating the even and odd equations by reflection. It dresses the constant and the rapidity, and uses the endpoint resolvent for $\alpha$ as in \cite{III}. Increasing the order from $1536$ to $2048$ changes the state data by less than $3\cdot10^{-11}$ in relative value. The digits describe the numerical solution at the prescribed inputs. In particular they give no additional precision to the fitted speeds.

A rubidium tube at $42$ kHz with $Q_h=1$ has $\gamma_h\simeq1.7254$, compared with $0.0005420$ here. The interaction parameter is dimensionless. A change of units alone cannot connect these states.

\section{Sound modes and transmission}

Add a potential per unit mass $Re(F(X)e^{-i\omega t})$ with smooth compactly supported complex amplitude $F$ and $\omega>0$. All waves below have this time convention. Let $\delta n,\delta v$ be their complex amplitudes in density and velocity. The perturbations of current and of the Bernoulli expression without the drive are
$$I=v\delta n+n\delta v,\qquad \mathcal B =v\delta v+\frac{c^2}n\delta n$$
so the linearized equations are $I'=i\omega\delta n$ and $\mathcal B '=i\omega\delta v-F'$. It is convenient to take a sum and a difference.

\begin{samepage}
\begin{lem}\label{modes}
The variables $U_\pm=(q\mathcal B \pm I/q)/2$ obey
$$U_+'=\frac{i\omega}{w}U_++lU_--\frac q2 F',\qquad
 U_-'=\frac{i\omega}{z}U_-+lU_+-\frac q2 F'$$
off the sonic point. The mean flux of the quadratic acoustic energy is
$$P=\frac m2 Re(\mathcal B \bar I)=\frac m2(|U_+|^2-|U_-|^2)$$
and is constant wherever the drive vanishes.
\end{lem}
\end{samepage}

\begin{proof}
Use $U_\pm=q(v\pm c)(\delta v\pm c\delta n/n)/2$ in the differentiated definitions. For the energy calculation use real perturbations before taking the time average. The quadratic energy per length is
$$\frac m2\left(n(\delta v)^2+2v\delta n\delta v+\frac{c^2}n(\delta n)^2\right)$$
with derivatives $mI,m\mathcal B$ in $\delta v,\delta n$ respectively. Its time derivative is $-m(\mathcal B I)'-mI\partial_X Re(F e^{-i\omega t})$. Taking the mean of the flux $m\mathcal B I$ gives the formula.
\end{proof}

On the constant subsonic end the $+$ wave travels out and the $-$ wave travels in. On the supersonic side both velocities are negative. We select a solution with bounded physical perturbations at the sonic point. This condition excludes a wave injected from the horizon.

\begin{samepage}
\begin{lem}\label{regular}
For every prescribed $U_-(0)$ there is exactly one local solution with bounded $\delta n,\delta v$. It is smooth through $0$ and $U_+(0)=0$. For $F=0$ denote the solution with $U_-(0)=1$ by $R$. We have
$$R_+'(0)=\frac{l(0)}{1-i\nu},\qquad R_-'(0)=\frac{i\omega}{z(0)},\qquad \nu=\omega/G$$
at the crossing.
\end{lem}
\end{samepage}

\begin{proof}
Set $\mathsf A_0={\rm diag}(i\nu,0)$. The system has the form $U'=\mathsf A_0 U/X+C(X)U+f(X)$ with $C,f$ smooth since $1/w-1/(GX)$ extends smoothly. Bounded physical perturbations imply $U_+=O(X)$ and $U_-$ has a limit by its equation. In a solution through the crossing this limit is common, since the current and Bernoulli equations allow no jumps. Integrating gives
$$U(X)=U(0)+X\int_0^1 t^{-\mathsf A_0}\big[C(tX)U(tX)+f(tX)\big]\,dt$$
on either side, with the same initial value. The matrix $t^{-\mathsf A_0}$ is unitary. On a sufficiently short interval this equation is a contraction in the uniform norm. Its iterates starting from $U(0)$ converge with every fixed number of derivatives. Indeed the highest derivative has the same contraction bound with an extra $t^j$ for order $j$, and the lower derivatives converge by induction. This also proves smooth dependence on $\nu$ on compact real intervals since powers of $\log t$ are integrable.

The first component vanishes smoothly at zero, so division by $w$ gives bounded smooth perturbations. Taking the limits in the homogeneous equations gives the derivatives stated above.
\end{proof}

For the homogeneous system there is also a mode with first component $X^{i\nu}(1+O(X))$ on the exterior. It can be obtained by the same construction after removing $X^{i\nu}$ and interchanging the roles of the components. The corresponding physical fields grow like $1/X$. Neither of the regular forced solutions uses this mode as an extra incoming wave.

An outgoing wave can be partly reflected before it reaches the detector. This effect is usually expressed by the gray-body factor, studied for one-dimensional condensates by Anderson, Balbinot, Fabbri and Parentani \cite{ABFP}. Here the density and sound speed both vary. We compute the factor for the Euler system and give an extremal property for a monotone gas.

For $X>0$ take real phases $s_\pm$ with
$$s_+'=1/w,\qquad s_-'=1/z,\qquad s_+-G^{-1}\log X\to0,\qquad s_-\to0$$
at zero, using a fixed unit of length for $X$. Put $A_\pm=e^{-i\omega s_\pm}U_\pm$. For $F=0$ the equations become
$$A_+'=l e^{-i\omega p} A_-,\qquad A_-'=l e^{i\omega p} A_+,\qquad p=s_+-s_-$$
with $p'>0$. The coefficient matrix has integrable norm $|l|$ on $(0,\infty)$. Thus $A$ has limits at both ends, with arbitrary initial value at zero by iteration. Write $A(\infty)=T A(0)$.

\begin{samepage}
\begin{prop}\label{transfer}
The matrix $T$ has determinant $1$ and preserves $|A_+|^2-|A_-|^2$. The power transmission from the horizon to the exterior in the absence of an incoming wave is
$$\mathcal T(\omega)=\frac1{|T_{22}|^2},\qquad
\mathcal T(0)=\frac{4q_h^2 q_\infty^2}{(q_h^2+q_\infty^2)^2}$$
with the value at zero defined by continuity. If the exterior density increases monotonically then $\mathcal T(0)<\mathcal T(\omega)\le1$ at every $\omega>0$.
\end{prop}
\end{samepage}

\begin{proof}
Use zero trace and Lemma \ref{modes}. In particular $|T_{22}|^2=1+|T_{12}|^2$ and $A_-(\infty)=0$ gives $A_+(\infty)=A_+(0)/T_{22}$ by elimination. At zero frequency the matrices commute, so $T_{22}(0)=\cosh\Lambda$ with $\Lambda=\int_0^\infty l\,dX=\log(q_\infty/q_h)$. Dominated convergence applies to the series since the term of order $r$ has modulus at most $\|l\|_1^r/r!$.

For increasing density we have $l=(1-\alpha)n'/(2n)\ge0$. Every term of the series for $T_{22}$ is bounded in modulus by its value at zero. Already the term of order $2$,
$$\int_{0<X<Y}l(X)l(Y)e^{i\omega(p(Y)-p(X))}\,dX\,dY$$
has strictly smaller modulus at nonzero frequency by variation of the phase on an open set with positive weight. Such a set exists since $n'(0)>0$. Thus $|T_{22}(\omega)|<\cosh\Lambda$ as claimed.
\end{proof}

This is a transfer matrix bound of the type considered by Visser \cite{Vis}. Without monotonicity the same proof gives $\mathcal T(\omega)\ge1/\cosh^2\|l\|_1$. For the regular solution $R$ of Lemma \ref{regular} we have $A(0)=(0,1)^t$ and hence $|R_-|^2=1/\mathcal T(\omega)$ on the constant exterior end.

There is a useful way to read the zero frequency formula. Write $S=mg^2/\hbar^2$, $j=\hbar J/S$ and $M=u_\infty/c_\infty\in(0,1)$. The following result uses the coupling dependence of the sound law.

\begin{samepage}
\begin{thm}\label{filter}
At fixed $M$, the map $j\mapsto\mathcal T(0)$ is a decreasing real analytic diffeomorphism of the positive axis onto
$$\left(\frac{4M^{1/3}}{(1+M^{1/3})^2},1\right)$$
independently of the shape of the exterior.
\end{thm}
\end{samepage}

\begin{proof}
Use units $\hbar=m=g=1$ and the increasing coordinate $h_0=nc$. Write $f(h_0)=\log q$. At the horizon $h_0=j$ and at infinity $h_0=j/M$. Now
$$\frac{df}{d\log h_0}=\frac{1-\alpha}{2(1+\alpha)}$$
increases strictly from $0$ to $1/6$ by the sound law. Hence $\Lambda=f(j/M)-f(j)$ has strictly positive derivative. Integrating over the fixed logarithmic length $\log(1/M)$ gives the limits $0$ and $\log(1/M)/6$. Proposition \ref{transfer} gives the assertion.
\end{proof}

\section{One incident wave}

Send sound with the current from the subsonic end and listen on both sides of the crossing. There are $3$ outgoing waves. Euv\'e et al.\ \cite{E} studied this experiment with surface waves. In their shallow water equations $n$ is the depth and $c^2$ is proportional to $n$. Thus $q$ is proportional to $\sqrt c$ and $l=c'/(2c)$, giving the coupling in their amplitude equations after reversal of the spatial axis.

Write $s=R,L$ for the right and left ends. Use the phases of Section 2 on both sides with $s_+-G^{-1}\log|X|\to0$ and $s_-\to0$ at the crossing. Since
$$p=s_+-s_-,\qquad p'=\frac1w-\frac1z=\frac{2c}{c^2-u^2}$$
the sign of $p'$ is that of $X$. On either side $p$ increases from $-\infty$ at the sonic point to $+\infty$ at each constant end. Use $p$ as coordinate and put
$$\lambda_s(p)=\frac{l(X)}{p'(X)}=\frac{d\log q}{dp},\qquad
\Lambda_s=\int_{\mathbb R}\lambda_s(p)\,dp=\log\frac{q_s}{q_h}$$
where $q_s$ is the constant end value. Since $nc$ and $q$ increase strictly with $n$, we have $\Lambda_L<0<\Lambda_R$ regardless of monotonicity in $X$.

\begin{samepage}
\begin{lem}\label{tails}
The functions $\lambda_s$ are smooth, vanish for all sufficiently large $p$ and satisfy, as $p\to-\infty$,
$$\lambda_s(p)=\kappa_s e^{Gp}+O(e^{2Gp}),\qquad
\kappa_R=-\kappa_L=G l(0)=\frac{(1-\alpha_h)G^2}{2(1+\alpha_h)c_h}>0$$
with the same order of the remainder after any fixed number of $p$ derivatives.
\end{lem}
\end{samepage}

\begin{proof}
The difference $b_0=p-G^{-1}\log|X|$ extends smoothly through zero with $b_0(0)=0$, since its derivative $1/w-1/(GX)-1/z$ does. Thus
$$Y=\operatorname{sgn}(X)e^{Gp}=X e^{Gb_0(X)}$$
is a smooth coordinate with derivative $1$ at zero. In this coordinate $\lambda_s=GY\,d\log q/dY$ is $G l(0)Y$ plus $Y^2$ times a smooth function. Applying $GY\,d/dY$ preserves the remainder order. Finally $G=(1+\alpha_h)c_h n'(0)/n_h$ and $2l(0)=(1-\alpha_h)n'(0)/n_h$.
\end{proof}

For $F=0$ we now have on each copy of the real line
$$\frac{dA}{dp}=\lambda_s(p)
\begin{pmatrix}0&e^{-i\omega p}\\ e^{i\omega p}&0\end{pmatrix}A$$
as a consequence of the phase equations. Denote the transfer from $p=-\infty$ to $p=+\infty$ by $T_s$, so $T_R=T$. For real $\omega$ the system is unchanged by conjugating and interchanging the components. Thus, by Proposition \ref{transfer} on each side,
$$T_s=\begin{pmatrix}\bar a_s&b_s\\ \bar b_s&a_s\end{pmatrix},\qquad
|a_s|^2-|b_s|^2=1$$
with the phases normalized at zero.

First allow data on the punctured line. Require a common limit $h_*$ for $U_-$ at zero, so that its equation has no jump mass. In the $X$ coordinate write
$$A(0^+)=(B_R,h_*)^t,\quad A(0^-)=(B_L,h_*)^t,\quad
A(+\infty)=(O,f)^t,\quad A(-\infty)=(N,D)^t$$
where $f$ is the incident amplitude. The left outgoing wave $N$ has negative energy. Indeed its velocity $w$ is negative and its energy flux is positive, so its mean energy density $m|N|^2/(2w)$ is negative. The amplitudes $B_R,B_L$ are the respective coefficients of $|X|^{i\nu}$ in $U_+$ at the sonic point. Both vanish for regular fields by Lemma \ref{regular}.

\begin{samepage}
\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small,line cap=round]
\fill[berry!5] (-7,0) rectangle (0,2.4);
\fill[sea!5] (0,0) rectangle (7,2.4);
\draw[black!20] (-7,0) rectangle (7,2.4);
\draw[black!55,dashed] (0,0)--(0,2.4);
\node at (-3.5,2.05) {Supersonic \ $L$};
\node at (3.5,2.05) {Subsonic \ $R$};
\node[fill=white,inner sep=2pt] at (0,2.05) {$X=0$};
\draw[->,berry,line width=1.15pt] (-4.2,1.22)--(-6.55,1.22) node[above,midway] {$N$};
\draw[->,sea,line width=1.15pt] (4.2,1.22)--(6.55,1.22) node[above,midway] {$O$};
\draw[->,berry,dashed,line width=1pt] (-.15,1.22)--(-2.45,1.22) node[above,midway] {$B_L$};
\draw[->,sea,dashed,line width=1pt] (.15,1.22)--(2.45,1.22) node[above,midway] {$B_R$};
\draw[->,night,line width=1.15pt] (6.55,.33)--(4.2,.33) node[above,midway] {$f$};
\draw[->,night,line width=1.15pt] (-4.2,.33)--(-6.55,.33) node[above,midway] {$D$};
\draw[->,night,line width=1.15pt] (1.35,.33)--(-1.35,.33) node[above,midway,fill=white,inner sep=1.5pt,yshift=2pt] {$h_*$};
\end{tikzpicture}

{\small Figure 1. Directions of propagation. The dashed arrows are absent for regular fields.}
\end{minipage}\end{center}
\end{samepage}

\begin{samepage}
\begin{thm}\label{three}
The scattering map $\mathsf S:(f,B_R,B_L)^t\mapsto(O,D,N)^t$ preserves the Hermitian form with matrix $\operatorname{diag}(1,1,-1)$. It is given by
$$h_*=\frac{f-\bar b_R B_R}{a_R},\qquad O=\frac{b_R f+B_R}{a_R},\qquad
D=a_L h_*+\bar b_L B_L,\qquad N=b_L h_*+\bar a_L B_L$$
where $h_*$ is the coefficient of the regular solution. For a unit incident wave with regular fields the outgoing amplitudes are
$$(r,d,e)=\frac1{a_R}(b_R,a_L,b_L),\qquad |r|^2+|d|^2-|e|^2=1$$
with $r$ the reflection amplitude and $d,e$ the fast and slow transmission amplitudes.
\end{thm}
\end{samepage}

\begin{proof}
Solve the second row on the right for $h_*$, using $|a_R|\ge1$. The first row simplifies by the determinant identity and the $2$ rows on the left give $N,D$. Subtract
$$|N|^2-|D|^2=|B_L|^2-|h_*|^2$$
from $|O|^2-|f|^2=|B_R|^2-|h_*|^2$ to obtain the asserted conservation law. The regular solution with $U_-(0)=h_*$ has $B_R=B_L=0$ and is unique by Lemma \ref{regular}. Take $f=1$.
\end{proof}

Thus one experiment gives separate data on the $2$ halves. From powers alone we find
$$H_R=|a_R|^2=\frac1{1-|r|^2},\qquad
H_L=|a_L|^2=\frac{|d|^2}{1-|r|^2}$$
and with phases referred to the above coordinates, the $2$ complex ratios are
$$r=\frac{b_R}{a_R},\qquad \frac ed=\frac{b_L}{a_L}$$
since $a_L$ never vanishes. At zero frequency the matrices commute, so $(a_s,b_s)=(\cosh\Lambda_s,\sinh\Lambda_s)$. Writing $x_s=u_s c_s/c_h^2=q_h^2/q_s^2$ by constant current, we obtain
$$r(0)=\frac{1-x_R}{1+x_R},\qquad
d(0)=\frac{1+x_L}{1+x_R}\sqrt{\frac{x_R}{x_L}},\qquad
e(0)=\frac{1-x_L}{1+x_R}\sqrt{\frac{x_R}{x_L}}$$
which are the smooth limits of the low frequency Bogoliubov coefficients $R,\widetilde T,B$ of Coutant and Weinfurtner \cite{CW}, as their effective velocity tends to $c_h$.

\begin{samepage}
\begin{prop}\label{gain}
Put $M_s=u_s/c_s$. There is gain $|d(0)|^2>1$ exactly when $-\Lambda_L>\Lambda_R$. This is impossible if $M_R M_L\le1$. For $M_R=1/2$ and $M_L=5/2$ there is no gain at small $j$ and there is gain at large $j$.
\end{prop}
\end{samepage}

\begin{proof}
We have $d(0)=\cosh\Lambda_L/\cosh\Lambda_R$. In the notation $f(h_0)=\log q$ of Theorem \ref{filter}, the increments $-\Lambda_L,\Lambda_R$ are integrals of the strictly increasing positive slope $df/d\log h_0$ over adjacent intervals of lengths $\log M_L$ and $\log(1/M_R)$, respectively, meeting at $\log j$. Thus
$$\frac{-\Lambda_L}{\Lambda_R}<\frac{\log M_L}{\log(1/M_R)}$$
by strict increase. As $j\to\infty$ the slope tends to $1/6$ on both intervals, so the ratio tends to the right hand side.

At the other extreme use $\hbar=m=g=1$. The integral operator of Section 1 has uniform norm at most $2Q/\pi$. One iteration gives $Z(Q)=1+2Q/\pi+O(Q^2)$, hence $n=Q/\pi+O(Q^2)$ and $c=Q+O(Q^2)$. Since $q=Z(Q)/\sqrt\pi$ and $h_0=nc$, we have
$$f(h_0)=-\tfrac12\log\pi+2\sqrt{h_0/\pi}+O(h_0),\qquad
\lim_{j\downarrow0}\frac{-\Lambda_L}{\Lambda_R}
=\frac{1-1/\sqrt{M_L}}{1/\sqrt{M_R}-1}$$
which gives a limit below $1$ for the Mach numbers in the statement. In the large current limit the inequality is reversed since $\log(5/2)/\log 2>1$.
\end{proof}

In the weak coupling limit the coefficients of Coutant and Weinfurtner \cite{CW} give the threshold $M_L M_R=1$. The issue here is finite coupling. For the nominal rubidium states $M_R=1/2$ and $M_L=4.08$. Is the gain at these Mach numbers a consequence of the particular value of the current? The answer follows from a second estimate on the slope. We work in the natural gas units, using $x=nc$ and
$$\psi(x)=\frac{d\log q}{d\log x}=\frac{1-\alpha}{2(1+\alpha)}$$
as in the proof of Theorem \ref{filter}.

\begin{samepage}
\begin{thm}\label{allgain}
At every positive current and all fixed end Mach numbers $M_R<1<M_L$ we have
$$\frac{1-M_L^{-2/3}}{M_R^{-2/3}-1}
 <\frac{-\Lambda_L}{\Lambda_R}
 <\frac{\log M_L}{\log(1/M_R)}$$
for the zero frequency parameters. In particular, if $M_R>2^{-3/2}$, there is a unique $M_c>1$ giving $|d(0)|^2=1$ as $M_L$ varies at fixed $j,M_R$. It satisfies
$$\frac1{M_R}<M_c<(2-M_R^{-2/3})^{-3/2}$$
and there is gain exactly for $M_L>M_c$.
\end{thm}
\end{samepage}

\begin{proof}
Put $p_0=(1-\alpha)/2$. The endpoint estimate in \cite{III} says that $p_0/\sqrt x$ decreases. In the notation of the dressing equation this is the decrease of the opposite endpoint resolvent divided by $Z(Q)$, up to the factor $2\sqrt\pi$. Since $\psi=p_0/(2(1-p_0))$ and $0<p_0<1/4$, we obtain
$$\frac{d\log\psi}{d\log x}
 =\frac1{1-p_0}\frac{d\log p_0}{d\log x}
 \le\frac1{2(1-p_0)}<\frac23$$
so $\psi(x)/x^{2/3}$ decreases strictly. On $[j/M_L,j]$ bound $\psi(x)$ from below by $\psi(j)(x/j)^{2/3}$, and on $[j,j/M_R]$ bound it from above by the same function. Integrate with respect to $\log x$ and divide. This proves the first inequality. The second is the comparison in Proposition \ref{gain}.

As $M_L$ increases from $1$, the numerator $-\Lambda_L$ increases strictly from zero. At $M_L=1/M_R$ the ratio is less than $1$. At the proposed upper bound for $M_c$ it is greater than $1$. The last assertion now follows from Proposition \ref{gain}.
\end{proof}

For $M_R=1/2$ the upper bound is about $3.7732$. Thus the gain persists at $M_L=4.08$ for every $j>0$. Even allowing each inside speed to vary by $0.005$ mm/s in either direction gives $M_L\ge1.015/0.255>3.98$. This is a rounding test with $M_R$ fixed. The sign of the excess is robust in this test.

The right Mach number matters more here. At $M_L=4.08$ the sufficient condition for gain at every current reads $M_R\ge(2-M_L^{-2/3})^{-3/2}\simeq0.4903$. If we use the outside Mach number $0.24/0.57$ instead, the small current limit of $-\Lambda_L/\Lambda_R$ in Proposition \ref{gain} is about $0.9331$. Gain then disappears at sufficiently small current.

The size of the excess and the precision needed to infer the current are different matters. Let $\mathcal P(j)=|r(0)|^2$ at fixed $M_R$. Define the relative condition number $\mathcal K=d\log j/d\log\mathcal P$ of this inverse. It is positive by Theorem \ref{filter}.

\begin{samepage}
\begin{prop}\label{condition}
With $M_R$ fixed, put $a=\log(1/M_R)/6$. Then
$$\mathcal K=\frac{\sinh(2\Lambda_R)}{4(\psi(j/M_R)-\psi(j))}
 \sim\frac{9\pi\sinh(2a)}{2(1-M_R^{1/3})}\,j^{1/3}$$
as $j\to\infty$. For $M_R>2^{-3/2}$ the critical Mach number satisfies
$$M_c=\frac1{M_R}\left(1+\frac{M_R^{1/3}+M_R^{-1/3}-2}{\pi j^{1/3}}
 +o(j^{-1/3})\right)$$
in the same limit.
\end{prop}
\end{samepage}

\begin{proof}
Differentiate $\mathcal P=\tanh^2\Lambda_R$ using $d\Lambda_R/d\log j=\psi(j/M_R)-\psi(j)$. To estimate the difference use the large density expansion of \cite{I,III},
$$c=\sqrt n-\frac1{4\pi}+o(1),\qquad \alpha=\frac12+\frac1{8\pi\sqrt n}+o(n^{-1/2})$$
with the second relation following by logarithmic differentiation with the differentiated remainder. Since $x=nc\sim n^{3/2}$ we obtain
$$\psi(x)=\frac16-\frac1{18\pi x^{1/3}}+o(x^{-1/3})$$
and the asserted equivalent follows. Integration from $j$ to $j/M$ with respect to $\log x$ gives
$$\Lambda(M)=-\frac{\log M}6+\frac{M^{1/3}-1}{6\pi j^{1/3}}+o(j^{-1/3})$$
uniformly on compact subintervals of $M>0$. By Theorem \ref{allgain} this applies at $M_c$. In $\Lambda(M_c)+\Lambda(M_R)=0$ the leading terms give $M_c\to1/M_R$. Substituting this limit into the correction gives the claimed expansion.
\end{proof}

In Table~1 we have $j\simeq79107.35$. Solving $q_Lq_R=q_h^2$ for the critical left state gives $M_c\simeq2.000802$, compared with $2.000795$ from the expansion. For the actual choice $M_L=4.08$ the powers in units of incident power are
$$\begin{array}{|l|ccc|}\hline
 &|r(0)|^2&|d(0)|^2&|e(0)|^2\\ \hline
 \text{Lieb-Liniger}&0.013170&1.041671&0.054841\\
 \text{weak coupling limit}&0.013228&1.041965&0.055193\\ \hline
\end{array}$$
where the second row uses $\Lambda(M)=-(\log M)/6$ at the same Mach numbers. The extra fast power is $4.17\%$ of the incident power, but the difference between the fast powers in the $2$ rows is only about $0.029\%$ of the incident power.

The calculation in \texttt{rubidium.py} gives $\mathcal K\simeq681$. Locally a relative change of $1\%$ in $j$ changes the reflected fraction by about $0.0015\%$ of its own value. Thus a test of amplification and a measurement of the interaction correction require very different accuracies.

\section{Sound laws for rubidium}

How does a change of transverse width affect the experiment? Keep the axial Euler equations and allow the transverse cloud to adjust to the local line density $n$. We compare $3$ mean field laws with the strictly one-dimensional Lieb-Liniger law. The mean field laws make different assumptions about the transverse state. None includes the one-dimensional correlation correction.

Write $y=na_s$ and $\mu=hf_\perp\lambda$ up to an additive constant. A frozen Gaussian gives $\lambda=1+2y$. The Gaussian interpolation of Gerbier \cite{Ger} gives $\lambda=\sqrt{1+4y}$. For the adiabatic approximation see Mu\~noz Mateo and Delgado \cite{MD}. For the radial Gross-Pitaevskii equation use oscillator units in the transverse plane and put
$$H=-\frac12\Delta+\frac12|x|^2,\qquad
 (H+\phi^2)\phi=\lambda\phi,\qquad
 N=\int_{\mathbb R^2}\phi^2=4\pi y$$
where $\phi$ is the positive ground state. Here the interaction strength has been absorbed into its normalization. In all $3$ cases $mc^2=hf_\perp y\,d\lambda/dy$.

\begin{samepage}
\begin{thm}\label{radial}
Assume $n_R>n_h$ and $0<M_R<1$. Put $C=M_R(c_R/c_h)^3$. Then
$$\log C=\int_{n_h}^{n_R}(2\alpha-1)\,\frac{dn}n
=\frac12\log(1/M_R)-3\,{\rm arctanh}\,|r(0)|$$
for each law. The Lieb-Liniger law gives $C>1$, the frozen Gaussian gives $C=1$, and both the interpolation and the radial equation give $C<1$. Thus at fixed $M_R$ the reflected power is respectively below, equal to or above
$$\tanh^2\left(\frac16\log(1/M_R)\right)$$
independently of the shape of the transition.
\end{thm}
\end{samepage}

\begin{proof}
At fixed $N>0$ minimize $\langle H\phi,\phi\rangle+\frac12\int\phi^4$ on the mass sphere in the form domain of $H$. Compactness in $L^2$ follows from the moment and gradient bounds. Taking the modulus gives a minimizer $\phi\ge0$. Elliptic regularity and the maximum principle give smoothness and strict positivity. Its density $\rho=\phi^2$ is unique by convexity of the kinetic energy $\int|\nabla\sqrt{\rho}|^2$ in $\rho$ and strict convexity of $\int\rho^2$. Thus the positive minimizer is radial. Any positive solution minimizes at its mass, by $H+\phi^2\ge\lambda$ and completion of the square in the density.

We prove strict concavity of $\lambda$ in $N$ for the radial equation. Put $A=H+3\phi^2-\lambda$. This operator is strictly positive. Indeed $H+\phi^2-\lambda\ge0$ since $\phi$ is its ground state, and adding $2\phi^2$ excludes a kernel. The resolvent is compact by confinement. Hence we can use $\lambda$ as a local parameter by the implicit function theorem on the real domain of $H$, with graph norm, into $L^2$. The cubic is smooth there since the domain embeds in $H^2(\mathbb R^2)$ and thus in $L^\infty$. The simple lowest eigenvalue of $H+\phi^2$ remains isolated under such perturbations, so this continuation stays on the ground state branch. With $U=\partial_\lambda\phi$ we have
$$AU=\phi,\qquad A\partial_\lambda U=2U-6\phi U^2$$
by differentiation. We have $U>0$ by testing the first equation against the negative part and using the strong maximum principle. In particular $N'=2\int\phi U>0$. Self-adjointness gives
$$N''=2\int U^2+2\int\phi\,\partial_\lambda U
 =6\int U^2(1-2\phi U)$$
with all integrals over the plane.

The integrand need not be estimated pointwise. Write $z=U/\phi$. Subtracting the ground state equation times $U$ from the equation for $U$ times $\phi$ gives
$$-\frac12{\rm div}(\phi^2\nabla z)=\phi^2(1-2\phi U),\qquad
 N''=6\int\phi^2 z|\nabla z|^2$$
where the second identity follows by testing the first with $z^2$. To justify the test, first use $\min(z,T)^2$ times a smooth spatial cutoff equal to $1$ on a disk of radius $R$, vanishing outside twice the disk, with gradient $O(1/R)$. The boundary term vanishes as $R\to\infty$ since $\phi^2\nabla z=\phi\nabla U-U\nabla\phi$ is integrable. Let $T\to\infty$ by monotone convergence on the gradient side and domination by $U^2(1+2\phi U)$ on the other. The integral is positive since constant $z$ would force $2z\phi^2=1$ everywhere. Therefore $d^2\lambda/dN^2=-N''/(N')^3<0$.

Now $c^2/n=\mu'(n)/m$ decreases strictly for both variable widths and is constant for the frozen Gaussian. For the Lieb-Liniger gas it increases strictly by $\alpha>1/2$. By constant current $C=(c_R^2/n_R)/(c_h^2/n_h)$, giving the first formula and the signs. Each law has $\alpha<1$, so $q_R>q_h$. The zero frequency transfer uses only the Euler equations and gives $|r(0)|=\tanh\Lambda_R$, with $\Lambda_R=\log(q_R/q_h)=\log(c_h/c_R)-\frac12\log M_R$. This gives the second formula.
\end{proof}

The proof of strict concavity also works for a smooth bounded perturbation of the harmonic potential. The operator domain and compactness are unchanged, and the identity for $N''$ uses only the positive ground state. Rotational symmetry is unnecessary.

Thus we can test the sign of $\log C$ using $3$ speeds, or $M_R$ and one reflected fraction. For the interpolation, $\alpha=(1+2y)/(2(1+4y))$ decreases strictly. Hence the upper ratio bound in Theorem \ref{allgain} still holds by the increasing slope argument, and its critical Mach number exceeds $1/M_R$. The critical value exists since $q$ tends to zero with $n$.

In the following comparison the current $J_i$ is inferred separately for each law from the inside speeds of Table~1, and $M_R=1/2$. For comparison $J_o$ is inferred independently from the outside speeds $0.24$ and $0.57$ mm/s. Currents are given in atoms per second.

\begin{center}\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.2}
\small
\begin{tabular}{|l|rr|r|rrr|r|}
\hline
Sound law&$J_i$&$J_o$&$C$&$|r(0)|^2$&$|d(0)|^2$&$|e(0)|^2$&$M_c$\\
\hline
Lieb-Liniger&$9412$&$11474$&$1.00077$&$0.01317$&$1.04167$&$0.05484$&$2.0008$\\
Frozen Gaussian&$9356$&$11444$&$1$&$0.01323$&$1.04196$&$0.05519$&$2$\\
Gerbier&$10310$&$18608$&$0.90016$&$0.02234$&$1.05478$&$0.07712$&$2.1032$\\
Radial equation&$10188$&$18055$&$0.90355$&$0.02197$&$1.05332$&$0.07529$&$2.1089$\\
\hline
\end{tabular}\par\smallskip
Table~2. The current $J_i$ sets the powers. The column $J_o$ tests consistency.
\end{minipage}\end{center}

There is a direct consistency test on the $4$ speeds. A common current would give $n_R/n_L=u_L/u_R>1$ and
$$\frac{u_R c_R^2}{u_L c_L^2}=\frac{c_R^2/n_R}{c_L^2/n_L}$$
which is below $1$ for both variable widths by Theorem \ref{radial} and equal to $1$ for a frozen Gaussian. The fits give $1.22315$, or at least $1.1255$ if each speed changes by at most $0.005$ mm/s. Thus no common confinement and scattering length give a common current in any of the $3$ mean field models for these inputs. For Lieb-Liniger the ratio exceeds $1$, so this test alone leaves other confinements open. Rounding gives no experimental error bars. The fits may sample different regions of a nonuniform flow.

Allowing the width to vary increases the disagreement of the inferred currents. In the radial model $J_o/J_i\simeq1.77$ compared with $1.22$ for the one-dimensional gas. In the radial calculation $4na_s$ is $0.563$ at the crossing and $0.924$ on the right. Relative to the frozen Gaussian, the shift of the fast power is about $39$ times the size of the Lieb-Liniger shift and has the opposite sign. Holding $J=9412.017$ and both Mach numbers fixed instead gives $|d(0)|^2\simeq1.05274$ for the radial law. Using $J_i$ for each law and changing only $M_R$ to $0.24/0.57$ gives $1.03403$ for Lieb-Liniger and $1.03972$ for the radial equation. Amplification survives these changes. The same change of $M_R$ raises the frozen Gaussian reflection from $1.32\%$ to $2.05\%$, close to the radial value $2.20\%$ at $M_R=1/2$. Distinguishing the laws by reflection requires an independent measurement of $M_R$.

The program \texttt{width.py} expands the radial state in $e^{-|x|^2/2}L_j(|x|^2)/\sqrt\pi$, where $L_j$ are Laguerre polynomials. For $b$ modes it uses $2b$ Gauss-Laguerre nodes in $2|x|^2$, exact for the quartic matrix elements. It solves the normalized equations by Newton iteration and differentiates the finite system in $y$. Increasing $b$ from $18$ to $30$ and the one-dimensional quadrature order from $1536$ to $2048$ changes the reported parameters and powers by less than $2\cdot10^{-8}$ in relative value.

A second rubidium regime is available in an optical lattice. Fabbri, Fort, Modugno, Rosi and Inguscio \cite{Fab} used an array of about $4000$ tubes with transverse frequency $42\pm2$ kHz. They estimated a central interaction parameter close to $1$. Take $f_\perp=42$ kHz and the same mass and scattering length as in Table~1. With the leading coupling the gas units are
$$v_g=2.79727\ {\rm mm/s},\qquad \ell_g=0.26123\ \mu{\rm m}$$
so even a moderate dimensionless endpoint describes a rubidium gas. We prescribe $Q_h=1$, hence $j\simeq0.392501$ and $J\simeq4203$ atoms per second. Take the same end Mach numbers as in Table~1. These choices define a proposed flowing tube. The measured array was trapped and had a spread of densities.

\begin{center}\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|rrrrrr|}
\hline
State&$\gamma$&$\alpha$&$n$&$u$&$c$&$mc^2/(hf_\perp)$\\
\hline
$L$&$4.179$&$0.6204$&$0.916$&$4.588$&$1.125$&$0.0066$\\
$h$&$1.725$&$0.5657$&$2.219$&$1.894$&$1.894$&$0.0186$\\
$R$&$1.106$&$0.5501$&$3.462$&$1.214$&$2.428$&$0.0306$\\
\hline
\end{tabular}\par\smallskip
\small Table~3. One rubidium tube. Densities are per micrometer and speeds in mm/s.
\end{minipage}\end{center}

Now $|r(0)|^2\simeq0.00963$, $|d(0)|^2\simeq1.02336$ and $|e(0)|^2\simeq0.03300$. The difference in fast power from the frozen mean field limit is $1.86\%$ of incident power. The critical Mach number is $2.0826$ and the condition number of Proposition \ref{condition} drops from $681$ to $7.66$. Thus the smaller amplification carries more information about the interaction. The last column also shows a greater separation of axial and transverse energy scales.

At this confinement the conversion of the coupling matters. For a harmonic tube the zero energy two-body formula of Olshanii \cite{Ol} gives, with $a_\perp$ the single atom oscillator length,
$$a_\perp=\sqrt{\frac{\hbar}{2\pi m f_\perp}}\simeq52.62\ {\rm nm},\qquad
\frac{g}{g_0}=\left(1+\frac{\zeta(1/2)a_s}{\sqrt2\,a_\perp}\right)^{-1}\simeq1.1161$$
where $g_0=2hf_\perp a_s$. Keeping $Q_h=1$ multiplies the current by $(g/g_0)^2$ to about $5235$ atoms per second and leaves the powers unchanged at fixed Mach numbers. Keeping instead the original current and Mach numbers gives $Q_h\simeq0.909$, $\gamma_h\simeq1.985$ and fast power $1.02185$. We keep the leading conversion for Table~3. This comparison varies a two-body coupling and does not model transverse excitations.

The program \texttt{tube.py} solves the dressing and current equations. Changing the tube quadrature order from $48$ to $96$ changes these numbers by less than $10^{-8}$ in relative value.

\section{The gradient from reflected power}

How much of the crossing can one detect without applying any force there? A single number $|r(0)|^2$ gives the quotient $q_R/q_h$. It is unchanged if we stretch the guide by an arbitrary factor. The frequency dependence of $|r|^2$ contains information on the scale of the guide. We examine a particular time delay in this information.

Fix one side and suppress its subscript. Choose $p_*$ so that $\lambda(p)=0$ for $p\ge p_*$. We use the second column of the transfer from $-\infty$ to $p$, in the form
$$C=e^{i\omega p} A_+,\qquad \Psi=A_-,\qquad C'=i\omega C+\lambda \Psi,\qquad \Psi'=\lambda C$$
with primes here denoting $p$ derivatives. For real $\omega$ we have $C(-\infty)=0$, $\Psi(-\infty)=1$, $\Psi(p_*)=a(\omega)$ and $C(p_*)=e^{i\omega p_*}b(\omega)$. This is a real potential in the defocusing Zakharov-Shabat system, in the normalization of the nonlinear Fourier transform of \cite{K} after rescaling frequency. We give the details of the estimates used here.

\begin{samepage}
\begin{lem}\label{column}
For $Im\,\omega\ge0$ the integral equations
$$C(p)=\int_{-\infty}^p e^{i\omega(p-t)}\lambda(t)\Psi(t)\,dt,\qquad
 \Psi(p)=1+\int_{-\infty}^p\lambda(t)C(t)\,dt$$
give bounded functions, analytic in the open upper half-plane and continuous up to the boundary. We have
$$1\le |\Psi(p)|\le\cosh\|\lambda\|_1,\qquad |C(p)|\le\sinh\|\lambda\|_1$$
and $a(iy)\ge1$ for every $y\ge0$.
\end{lem}
\end{samepage}

\begin{proof}
Iteration over $p_1<\ldots<p_j<p$ gives the majorant $\|\lambda\|_1^j/j!$ with even $j$ for $\Psi$ and odd $j$ for $C$. This proves convergence, the upper bounds and uniqueness by iteration of the difference equation. The integrands are analytic with the same majorant after integration of absolute values, giving the asserted regularity. Differentiating gives
$$(|\Psi|^2-|C|^2)'=2\,Im\,\omega\,|C|^2$$
so the difference is at least $1$. At $\omega=iy$ the equations are real. Since $\Psi$ starts at $1$, it remains positive and is at least $1$ at the end of the guide.
\end{proof}

We use the Fourier convention $\widehat\beta(\omega)=\int e^{-i\omega t}\beta(t)\,dt$. The following left tail is a consequence of the simple sonic point. The coefficient contains all the reflections between the horizon and the detector.

\begin{samepage}
\begin{lem}\label{beta}
There is a real integrable function $\beta$ vanishing on $(p_*,\infty)$ with $\widehat\beta=b$ on the closed upper half-plane. With $\kappa$ as in Lemma \ref{tails} we have
$$\beta(t)=\kappa a(iG)e^{Gt}+O(e^{2Gt})\qquad(t\to-\infty)$$
and the transform extends analytically to $Im\,\omega>-G$.
\end{lem}
\end{samepage}

\begin{proof}
In the term of degree $2j+1$ for $b$ with $j\ge1$ the Fourier variable conjugate to $\omega$ is
$$t=p_1+E,\qquad E=(p_3-p_2)+\ldots+(p_{2j+1}-p_{2j})$$
with $p_1<\ldots<p_{2j+1}<p_*$. Thus $p_1\le t\le p_{2j+1}$. Integrate first in $p_1=t-E$. The resulting density is
$$\beta(t)=\lambda(t)+\sum_{j\ge1}\int_{p_2<\ldots<p_{2j+1}<p_*}
 {\bf1}_{t-E<p_2}\lambda(t-E)\prod_{r=2}^{2j+1}\lambda(p_r)\,dp_r$$
where the product includes all the indicated differentials. The series converges absolutely in $L^1$ by the odd majorant of Lemma \ref{column}. Since $|\lambda(x)|\le C_0e^{Gx}$ everywhere, its sum in absolute value is at most $C_0e^{Gt}\cosh\|\lambda\|_1$. This proves the analytic extension and the transform formula.

Replace $\lambda(t-E)$ by $\kappa e^{Gt}e^{-GE}$ in each integral. The cost in the sum is $O(e^{2Gt})$ by Lemma \ref{tails} and $E\ge0$. Removing the indicator now costs at most a constant times
$$e^{Gt}\int_{-\infty}^t|\lambda(x)|\,dx\ \sum_{j\ge1}\frac{\|\lambda\|_1^{2j-1}}{(2j-1)!}$$
since the discarded condition implies $p_2\le t$. This too is $O(e^{2Gt})$. The resulting even series, including $1$ from the first term, is exactly $a(iG)$ by the iteration for $\Psi$.
\end{proof}

Form from the measured powers the even function
$$K(s)=\frac1\pi\int_0^\infty (H(\omega)-1)\cos(\omega s)\,d\omega,\qquad H=|a|^2$$
where $H-1=|b|^2$ is integrable by Lemma \ref{beta} and Plancherel. Here $s$ denotes a time delay. Data for $H_R$ alone suffice to compute $K$ on the right.

\begin{samepage}
\begin{thm}\label{passive}
On either side the delay function satisfies
$$K(s)=\kappa a(iG)b(iG)e^{-Gs}+O(e^{-2Gs})\qquad(s\to+\infty)$$
for every guide. The leading coefficient is strictly positive on the right if $n(X)\le n_R$ for $X>0$, and on the left if $n(X)\ge n_L$ for $X<0$. In that case the exact power spectrum determines $G$ by
$$G=\lim_{s\to+\infty}\frac1{\tau}\log\frac{K(s)}{K(s+\tau)}$$
for every $\tau>0$. The error at finite $s$ is $O(e^{-Gs})$ for fixed guide and $\tau$.
\end{thm}
\end{samepage}

\begin{proof}
Fourier inversion gives $K(s)=\int\beta(t)\beta(t-s)\,dt$. For $s$ large and $t\le p_*$ use the expansion in Lemma \ref{beta} on the second factor. The coefficient is obtained by integrating $e^{Gt}\beta(t)$, and the error estimate follows by integrability of $e^{2Gt}|\beta(t)|$.

It remains to exclude a zero of $b(iG)$. At this frequency $\Psi>0$ and $|C|<\Psi$ by Lemma \ref{column}. Put
$$y={\rm arctanh}(C/\Psi),\qquad h(p)=\log(q(p)/q_h)$$
so $y'=\lambda-(G/2)\sinh(2y)$, $h'=\lambda$. Define $A=G\sinh(2y)/(2y)$ with the continuous value $G$ at zero. Then $A\ge G$ and $y'+Ay=h'$. Multiplying by the integrating factor, followed by integration by parts, gives
$$y(p_*)=\int_{-\infty}^{p_*} A(t)\exp\left(-\int_t^{p_*} A(x)\,dx\right)
 \big(h(p_*)-h(t)\big)\,dt$$
since the weight has integral $1$. On the right $h(p_*)-h(t)\ge0$ by the assumption and strict increase of $q$ in $n$. It is positive for sufficiently negative $t$. On the left the opposite inequalities hold. Thus $b(iG)=e^{Gp_*}C(p_*)$ has the sign of $\kappa$. Lemma \ref{column} and the expansion just proved give the limit and its error.
\end{proof}

In particular monotonicity of the whole density profile is unnecessary. The restriction concerns how far the density goes on its way to the end value. If we happen to know $b(iG)\ne0$ the same quotient works even when both terms in it are negative.

\begin{samepage}
\begin{cor}\label{derivatives}
Under the density restriction in Theorem \ref{passive}, $G$ is the radius of convergence of the Taylor series of $H$ at $0$. More precisely, putting $A_*=\kappa a(iG)b(iG)$, we have
$$\frac{(-1)^j H^{(2j)}(0)}{(2j)!}=\frac{2A_*}{G^{2j+1}}\big(1+O(4^{-j})\big)$$
as $j\to\infty$. Exact data on any open interval of frequencies suffice for uniqueness.
\end{cor}
\end{samepage}

\begin{proof}
The difference $K(s)-A_*e^{-G|s|}$ is bounded by a constant times $e^{-2G|s|}$ on the whole line. Take Fourier transforms, using $H-1=\widehat K$. Integration of $|s|^{2j}$ against each exponential gives the estimate. The same exponential bound gives analyticity of $H$ in $|Im\,\omega|<G$ and hence uniqueness from an interval.
\end{proof}

The interval assertion concerns exact data. Even the direct delay formula loses precision at large delays. If the error in $H$ on the positive frequency axis has integral in absolute value at most $\delta$, each value of $K$ has error at most $\delta/\pi$. Consequently the error in the quotient estimate for $G$ is $O(e^{-Gs}+\delta e^{Gs})$ as long as $\delta e^{Gs}$ is sufficiently small. In particular a delay of order $\log(1/\delta)/(2G)$ balances the errors for a fixed guide. This estimate uses the whole spectrum and constants depending on the guide.

Even when the density is monotone, the constants in the delay estimate matter. To see the limitation imposed by noise, measure the distance between $2$ pairs of power spectra by
$$d_*=\sum_{s=R,L}\left(\|H_s-\widetilde H_s\|_1+\|H_s-\widetilde H_s\|_\infty\right)$$
on the positive frequency axis.

\begin{samepage}
\begin{prop}\label{discontinuous}
At every smooth monotone guide, with $g,J$ and the constant end states fixed, there are smooth monotone guides with any prescribed gradient $G_*>0$ and $d_*$ arbitrarily small. Even restricting to a family with uniformly bounded density derivatives through order $2$, no general estimate $|\widetilde G-G|\le C d_*^\theta$ holds for $\theta>1/2$.
\end{prop}
\end{samepage}

\begin{proof}
Choose an increasing smooth diffeomorphism $\phi$ equal to the identity off $(-1,1)$, fixing zero and with $\phi'(0)=G_*/G$. For instance take the time one map of the vector field $x\log(G_*/G)$ multiplied by a smooth cutoff equal to one near zero. For $0\le\eta\le1$ and small $\delta>0$ put
$$\phi_\eta(x)=(1-\eta)x+\eta\phi(x),\qquad
 \widetilde n(X)=n\big(\delta\phi_\eta(X/\delta)\big)$$
and prescribe the potential by Bernoulli's equation. This preserves monotonicity and gives $\widetilde G-G=\eta(G_*-G)$. We prove $d_*=O(\eta\delta)$ uniformly in these parameters.

Work on either side, writing $r=|X|$. Translate the $2$ coordinates $p$ so that $p=0$ at $r=\delta$. This preserves the moduli and makes the coefficients identical for $p\ge0$. Inside the modified interval write
$$\frac{dr}{dp}=F(r)=\left|\frac{wz}{z-w}\right|,\qquad
 \lambda(p)=B(r),\qquad B=F\frac{d\log q}{dr}$$
and similarly for the modified gas. At equal $r\le\delta$ the differences of the densities and their first $2$ derivatives are $O(\eta r),O(\eta),O(\eta/\delta)$ respectively, by differentiation. Both first derivatives of the densities in absolute value are bounded above and away from zero there, uniformly in $\eta$. Thus $F',\widetilde F'\ge c_0>0$ for small $\delta$, since the velocity factor has a simple zero as a function of $n$. We have
$$\widetilde F-F=O(\eta r),\qquad
 \widetilde B-B=O(\eta r),\qquad
 \widetilde F\widetilde B'-FB'=O(\eta r)$$
with primes in $r$. In the last estimate the difference of second derivatives enters multiplied by $O(r^2)$.

At $p=-t\le0$ both radii are at most $\delta e^{-c_0t}$. Subtracting the equations $dr/dt=-F(r)$ with common initial value $\delta$ and using $F'\ge c_0$ gives
$$|\widetilde r(-t)-r(-t)|\le C\eta\delta t e^{-c_0t}$$
by the integrating factor. The original $B,FB'$ have bounded derivatives in $r$, so the preceding estimates give
$$\|\widetilde\lambda-\lambda\|_1+
 \|\widetilde\lambda-\lambda\|_\infty+
 \|\partial_p(\widetilde\lambda-\lambda)\|_1=O(\eta\delta)$$
on the whole line. The corresponding norms of each coefficient are uniformly bounded.

The integral equations in Lemma \ref{column} and Gronwall's inequality now give $|\widetilde C-C|+|\widetilde \Psi-\Psi|=O(\eta\delta)$ uniformly in $p$ and real $\omega$. Use
$$b(\omega)=\int_{\mathbb R}e^{-i\omega p}\lambda(p)\Psi(p)\,dp,\qquad
 \partial_p(\lambda \Psi)=(\partial_p\lambda)\Psi+\lambda^2 C$$
and the same formulas for the other guide. Both $\lambda \Psi$ and its derivative have bounded $L^1$ norms, with differences $O(\eta\delta)$ in those norms. One integration by parts gives $|b|\le C_1/(1+|\omega|)$ and $|\widetilde b-b|\le C_1\eta\delta/(1+|\omega|)$. Consequently $|\widetilde H-H|\le C_2\eta\delta/(1+\omega^2)$, proving the claim about $d_*$.

Take $\eta=1$ for the first assertion. For the second take $G_*\ne G$ and $\eta=\delta$. The second derivatives stay bounded, the change in gradient is a positive constant times $\delta$ in absolute value and $d_*=O(\delta^2)$. This excludes every larger exponent.
\end{proof}

The exponent $1/2$ itself is attainable. A single measured spectrum suffices for the estimate.

\begin{samepage}
\begin{thm}\label{uniformgradient}
Fix the physical parameters $m,\hbar,g,J$ and the constant end states. On one side assume the density is monotone, constant for $|X|\ge W$ and satisfies
$$|n'|+|n''|\le M,\qquad 0<G_0\le G\le G_1$$
with fixed bounds. Any $2$ such guides satisfy
$$|G-\widetilde G|\le C\|H-\widetilde H\|_{L^1(0,\infty)}^{1/2}$$
for the spectrum of that side, with $C$ depending only on the fixed data. On the right one may replace $H$ by the reflected power fraction $|r|^2$.
\end{thm}
\end{samepage}

\begin{proof}
Use the horizon normalization of $p$ and write $x=|X|$. All densities lie in a fixed compact subinterval of the positive axis. Since
$$n'(0)=\frac{n_hG}{c_h(1+\alpha_h)},\qquad
 |\kappa|=\frac{(1-\alpha_h)G^2}{2c_h(1+\alpha_h)}$$
both quantities are bounded away from zero. On a common interval $0<x\le x_0<W$ the density derivative is still bounded away from zero. There
$$\frac{dx}{dp}=Gx+O(x^2),\qquad
 p=G^{-1}\log x+O(x),\qquad
 \lambda=\kappa x+O(x^2)$$
uniformly by Taylor's formula and integration of $dp/dx-1/(Gx)$. On $[x_0,W]$ monotonicity keeps the density a fixed distance from $n_h$, so $dx/dp$ is bounded below by a positive constant. Hence $p(W)$ is bounded above uniformly.

It follows that $\lambda$ vanishes beyond a common $p_*$, has fixed $L^1$ norm $|\log(q_{\rm end}/q_h)|$ and satisfies
$$|\lambda(p)|\le C_0e^{Gp},\qquad
 |\lambda(p)-\kappa e^{Gp}|\le C_0 e^{2Gp}$$
with a common constant. The series estimates of Lemma \ref{beta} are therefore uniform, since $\int_{-\infty}^t|\lambda|\le C_0 e^{Gt}/G_0$. Also $\|\beta\|_1$ is uniformly bounded and $\beta$ vanishes beyond $p_*$. The autocorrelation in Theorem \ref{passive} consequently gives
$$K(s)=A_*e^{-Gs}+O(e^{-2Gs})$$
with uniform remainder. The coefficient $A_*$ has a common positive lower bound. Indeed $\lambda$ has constant sign and $\Psi(p,iG)\ge1$ by Lemma \ref{column}, so
$$|b(iG)|=\int e^{Gp}|\lambda(p)|\Psi(p,iG)\,dp
 \ \ge\int_{p(x_0/2)}^{p(x_0)} e^{Gp}|\lambda(p)|\,dp$$
which is bounded below by the uniform bounds for $p$ and $|d\log q/dx|$ on $[x_0/2,x_0]$. Now use $a(iG)\ge1$ and the lower bound on $|\kappa|$.

Order the guides so that $G\le\widetilde G$. Write $\delta=\|H-\widetilde H\|_1$ in fixed units. For small $\delta>0$ choose $s$ by $e^{-Gs}=\sqrt\delta$. At both $t=s$ and $t=s+1$ we have $K(t)\ge c\sqrt\delta$ with a common $c>0$, whereas $|K(t)-\widetilde K(t)|\le\delta/\pi$. The $2$ logarithms at each delay thus differ by $O(\sqrt\delta)$. The uniform expansion gives
$$\log\frac{K(s)}{K(s+1)}=G+O(\sqrt\delta),\qquad
 \log\frac{\widetilde K(s)}{\widetilde K(s+1)}=\widetilde G+O(\sqrt\delta)$$
since $e^{-\widetilde Gs}\le\sqrt\delta$. This proves the estimate. For $\delta=0$ use Theorem \ref{passive}, and for larger errors use the bounds on $G$. Finally $H_R=1/(1-|r|^2)$ is uniformly bounded by $\cosh^2\|\lambda_R\|_1$, which proves the assertion for reflected power.
\end{proof}

Together with Proposition \ref{discontinuous}, this gives the optimal exponent for these bounds. There is also a way to choose the delay from noisy data. Fix $s_0$ large enough that $K(s)$ lies between $2$ uniform positive multiples of $e^{-Gs}$ for $s\ge s_0$. With $L^1$ error at most $\delta$ in $H$, take the first $s\ge s_0$ where the measured delay function equals $\sqrt\delta$. Such a point exists for small $\delta>0$ by continuity and decay at infinity. Then $K(s)=\sqrt\delta+O(\delta)$, so $e^{-Gs}$ and $K(s+1)$ are both comparable to $\sqrt\delta$. Taking the logarithmic quotient of the $2$ measured values gives $G$ with error $O(\sqrt\delta)$ by the same argument.

How essential is the restriction on the shape of the guide? We can change the sonic gradient while preserving the power at every frequency. The construction uses a Darboux transformation, a standard device for changing a first order system by a matrix depending on the spectral parameter \cite{MS}. We give the matrix explicitly because the issue here is whether the transformed coefficients still describe a smooth gas through the crossing.

Glampedakis, Johnson and Kennefick \cite{GJK} explain the equality of the transmission and reflection probabilities for related black hole perturbation equations. Schmidt and Floerchinger \cite{SF} obtain equal particle numbers for reciprocal expansion and contraction histories and discuss the role of phases in reconstruction. In our case the gradient itself can vary over the whole positive axis. This change leaves the end densities fixed. It is the shape of the gas that changes between the crossing and the constant ends. The density rises above its end value on the right and returns to it. On the left it dips below its end value.

\begin{samepage}
\begin{thm}\label{darboux}
Fix $g,J>0$ and $\varepsilon>0$. There exist common constant end states and fixed functions $|r|^2,|d|^2,|e|^2$ of frequency realized by smooth guides with a single sonic point and with every prescribed value $G>0$. The guides satisfy $|\log(q/q_h)|<\varepsilon$ everywhere.
\end{thm}
\end{samepage}

The point is that a zero at $iG$ can be inserted in $b$ by a factor of modulus $1$ on the real axis. The difficulty is to insert it on both sides while keeping a common smooth sonic point.

\begin{proof}
Work first in the coordinate $p$ on one side, with the sonic point at $-\infty$. Use an auxiliary real smooth function $f$ of compact support. Choose $f\le0$ on the right arm and $f\ge0$ on the left arm, in each case nonzero. Fix $\rho>0$. Solve backwards, starting with $y=0$ beyond the support, the scalar equation
$$y'=f+\frac{\rho}{2}\sinh(2y),\qquad t=\tanh y,\qquad
t'=f(1-t^2)+\rho t$$
with primes now denoting $p$ derivatives. In backwards time the hyperbolic sine term points towards zero. Thus $y\ge0$ on the right and $y\le0$ on the left and
$$|y(p)|\le\int_p^\infty |f(s)|\,ds$$
so the solution is global. Before the support we have $t=C e^{\rho p}$ with $C\ne0$. Indeed integration of $(e^{-\rho p}t)'=e^{-\rho p}f(1-t^2)$ gives a nonzero constant there.

Define a new coefficient $\lambda$ and its primitive by
$$\lambda=2y'-f=f+\frac{2\rho t}{1-t^2},\qquad
\Lambda(p)=\int_{-\infty}^p\lambda(s)\,ds=2y(p)-\int_{-\infty}^p f(s)\,ds$$
on the whole line. Then $\Lambda$ is strictly positive on the right arm and strictly negative on the left arm at every finite $p$. In fact if the integral up to $p$ vanishes then $y(p)$ is nonzero by the same integrating factor. We have $|\Lambda|\le2\|f\|_1$ and the constant end value is $-\int f$, independent of $\rho$.

To check the scattering data write $\zeta=i\omega$, $\psi=(e^{\zeta p}A_+,A_-)^t$ and put
$$E=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad S=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
\Pi =\frac1{1-t^2}\begin{pmatrix}1&-t\\t&-t^2\end{pmatrix}$$
so that $\Pi $ is a projection. The equations for $t,\lambda$ give
$$2\rho(\Pi E-E\Pi )=(\lambda-f)S,\qquad \Pi '=\lambda S\Pi -f\Pi S+\rho(E\Pi -\Pi E)$$
by multiplication. For instance the lower left entry of the second identity reads
$$\frac{t'(1+t^2)}{(1-t^2)^2}=\frac{\lambda+ft^2-\rho t}{1-t^2}$$
which follows on substituting $\lambda=f+2\rho t/(1-t^2)$. Therefore the matrix
$$M=I+\frac{2\rho}{\zeta-\rho}\Pi $$
obeys $M'=(\zeta E+\lambda S)M-M(\zeta E+fS)$. If $\psi'=(\zeta E+fS)\psi$, then $M\psi$ solves the system for $\lambda$. At both ends $M$ tends to the same diagonal matrix with entries $(\zeta+\rho)/(\zeta-\rho)$ and $1$. For real $\omega$ this limit is unchanged upon removing the phase $e^{\zeta p}$ in the first component. Applying the transformation to the solution starting with $(0,1)^t$ gives
$$a_\lambda(\omega)=a_f(\omega),\qquad
 b_\lambda(\omega)=\frac{i\omega+\rho}{i\omega-\rho}b_f(\omega)$$
where the subscripts denote the coefficients used in the transfer equation. Hence the $2$ moduli are independent of $\rho$.

It remains to realize both arms by one gas. At fixed $g,J$ take the unique $n_h$ with $n_hc_h=J$. Prescribe $\log(q/q_h)=\Lambda$. Since $d\log q/d\log n=(1-\alpha)/2>0$, choosing both $\|f\|_1$ sufficiently small makes this a smooth prescription of $n$ near $n_h$ uniformly in $\rho$. Set
$$X(p)=\int_{-\infty}^p \frac{wz}{z-w}\,ds$$
with the velocities evaluated at $s$. This integral converges at $-\infty$ by the exponential formula for $t$. It parametrizes the correct half-line since $z/(z-w)>0$, $w$ has the sign of $\Lambda$ and the end state is constant.

In a neighborhood of the sonic point use $t$ itself as a signed parameter. On both arms the formulas are
$$\log(q/q_h)=2\,{\rm arctanh}\,t,\qquad
 X(t)=\frac1\rho\int_0^t\frac{w(s)z(s)}{z(s)-w(s)}\,\frac{ds}{s}$$
where the velocities are now functions of this signed parameter. The apparent singularity is removable and
$$\frac{dw}{dt}(0)=\frac{4c_h(1+\alpha_h)}{1-\alpha_h}>0,\qquad
 \frac{dX}{dt}(0)=\frac1\rho\frac{dw}{dt}(0)$$
by the sound law. Thus the halves join smoothly, with $G=\rho$. Bernoulli's equation defines a smooth potential. Adjusting the origin of $p$ on either arm to normalize the horizon phases only multiplies $b$ by a phase. The powers in Theorem \ref{three} are consequently unchanged.
\end{proof}

The obstruction is an exact cancellation. Indeed $b_\lambda(i\rho)=0$ by the displayed transformation, continued from the real axis using the exponential tail. The local coefficient at the sonic point in Lemma \ref{tails} is nonzero throughout this example. By Theorem \ref{passive} the density must therefore make the stated excursions on both sides.

In fact the delay function $K$ vanishes for all sufficiently large delays. We have $H-1=|b_f|^2$ on the real axis. The ordered integrals in Lemma \ref{beta} put the density for $b_f$ between the first and last points of the support of $f$. Its autocorrelation therefore has compact support.

The delay measurement fails on the family of Theorem \ref{darboux}. To see what the profiles look like, take on the right the auxiliary coefficient
$$f(p)=-0.4\exp\left(-\frac{p^2}{1-p^2}\right)\qquad (|p|<1)$$
and zero elsewhere. Use the origin of $p$ fixed by this function, before adjusting the horizon phases. For $G=\rho$ equal to $0.4$ and $1.2$, the maxima of $\log(q/q_h)$ are about $0.7282$ and $0.5740$. Both exceed the common end value $\Lambda_R\simeq0.4828$.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,line join=round,line cap=round]
\begin{scope}[xshift=0cm]
\draw[black!25] (0,0) rectangle (6.2,3.75);
\draw[black!13] (0.0000,0)--(0.0000,3.75) node[below,pos=0,black] {$-6$};
\draw[black!13] (1.5500,0)--(1.5500,3.75) node[below,pos=0,black] {$-4$};
\draw[black!13] (3.1000,0)--(3.1000,3.75) node[below,pos=0,black] {$-2$};
\draw[black!13] (4.6500,0)--(4.6500,3.75) node[below,pos=0,black] {$0$};
\draw[black!13] (6.2000,0)--(6.2000,3.75) node[below,pos=0,black] {$2$};
\draw[black!13] (0,0.0000)--(6.2,0.0000) node[left,pos=0,black] {$0$};
\draw[black!13] (0,0.9375)--(6.2,0.9375) node[left,pos=0,black] {$0.2$};
\draw[black!13] (0,1.8750)--(6.2,1.8750) node[left,pos=0,black] {$0.4$};
\draw[black!13] (0,2.8125)--(6.2,2.8125) node[left,pos=0,black] {$0.6$};
\draw[black!13] (0,3.7500)--(6.2,3.7500) node[left,pos=0,black] {$0.8$};
\node at (3.1,-.67) {$p$};
\node at (3.1,4.14) {$\log(q/q_h)$};
\draw[sea,line width=1.15pt] (.32,3.32)--(.85,3.32) node[right,black] {$G=0.4$};
\draw[berry,line width=1.15pt] (.32,2.85)--(.85,2.85) node[right,black] {$G=1.2$};
\draw[gold,densely dashed] (0,2.26294)--(6.2,2.26294);
\node[gold,anchor=south west] at (.23,2.26294) {$\Lambda_R$};
\draw[sea,line width=1.15pt] plot coordinates {
(0.00000,0.39313)
(0.03100,0.39948)
(0.06200,0.40593)
(0.09300,0.41249)
(0.12400,0.41915)
(0.15500,0.42592)
(0.18600,0.43280)
(0.21700,0.43979)
(0.24800,0.44689)
(0.27900,0.45411)
(0.31000,0.46144)
(0.34100,0.46890)
(0.37200,0.47648)
(0.40300,0.48417)
(0.43400,0.49200)
(0.46500,0.49995)
(0.49600,0.50803)
(0.52700,0.51624)
(0.55800,0.52458)
(0.58900,0.53306)
(0.62000,0.54168)
(0.65100,0.55043)
(0.68200,0.55933)
(0.71300,0.56837)
(0.74400,0.57756)
(0.77500,0.58690)
(0.80600,0.59639)
(0.83700,0.60604)
(0.86800,0.61584)
(0.89900,0.62581)
(0.93000,0.63593)
(0.96100,0.64622)
(0.99200,0.65667)
(1.02300,0.66730)
(1.05400,0.67810)
(1.08500,0.68908)
(1.11600,0.70023)
(1.14700,0.71157)
(1.17800,0.72309)
(1.20900,0.73480)
(1.24000,0.74670)
(1.27100,0.75880)
(1.30200,0.77109)
(1.33300,0.78359)
(1.36400,0.79628)
(1.39500,0.80919)
(1.42600,0.82231)
(1.45700,0.83564)
(1.48800,0.84919)
(1.51900,0.86296)
(1.55000,0.87696)
(1.58100,0.89119)
(1.61200,0.90566)
(1.64300,0.92036)
(1.67400,0.93530)
(1.70500,0.95049)
(1.73600,0.96592)
(1.76700,0.98162)
(1.79800,0.99757)
(1.82900,1.01378)
(1.86000,1.03026)
(1.89100,1.04702)
(1.92200,1.06405)
(1.95300,1.08136)
(1.98400,1.09896)
(2.01500,1.11685)
(2.04600,1.13504)
(2.07700,1.15353)
(2.10800,1.17233)
(2.13900,1.19144)
(2.17000,1.21087)
(2.20100,1.23062)
(2.23200,1.25071)
(2.26300,1.27112)
(2.29400,1.29188)
(2.32500,1.31299)
(2.35600,1.33445)
(2.38700,1.35628)
(2.41800,1.37846)
(2.44900,1.40103)
(2.48000,1.42397)
(2.51100,1.44730)
(2.54200,1.47103)
(2.57300,1.49515)
(2.60400,1.51969)
(2.63500,1.54464)
(2.66600,1.57002)
(2.69700,1.59583)
(2.72800,1.62208)
(2.75900,1.64878)
(2.79000,1.67594)
(2.82100,1.70356)
(2.85200,1.73166)
(2.88300,1.76025)
(2.91400,1.78933)
(2.94500,1.81891)
(2.97600,1.84901)
(3.00700,1.87963)
(3.03800,1.91079)
(3.06900,1.94249)
(3.10000,1.97474)
(3.13100,2.00757)
(3.16200,2.04097)
(3.19300,2.07497)
(3.22400,2.10956)
(3.25500,2.14478)
(3.28600,2.18062)
(3.31700,2.21711)
(3.34800,2.25425)
(3.37900,2.29206)
(3.41000,2.33056)
(3.44100,2.36975)
(3.47200,2.40967)
(3.50300,2.45031)
(3.53400,2.49170)
(3.56500,2.53386)
(3.59600,2.57680)
(3.62700,2.62054)
(3.65800,2.66510)
(3.68900,2.71050)
(3.72000,2.75676)
(3.75100,2.80390)
(3.78200,2.85194)
(3.81300,2.90090)
(3.84400,2.95081)
(3.87500,3.00170)
(3.90600,3.05358)
(3.93700,3.10640)
(3.96800,3.15918)
(3.99900,3.20962)
(4.03000,3.25568)
(4.06100,3.29615)
(4.09200,3.33051)
(4.12300,3.35865)
(4.15400,3.38069)
(4.18500,3.39687)
(4.21600,3.40745)
(4.24700,3.41273)
(4.27800,3.41299)
(4.30900,3.40851)
(4.34000,3.39955)
(4.37100,3.38637)
(4.40200,3.36920)
(4.43300,3.34827)
(4.46400,3.32380)
(4.49500,3.29601)
(4.52600,3.26510)
(4.55700,3.23130)
(4.58800,3.19479)
(4.61900,3.15581)
(4.65000,3.11455)
(4.68100,3.07125)
(4.71200,3.02613)
(4.74300,2.97943)
(4.77400,2.93141)
(4.80500,2.88232)
(4.83600,2.83246)
(4.86700,2.78212)
(4.89800,2.73163)
(4.92900,2.68135)
(4.96000,2.63167)
(4.99100,2.58299)
(5.02200,2.53577)
(5.05300,2.49052)
(5.08400,2.44778)
(5.11500,2.40814)
(5.14600,2.37221)
(5.17700,2.34064)
(5.20800,2.31406)
(5.23900,2.29303)
(5.27000,2.27787)
(5.30100,2.26852)
(5.33200,2.26416)
(5.36300,2.26301)
(5.39400,2.26294)
(5.42500,2.26294)
(5.45600,2.26294)
(5.48700,2.26294)
(5.51800,2.26294)
(5.54900,2.26294)
(5.58000,2.26294)
(5.61100,2.26294)
(5.64200,2.26294)
(5.67300,2.26294)
(5.70400,2.26294)
(5.73500,2.26294)
(5.76600,2.26294)
(5.79700,2.26294)
(5.82800,2.26294)
(5.85900,2.26294)
(5.89000,2.26294)
(5.92100,2.26294)
(5.95200,2.26294)
(5.98300,2.26294)
(6.01400,2.26294)
(6.04500,2.26294)
(6.07600,2.26294)
(6.10700,2.26294)
(6.13800,2.26294)
(6.16900,2.26294)
(6.20000,2.26294)
};
\draw[berry,line width=1.15pt] plot coordinates {
(0.00000,0.00365)
(0.03100,0.00383)
(0.06200,0.00402)
(0.09300,0.00422)
(0.12400,0.00443)
(0.15500,0.00465)
(0.18600,0.00487)
(0.21700,0.00511)
(0.24800,0.00536)
(0.27900,0.00563)
(0.31000,0.00591)
(0.34100,0.00620)
(0.37200,0.00650)
(0.40300,0.00682)
(0.43400,0.00716)
(0.46500,0.00751)
(0.49600,0.00788)
(0.52700,0.00826)
(0.55800,0.00867)
(0.58900,0.00910)
(0.62000,0.00954)
(0.65100,0.01001)
(0.68200,0.01051)
(0.71300,0.01102)
(0.74400,0.01156)
(0.77500,0.01213)
(0.80600,0.01273)
(0.83700,0.01335)
(0.86800,0.01401)
(0.89900,0.01470)
(0.93000,0.01542)
(0.96100,0.01618)
(0.99200,0.01698)
(1.02300,0.01781)
(1.05400,0.01869)
(1.08500,0.01961)
(1.11600,0.02057)
(1.14700,0.02158)
(1.17800,0.02264)
(1.20900,0.02376)
(1.24000,0.02493)
(1.27100,0.02615)
(1.30200,0.02744)
(1.33300,0.02879)
(1.36400,0.03020)
(1.39500,0.03169)
(1.42600,0.03324)
(1.45700,0.03488)
(1.48800,0.03659)
(1.51900,0.03839)
(1.55000,0.04028)
(1.58100,0.04226)
(1.61200,0.04434)
(1.64300,0.04652)
(1.67400,0.04881)
(1.70500,0.05121)
(1.73600,0.05373)
(1.76700,0.05637)
(1.79800,0.05914)
(1.82900,0.06205)
(1.86000,0.06510)
(1.89100,0.06830)
(1.92200,0.07166)
(1.95300,0.07518)
(1.98400,0.07888)
(2.01500,0.08276)
(2.04600,0.08683)
(2.07700,0.09110)
(2.10800,0.09558)
(2.13900,0.10028)
(2.17000,0.10521)
(2.20100,0.11038)
(2.23200,0.11581)
(2.26300,0.12150)
(2.29400,0.12748)
(2.32500,0.13375)
(2.35600,0.14032)
(2.38700,0.14723)
(2.41800,0.15447)
(2.44900,0.16206)
(2.48000,0.17003)
(2.51100,0.17840)
(2.54200,0.18717)
(2.57300,0.19638)
(2.60400,0.20603)
(2.63500,0.21617)
(2.66600,0.22680)
(2.69700,0.23796)
(2.72800,0.24967)
(2.75900,0.26195)
(2.79000,0.27483)
(2.82100,0.28836)
(2.85200,0.30255)
(2.88300,0.31743)
(2.91400,0.33305)
(2.94500,0.34945)
(2.97600,0.36664)
(3.00700,0.38469)
(3.03800,0.40363)
(3.06900,0.42350)
(3.10000,0.44436)
(3.13100,0.46624)
(3.16200,0.48921)
(3.19300,0.51331)
(3.22400,0.53861)
(3.25500,0.56515)
(3.28600,0.59301)
(3.31700,0.62226)
(3.34800,0.65295)
(3.37900,0.68517)
(3.41000,0.71899)
(3.44100,0.75449)
(3.47200,0.79176)
(3.50300,0.83089)
(3.53400,0.87198)
(3.56500,0.91512)
(3.59600,0.96042)
(3.62700,1.00800)
(3.65800,1.05798)
(3.68900,1.11048)
(3.72000,1.16563)
(3.75100,1.22358)
(3.78200,1.28449)
(3.81300,1.34850)
(3.84400,1.41579)
(3.87500,1.48655)
(3.90600,1.56097)
(3.93700,1.63919)
(3.96800,1.72036)
(3.99900,1.80229)
(4.03000,1.88285)
(4.06100,1.96066)
(4.09200,2.03496)
(4.12300,2.10538)
(4.15400,2.17177)
(4.18500,2.23407)
(4.21600,2.29229)
(4.24700,2.34645)
(4.27800,2.39659)
(4.30900,2.44273)
(4.34000,2.48489)
(4.37100,2.52309)
(4.40200,2.55733)
(4.43300,2.58764)
(4.46400,2.61400)
(4.49500,2.63644)
(4.52600,2.65496)
(4.55700,2.66957)
(4.58800,2.68031)
(4.61900,2.68720)
(4.65000,2.69029)
(4.68100,2.68964)
(4.71200,2.68534)
(4.74300,2.67747)
(4.77400,2.66617)
(4.80500,2.65158)
(4.83600,2.63388)
(4.86700,2.61330)
(4.89800,2.59008)
(4.92900,2.56453)
(4.96000,2.53700)
(4.99100,2.50790)
(5.02200,2.47771)
(5.05300,2.44696)
(5.08400,2.41629)
(5.11500,2.38639)
(5.14600,2.35804)
(5.17700,2.33208)
(5.20800,2.30940)
(5.23900,2.29083)
(5.27000,2.27704)
(5.30100,2.26830)
(5.33200,2.26413)
(5.36300,2.26301)
(5.39400,2.26294)
(5.42500,2.26294)
(5.45600,2.26294)
(5.48700,2.26294)
(5.51800,2.26294)
(5.54900,2.26294)
(5.58000,2.26294)
(5.61100,2.26294)
(5.64200,2.26294)
(5.67300,2.26294)
(5.70400,2.26294)
(5.73500,2.26294)
(5.76600,2.26294)
(5.79700,2.26294)
(5.82800,2.26294)
(5.85900,2.26294)
(5.89000,2.26294)
(5.92100,2.26294)
(5.95200,2.26294)
(5.98300,2.26294)
(6.01400,2.26294)
(6.04500,2.26294)
(6.07600,2.26294)
(6.10700,2.26294)
(6.13800,2.26294)
(6.16900,2.26294)
(6.20000,2.26294)
};
\end{scope}
\begin{scope}[xshift=7.9cm]
\draw[black!25] (0,0) rectangle (6.2,3.75);
\draw[black!13] (0.0000,0)--(0.0000,3.75) node[below,pos=0,black] {$0$};
\draw[black!13] (1.5500,0)--(1.5500,3.75) node[below,pos=0,black] {$1$};
\draw[black!13] (3.1000,0)--(3.1000,3.75) node[below,pos=0,black] {$2$};
\draw[black!13] (4.6500,0)--(4.6500,3.75) node[below,pos=0,black] {$3$};
\draw[black!13] (6.2000,0)--(6.2000,3.75) node[below,pos=0,black] {$4$};
\draw[black!13] (0,0.0000)--(6.2,0.0000) node[left,pos=0,black] {$1$};
\draw[black!13] (0,0.6696)--(6.2,0.6696) node[left,pos=0,black] {$1.05$};
\draw[black!13] (0,1.3393)--(6.2,1.3393) node[left,pos=0,black] {$1.1$};
\draw[black!13] (0,2.0089)--(6.2,2.0089) node[left,pos=0,black] {$1.15$};
\draw[black!13] (0,2.6786)--(6.2,2.6786) node[left,pos=0,black] {$1.2$};
\draw[black!13] (0,3.3482)--(6.2,3.3482) node[left,pos=0,black] {$1.25$};
\node at (3.1,-.67) {$\omega$};
\node at (3.1,4.14) {$H_R(\omega)$};
\draw[sea,line width=1.15pt] plot coordinates {
(0.00000,3.37145)
(0.07750,3.37013)
(0.15500,3.36619)
(0.23250,3.35963)
(0.31000,3.35046)
(0.38750,3.33870)
(0.46500,3.32438)
(0.54250,3.30752)
(0.62000,3.28816)
(0.69750,3.26633)
(0.77500,3.24209)
(0.85250,3.21547)
(0.93000,3.18653)
(1.00750,3.15533)
(1.08500,3.12192)
(1.16250,3.08638)
(1.24000,3.04876)
(1.31750,3.00915)
(1.39500,2.96763)
(1.47250,2.92426)
(1.55000,2.87913)
(1.62750,2.83232)
(1.70500,2.78394)
(1.78250,2.73405)
(1.86000,2.68277)
(1.93750,2.63017)
(2.01500,2.57636)
(2.09250,2.52143)
(2.17000,2.46549)
(2.24750,2.40862)
(2.32500,2.35093)
(2.40250,2.29253)
(2.48000,2.23349)
(2.55750,2.17394)
(2.63500,2.11397)
(2.71250,2.05366)
(2.79000,1.99314)
(2.86750,1.93248)
(2.94500,1.87178)
(3.02250,1.81114)
(3.10000,1.75065)
(3.17750,1.69039)
(3.25500,1.63046)
(3.33250,1.57094)
(3.41000,1.51191)
(3.48750,1.45345)
(3.56500,1.39563)
(3.64250,1.33854)
(3.72000,1.28223)
(3.79750,1.22678)
(3.87500,1.17226)
(3.95250,1.11871)
(4.03000,1.06619)
(4.10750,1.01477)
(4.18500,0.96448)
(4.26250,0.91537)
(4.34000,0.86749)
(4.41750,0.82087)
(4.49500,0.77554)
(4.57250,0.73153)
(4.65000,0.68888)
(4.72750,0.64759)
(4.80500,0.60769)
(4.88250,0.56920)
(4.96000,0.53212)
(5.03750,0.49647)
(5.11500,0.46224)
(5.19250,0.42943)
(5.27000,0.39805)
(5.34750,0.36808)
(5.42500,0.33952)
(5.50250,0.31235)
(5.58000,0.28656)
(5.65750,0.26213)
(5.73500,0.23904)
(5.81250,0.21727)
(5.89000,0.19679)
(5.96750,0.17757)
(6.04500,0.15958)
(6.12250,0.14279)
(6.20000,0.12718)
};
\draw[berry,line width=.9pt,fill=white] (0.00000,3.37145) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (0.38750,3.33870) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (0.77500,3.24209) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (1.16250,3.08638) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (1.55000,2.87913) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (1.93750,2.63017) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (2.32500,2.35093) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (2.71250,2.05366) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (3.10000,1.75065) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (3.48750,1.45345) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (3.87500,1.17226) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (4.26250,0.91537) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (4.65000,0.68888) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (5.03750,0.49647) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (5.42500,0.33952) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (5.81250,0.21727) circle (1.7pt);
\draw[berry,line width=.9pt,fill=white] (6.20000,0.12718) circle (1.7pt);
\draw[sea,line width=1.15pt] (3.63,3.32)--(4.16,3.32) node[right,black] {$G=0.4$};
\draw[berry,line width=.9pt,fill=white] (3.895,2.85) circle (1.7pt);
\node[anchor=west] at (4.16,2.85) {$G=1.2$};
\end{scope}
\end{tikzpicture}
\par\smallskip
\small Figure 2. Different gradients with the same power spectrum.
\end{minipage}\end{center}

The program \texttt{darboux.py} solves for $t$ backwards and then integrates the transfer equations independently for $f$ and both transformed coefficients. At the $81$ frequencies $\omega=j/20$ from $0$ to $4$, the complex identities for $a$ and $b$ in Theorem \ref{darboux} hold within $3\cdot10^{-13}$ in the finer run. Moving the starting point from $-1-28/G$ to $-1-38/G$ and tightening the relative tolerance from $10^{-10}$ to $10^{-12}$ changes $H_R$ by less than $10^{-11}$. The largest discrepancy between the $2$ computed power spectra on the finer grid is less than $3\cdot10^{-14}$.

Can one still distinguish the sound laws of Table~2 at positive frequency? We apply the cosine bound of Mandelstam and Tamm \cite{MT} to the transfer coefficient. This gives a frequency interval where reflection for one law exceeds the maximum for another monotone exterior.

\begin{samepage}
\begin{prop}\label{positiveband}
On a monotone right arm with increasing $q$ write $S=\sinh\Lambda_R$ and $H(\nu)=1+|b_R(G\nu)|^2$. Put $\kappa_2=-H''(0)/2$. Then $\kappa_2>0$ and
$$S\cos(\nu\sqrt{\kappa_2}/S)\le |b_R(G\nu)|\le S$$
for $0\le \nu\sqrt{\kappa_2}/S\le\pi/2$.
\end{prop}
\end{samepage}

\begin{proof}
Since $q$ increases, the odd ordered integrals in Lemma \ref{beta} give $\beta\ge0$. Normalize $\beta$ by its mass $S$ and let $T$ be $G$ times a variable with this density. The exponential tail gives finite moments, and differentiation of the squared modulus of the characteristic function gives $\kappa_2=S^2{\rm Var}(T)>0$. Center $T$ without changing that modulus. Now $t\mapsto\cos(\min(\sqrt t,\pi))$ is convex for $t\ge0$, since $\sin x-x\cos x\ge0$ on $[0,\pi]$. Apply Jensen's inequality to $\nu^2(T-E(T))^2$ and take the real part of the centered characteristic function. The upper bound follows from total mass.
\end{proof}

For a test use $x=GX/c_h$, put $f(t)=\exp(-t^2/(1-t^2))$ for $|t|<1$ and zero otherwise, and prescribe
$$s(x)=\log(nc/J)=\int_0^x f(t/d)\,dt,\qquad d=\log 2\bigg/\int_0^1 f(t)\,dt$$
on the right. Thus $s'(0)=1$ and $M_R=1/2$. We match the Mach profile, allowing the potential to change with the law. At $\nu=1/2$ the reflected fractions in the order of Table~2 are $0.00940,0.00944,0.01593,0.01568$. The tube of Table~3 gives $0.00692$. For the radial gas we obtain $\kappa_2\simeq0.033575$. Substitution in Proposition \ref{positiveband} gives a lower bound above the frozen maximum up to about $\nu=0.563$, since the reflected fraction increases with $|b_R|$. This frequency estimate uses numerical inputs.

In \texttt{contrast.py} we integrate the equation for $U_+/U_-$ from Lemma \ref{modes} and separately expand the transfer column through degree $2$ in $i\nu$ to compute the curvature. Raising the polynomial degree for $\log(c/c_h)$ as a function of $s$ from $12$ to $18$, moving the start from $10^{-7}$ to $10^{-9}$ and refining the gas and wave solves changes the fractions and curvatures by less than $10^{-9}$.

\section{Integrated powers and amplification}

A quite different use of the powers is to integrate over frequency. This gives geometric information even in the examples with an undetectable gradient. We record the first $2$ trace identities of the scattering system. The first is the nonlinear Plancherel formula, see \cite{K}. For the hierarchy of energy identities see Koch and Tataru \cite{KT}. We include a proof of both identities to fix their constants and to handle the tail at the sonic point.

\begin{samepage}
\begin{thm}\label{trace}
On each side, without a monotonicity assumption, put $I_1=\int_{\mathbb R}\lambda^2\,dp$ and $I_3=\int_{\mathbb R}((\lambda')^2+\lambda^4)\,dp$. Then
$$\int_0^\infty \log H(\omega)\,d\omega=\pi I_1,\qquad
\int_0^\infty \omega^2\log H(\omega)\,d\omega=\pi I_3$$
where $I_1$ is also the integral of $l^2/|p'|$ in physical position on the given side.
\end{thm}
\end{samepage}

\begin{proof}
By Lemma \ref{column} the function $\log|a|$ is bounded harmonic in the upper half-plane and continuous on the boundary. Since $a(iy)>0$ for $y>0$ the Poisson formula and evenness give
$$y\log a(iy)=\frac1\pi\int_0^\infty \frac{y^2}{y^2+\omega^2}\log H(\omega)\,d\omega$$
with a positive kernel. We compute the left side to the required order.

At $\omega=iy$ write $u=C/\Psi$, so $|u|<1$ and
$$u'=-yu+\lambda(1-u^2),\qquad \log a(iy)=\int_{\mathbb R}\lambda u\,dp$$
by the second equation for the column. Convolution on the left with $e^{-yp}{\bf1}_{p\ge0}$ has uniform norm at most $1/y$ on bounded functions. Thus $\|u\|_\infty\le\|\lambda\|_\infty/y$. Put
$$u_0=\lambda/y-\lambda'/y^2+(\lambda''-\lambda^3)/y^3$$
so $u_0'+yu_0-\lambda(1-u_0^2)=O(y^{-3})$ uniformly by Lemma \ref{tails}. The equation for $u-u_0$ has, besides this residual, the term $-\lambda(u+u_0)(u-u_0)$. The same convolution absorbs this term for large $y$ and gives $\|u-u_0\|_\infty=O(y^{-4})$.

Integration against $\lambda$ and integration by parts now give
$$y\log a(iy)=I_1-I_3/y^2+O(y^{-3})$$
because $\int\lambda\lambda'=0$ and $\int\lambda\lambda''=-\int(\lambda')^2$. Apply monotone convergence in the Poisson formula. Subtract the formula from its limit and multiply by $y^2$. The new kernel is $y^2\omega^2/(y^2+\omega^2)$ and monotone convergence gives the second assertion. The change of variable for $I_1$ uses the absolute Jacobian on the left.
\end{proof}

In physical coordinates the integrand in $I_1$ vanishes at the horizon, even though a mode there has infinite travel time. This permits an explicit optimization. Define the increasing coordinate on densities
$$Y(n)=\int_{n_h}^n\frac{1-\alpha(s)}{2s}
 \sqrt{\frac{|c(s)^2-J^2/s^2|}{2c(s)}}\,ds$$
at fixed $g,J$. Thus $Y$ has order $|n-n_h|^{3/2}$ at the sonic density, with its sign given by $n-n_h$.

\begin{samepage}
\begin{prop}\label{width}
Fix an end density $n_s$, the distance $W>0$ by which the gas must have become constant, and $g,J,G>0$. With $n_L<n_h<n_R$ as appropriate, the sharp lower bound for $I_1$ on that side is
$$I_1>\frac{Y(n_s)^2}W$$
and there is no upper bound. Both assertions hold even among monotone profiles agreeing with a prescribed smooth increasing germ at the crossing.
\end{prop}
\end{samepage}

\begin{proof}
In outward distance $x=|X|$ write $Y_s=Y(n_s)$, $y(x)=Y(n(X))/Y_s$. The change of variable gives
$$I_1=Y_s^2\int_0^W y'(x)^2\,dx,\qquad y(0)=0,\qquad y(W)=1$$
since $1/|p'|=|wz|/(2c)$. Cauchy-Schwarz gives the bound. Equality would require a constant derivative, whereas $y'$ tends to zero at the sonic point.

For sharpness let $y_0$ be given by the sonic germ, so $y_0'=O(\sqrt x)$ near $0$. Prescribe $y'$ as a sum of $y_0'$ cut off between $\delta$ and $2\delta$, and a positive constant times a smooth function between $0$ and $1$, zero on $[0,\delta]$ and $[W-\delta,W]$ and equal to $1$ on $[2\delta,W-2\delta]$. Use cutoffs positive in the transition intervals where needed. Choose the constant to give integral $1$. It tends to $1/W$ and $y'$ converges in $L^2$ to $1/W$. Near zero the density is exactly the prescribed germ and elsewhere it is smooth by inversion of $Y$. It is constant near $W$.

For the other assertion retain the germ contribution with small fixed $\delta$ and give the rest of the integral to a positive smooth bump of width tending to zero in the interior. Its squared $L^2$ norm tends to infinity. In both constructions Bernoulli gives the required static potential.
\end{proof}

For the fast transmitted wave the corresponding identity reads
$$\int_0^\infty\log|d(\omega)|^2\,d\omega=\pi(I_{1L}-I_{1R})$$
by Theorem \ref{three}. Thus if $|d(0)|^2\le1$ and $I_{1L}>I_{1R}$, some positive frequency has gain. Since $b_s(\omega)\to0$ by Lemma \ref{beta}, the gain has a maximum at a finite positive frequency. For end states with $|d(0)|^2\le1$, Proposition \ref{width} allows us to arrange $I_{1L}>I_{1R}$ without changing either end or the sonic germ.

There is also a question about the number of frequency intervals with gain. A monotone density need not give a single such interval. Even the number of crossings of the incident power has no bound in terms of the end states.

\begin{samepage}
\begin{thm}\label{bands}
Fix $g,J>0$ and arbitrary end densities $n_L<n_h<n_R$. Fix a smooth increasing sonic germ with $G>0$. In every frequency interval $(\omega_1,\omega_2)$ with $0<\omega_1<\omega_2$, and for each integer $m_0\ge1$, there is a smooth monotone guide with these data for which $|d|^2-1$ changes sign at least $m_0$ times in $(\omega_1,\omega_2)$.
\end{thm}
\end{samepage}

\begin{proof}
First suppose $\Lambda_R>-\Lambda_L$. In the travel coordinate approximate the right transition by $2$ thin layers of equal mass $\Lambda_R/2$ at distance $T$ apart, and the left by a single layer of mass $\Lambda_L$. For a layer of mass $h$ at $p_0$ the limiting transfer is
$$M(h,p_0)=\begin{pmatrix}
 \cosh h&e^{-i\omega p_0}\sinh h\\
 e^{i\omega p_0}\sinh h&\cosh h
\end{pmatrix}$$
by exponentiating the phase matrix. Indeed take a smooth bump of integral $h$, constant sign and width $\delta$ about $p_0$. Replacing the phases on its support by their values at $p_0$ costs $O(\omega_2\delta |h|)$ in the integral of the matrix norm. The resulting transfer error tends uniformly to zero by the integral equation and Gronwall's inequality.

Multiplication gives the limiting powers
$$H_R=1+\sinh^2\Lambda_R\cos^2(\omega T/2),\qquad
 H_L=1+\sinh^2\Lambda_L$$
regardless of the starting positions. At consecutive points $\omega=j\pi/T$ the quotient $H_L/H_R$ alternates strictly about $1$. Choose $T$ so the interval contains at least $m_0+1$ consecutive points. If $-\Lambda_L>\Lambda_R$ split the left side instead. In case of equality first split off a small positive mass on the right, with a smooth density spread over a long interval preceding the remaining right layer. Its transfer tends uniformly to the identity on $[\omega_1,\omega_2]$. In fact dilating a fixed bump by a factor $A$ while preserving its integral replaces $\omega$ by $A\omega$ up to phases. The off-diagonal entry tends to zero by Lemma \ref{beta}, whose integrability argument applies also to a compact bump. The diagonal entry tends to $1$ by the even series, each nonconstant term tending to zero by Fourier decay in the first variable. Thus the remaining right mass is strictly smaller than $-\Lambda_L$ and the left can be split as before.

Finally realize these approximations by smooth guides. In the $p$ coordinate retain the prescribed germ up to a sufficiently negative point on each side and cut its $\lambda$ smoothly to zero over the next unit interval. Its $L^1$ norm is arbitrarily small. Correct the layer masses by this small amount to keep their prescribed totals and place the layers farther out. All terms have the appropriate sign on each side. The transfer error from the germ and mass corrections is arbitrarily small by the same integral estimate, so all strict comparisons at the chosen frequencies persist.

Recover $q$ by integrating $\lambda$ and $n$ by the increasing sound coordinate $q=\sqrt{n/c}$. The values lie between the prescribed endpoints. Integrate $dX/dp=wz/(z-w)$ starting with the retained germ. The sign of this derivative is fixed on each side, and it is a nonzero constant sufficiently far out. This gives a smooth profile on the line. The signs at consecutive sample points imply the claim by continuity and real analyticity.
\end{proof}

The freedom used here is the separation of the transitions. The statement imposes no upper bound on the length of the variable part of the guide.

We test the regular incident column and both trace identities at the sonic state of Table~3. The end states here are different. In units $\hbar=m=g=1$ take
$$Q(X)=1+0.6\,\frac{\int_0^X f(t)\,dt}{\int_0^1 f(t)\,dt},\qquad f(t)=\begin{cases}\exp(-t^2/(1-t^2))&|t|<1\\0&|t|\geq1\end{cases}$$
and set $J=n(1)c(1)$, with the argument here denoting $Q$. This gives $J\simeq0.39250138$ and $G\simeq1.55679620$. At $\nu=1$ the $3$ numbers $|r|^2,|d|^2,|e|^2$ are about $0.004302,1.041075,0.045376$. The excess $|d|^2-1=|e|^2-|r|^2$ has increased from $0.035556$ at zero, even though both terms in the difference have decreased.

For the tube conversion in Table~3 an arbitrary stretch $\ell$ assigns the transition the length $2\ell\ell_g$ and the gradient $1.55679620\,v_g/(\ell\ell_g)$. Thus $\ell=200$ gives a transition of about $104.5\ \mu{\rm m}$ and a gradient about $83.4$ per second. The upper frequencies test the Euler identities outside the expected acoustic regime.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,line join=round,line cap=round]
\begin{scope}[xshift=0cm]
\draw[black!25] (0,0) rectangle (6.2,4);
\draw[black!13] (0.0000,0)--(0.0000,4) node[below,pos=0,black] {$0$};
\draw[black!13] (1.0333,0)--(1.0333,4) node[below,pos=0,black] {$0.5$};
\draw[black!13] (2.0667,0)--(2.0667,4) node[below,pos=0,black] {$1$};
\draw[black!13] (3.1000,0)--(3.1000,4) node[below,pos=0,black] {$1.5$};
\draw[black!13] (4.1333,0)--(4.1333,4) node[below,pos=0,black] {$2$};
\draw[black!13] (5.1667,0)--(5.1667,4) node[below,pos=0,black] {$2.5$};
\draw[black!13] (6.2000,0)--(6.2000,4) node[below,pos=0,black] {$3$};
\draw[black!13] (0,0.0000)--(6.2,0.0000) node[left,pos=0,black] {$0\%$};
\draw[black!13] (0,1.2308)--(6.2,1.2308) node[left,pos=0,black] {$2\%$};
\draw[black!13] (0,2.4615)--(6.2,2.4615) node[left,pos=0,black] {$4\%$};
\draw[black!13] (0,3.6923)--(6.2,3.6923) node[left,pos=0,black] {$6\%$};
\node at (3.1,-.74) {$\nu=\omega/G$};
\draw[sea,line width=1.15pt] (0.34,4.40)--(0.82,4.40) node[right] {$|r|^2$};
\draw[sea,line width=1.15pt] plot coordinates {
(0.00000,1.56612)
(0.02250,1.56573)
(0.04525,1.56454)
(0.06825,1.56253)
(0.09150,1.55968)
(0.11500,1.55596)
(0.13876,1.55136)
(0.16277,1.54586)
(0.18705,1.53943)
(0.21159,1.53207)
(0.23640,1.52375)
(0.26148,1.51448)
(0.28683,1.50424)
(0.31246,1.49302)
(0.33836,1.48081)
(0.36455,1.46763)
(0.39103,1.45346)
(0.41779,1.43832)
(0.44484,1.42221)
(0.47219,1.40513)
(0.49984,1.38711)
(0.52779,1.36816)
(0.55604,1.34830)
(0.58460,1.32755)
(0.61347,1.30593)
(0.64265,1.28349)
(0.67216,1.26024)
(0.70198,1.23622)
(0.73213,1.21148)
(0.76261,1.18605)
(0.79341,1.15997)
(0.82456,1.13330)
(0.85604,1.10608)
(0.88787,1.07835)
(0.92004,1.05019)
(0.95256,1.02163)
(0.98544,0.99273)
(1.01868,0.96355)
(1.05227,0.93415)
(1.08624,0.90459)
(1.12057,0.87492)
(1.15528,0.84521)
(1.19036,0.81551)
(1.22583,0.78588)
(1.26168,0.75638)
(1.29792,0.72706)
(1.33456,0.69798)
(1.37160,0.66920)
(1.40904,0.64076)
(1.44689,0.61272)
(1.48515,0.58511)
(1.52382,0.55800)
(1.56292,0.53141)
(1.60244,0.50539)
(1.64240,0.47997)
(1.68279,0.45519)
(1.72362,0.43108)
(1.76489,0.40766)
(1.80661,0.38496)
(1.84879,0.36299)
(1.89143,0.34178)
(1.93453,0.32134)
(1.97810,0.30168)
(2.02214,0.28280)
(2.06667,0.26471)
(2.11168,0.24741)
(2.15717,0.23089)
(2.20317,0.21516)
(2.24966,0.20021)
(2.29667,0.18602)
(2.34418,0.17258)
(2.39221,0.15989)
(2.44077,0.14791)
(2.48985,0.13664)
(2.53947,0.12605)
(2.58962,0.11612)
(2.64033,0.10684)
(2.69158,0.09817)
(2.74340,0.09009)
(2.79577,0.08259)
(2.84872,0.07562)
(2.90225,0.06917)
(2.95636,0.06321)
(3.01105,0.05771)
(3.06635,0.05265)
(3.12224,0.04800)
(3.17874,0.04374)
(3.23586,0.03984)
(3.29360,0.03628)
(3.35197,0.03303)
(3.41098,0.03008)
(3.47063,0.02739)
(3.53092,0.02495)
(3.59188,0.02275)
(3.65349,0.02075)
(3.71578,0.01894)
(3.77875,0.01731)
(3.84240,0.01584)
(3.90675,0.01451)
(3.97179,0.01331)
(4.03755,0.01223)
(4.10402,0.01126)
(4.17121,0.01038)
(4.23914,0.00959)
(4.30780,0.00887)
(4.37722,0.00822)
(4.44739,0.00763)
(4.51832,0.00709)
(4.59003,0.00660)
(4.66251,0.00615)
(4.73579,0.00574)
(4.80986,0.00537)
(4.88474,0.00502)
(4.96044,0.00470)
(5.03696,0.00440)
(5.11431,0.00412)
(5.19251,0.00386)
(5.27156,0.00362)
(5.35146,0.00339)
(5.43224,0.00318)
(5.51390,0.00298)
(5.59645,0.00280)
(5.67989,0.00262)
(5.76425,0.00245)
(5.84952,0.00230)
(5.93572,0.00215)
(6.02286,0.00201)
(6.11095,0.00188)
(6.20000,0.00176)
};
\draw[gold,line width=1.15pt] (2.19,4.40)--(2.67,4.40) node[right] {$|d|^2-1$};
\draw[gold,line width=1.15pt] plot coordinates {
(0.00000,2.18804)
(0.02250,2.18824)
(0.04525,2.18882)
(0.06825,2.18981)
(0.09150,2.19121)
(0.11500,2.19304)
(0.13876,2.19530)
(0.16277,2.19800)
(0.18705,2.20115)
(0.21159,2.20474)
(0.23640,2.20879)
(0.26148,2.21329)
(0.28683,2.21825)
(0.31246,2.22367)
(0.33836,2.22953)
(0.36455,2.23584)
(0.39103,2.24258)
(0.41779,2.24975)
(0.44484,2.25733)
(0.47219,2.26532)
(0.49984,2.27369)
(0.52779,2.28243)
(0.55604,2.29151)
(0.58460,2.30092)
(0.61347,2.31062)
(0.64265,2.32060)
(0.67216,2.33081)
(0.70198,2.34124)
(0.73213,2.35185)
(0.76261,2.36260)
(0.79341,2.37345)
(0.82456,2.38437)
(0.85604,2.39533)
(0.88787,2.40626)
(0.92004,2.41715)
(0.95256,2.42794)
(0.98544,2.43859)
(1.01868,2.44905)
(1.05227,2.45929)
(1.08624,2.46926)
(1.12057,2.47891)
(1.15528,2.48821)
(1.19036,2.49711)
(1.22583,2.50556)
(1.26168,2.51353)
(1.29792,2.52098)
(1.33456,2.52788)
(1.37160,2.53418)
(1.40904,2.53985)
(1.44689,2.54487)
(1.48515,2.54919)
(1.52382,2.55281)
(1.56292,2.55568)
(1.60244,2.55780)
(1.64240,2.55913)
(1.68279,2.55968)
(1.72362,2.55941)
(1.76489,2.55833)
(1.80661,2.55643)
(1.84879,2.55370)
(1.89143,2.55013)
(1.93453,2.54575)
(1.97810,2.54053)
(2.02214,2.53451)
(2.06667,2.52767)
(2.11168,2.52004)
(2.15717,2.51164)
(2.20317,2.50247)
(2.24966,2.49255)
(2.29667,2.48192)
(2.34418,2.47059)
(2.39221,2.45858)
(2.44077,2.44592)
(2.48985,2.43264)
(2.53947,2.41876)
(2.58962,2.40433)
(2.64033,2.38935)
(2.69158,2.37387)
(2.74340,2.35792)
(2.79577,2.34153)
(2.84872,2.32472)
(2.90225,2.30753)
(2.95636,2.28999)
(3.01105,2.27213)
(3.06635,2.25399)
(3.12224,2.23558)
(3.17874,2.21693)
(3.23586,2.19808)
(3.29360,2.17906)
(3.35197,2.15988)
(3.41098,2.14057)
(3.47063,2.12116)
(3.53092,2.10166)
(3.59188,2.08211)
(3.65349,2.06251)
(3.71578,2.04288)
(3.77875,2.02326)
(3.84240,2.00364)
(3.90675,1.98405)
(3.97179,1.96450)
(4.03755,1.94500)
(4.10402,1.92557)
(4.17121,1.90621)
(4.23914,1.88693)
(4.30780,1.86774)
(4.37722,1.84866)
(4.44739,1.82968)
(4.51832,1.81082)
(4.59003,1.79207)
(4.66251,1.77345)
(4.73579,1.75495)
(4.80986,1.73658)
(4.88474,1.71834)
(4.96044,1.70024)
(5.03696,1.68227)
(5.11431,1.66444)
(5.19251,1.64674)
(5.27156,1.62919)
(5.35146,1.61177)
(5.43224,1.59449)
(5.51390,1.57736)
(5.59645,1.56036)
(5.67989,1.54349)
(5.76425,1.52677)
(5.84952,1.51019)
(5.93572,1.49374)
(6.02286,1.47743)
(6.11095,1.46125)
(6.20000,1.44521)
};
\draw[berry,line width=1.1pt,dash pattern=on 3.5pt off 1.65pt] (4.65,4.40)--(5.13,4.40) node[right] {$|e|^2$};
\draw[berry,line width=1.1pt,dash pattern=on 3.5pt off 1.65pt] plot coordinates {
(0.00000,3.75416)
(0.02250,3.75396)
(0.04525,3.75336)
(0.06825,3.75234)
(0.09150,3.75089)
(0.11500,3.74900)
(0.13876,3.74666)
(0.16277,3.74386)
(0.18705,3.74058)
(0.21159,3.73681)
(0.23640,3.73254)
(0.26148,3.72777)
(0.28683,3.72249)
(0.31246,3.71668)
(0.33836,3.71034)
(0.36455,3.70346)
(0.39103,3.69604)
(0.41779,3.68807)
(0.44484,3.67954)
(0.47219,3.67045)
(0.49984,3.66080)
(0.52779,3.65059)
(0.55604,3.63981)
(0.58460,3.62846)
(0.61347,3.61656)
(0.64265,3.60408)
(0.67216,3.59105)
(0.70198,3.57747)
(0.73213,3.56333)
(0.76261,3.54864)
(0.79341,3.53342)
(0.82456,3.51767)
(0.85604,3.50140)
(0.88787,3.48462)
(0.92004,3.46734)
(0.95256,3.44956)
(0.98544,3.43132)
(1.01868,3.41261)
(1.05227,3.39344)
(1.08624,3.37385)
(1.12057,3.35384)
(1.15528,3.33342)
(1.19036,3.31261)
(1.22583,3.29144)
(1.26168,3.26991)
(1.29792,3.24804)
(1.33456,3.22586)
(1.37160,3.20338)
(1.40904,3.18061)
(1.44689,3.15758)
(1.48515,3.13431)
(1.52382,3.11080)
(1.56292,3.08709)
(1.60244,3.06318)
(1.64240,3.03910)
(1.68279,3.01487)
(1.72362,2.99049)
(1.76489,2.96599)
(1.80661,2.94139)
(1.84879,2.91669)
(1.89143,2.89192)
(1.93453,2.86709)
(1.97810,2.84221)
(2.02214,2.81730)
(2.06667,2.79238)
(2.11168,2.76745)
(2.15717,2.74253)
(2.20317,2.71763)
(2.24966,2.69276)
(2.29667,2.66794)
(2.34418,2.64317)
(2.39221,2.61846)
(2.44077,2.59383)
(2.48985,2.56928)
(2.53947,2.54481)
(2.58962,2.52045)
(2.64033,2.49619)
(2.69158,2.47204)
(2.74340,2.44802)
(2.79577,2.42411)
(2.84872,2.40034)
(2.90225,2.37670)
(2.95636,2.35320)
(3.01105,2.32984)
(3.06635,2.30663)
(3.12224,2.28358)
(3.17874,2.26067)
(3.23586,2.23792)
(3.29360,2.21534)
(3.35197,2.19291)
(3.41098,2.17065)
(3.47063,2.14855)
(3.53092,2.12662)
(3.59188,2.10485)
(3.65349,2.08325)
(3.71578,2.06183)
(3.77875,2.04057)
(3.84240,2.01948)
(3.90675,1.99856)
(3.97179,1.97781)
(4.03755,1.95724)
(4.10402,1.93683)
(4.17121,1.91659)
(4.23914,1.89652)
(4.30780,1.87661)
(4.37722,1.85688)
(4.44739,1.83731)
(4.51832,1.81791)
(4.59003,1.79867)
(4.66251,1.77960)
(4.73579,1.76069)
(4.80986,1.74194)
(4.88474,1.72336)
(4.96044,1.70493)
(5.03696,1.68667)
(5.11431,1.66856)
(5.19251,1.65060)
(5.27156,1.63281)
(5.35146,1.61516)
(5.43224,1.59768)
(5.51390,1.58034)
(5.59645,1.56315)
(5.67989,1.54611)
(5.76425,1.52923)
(5.84952,1.51248)
(5.93572,1.49589)
(6.02286,1.47944)
(6.11095,1.46313)
(6.20000,1.44697)
};
\end{scope}
\begin{scope}[xshift=7.85cm]
\draw[black!25] (0,0) rectangle (6.2,4);
\draw[black!13] (0.0000,0)--(0.0000,4) node[below,pos=0,black] {$0$};
\draw[black!13] (0.8857,0)--(0.8857,4) node[below,pos=0,black] {$1$};
\draw[black!13] (1.7714,0)--(1.7714,4) node[below,pos=0,black] {$3$};
\draw[black!13] (2.6571,0)--(2.6571,4) node[below,pos=0,black] {$7$};
\draw[black!13] (3.5429,0)--(3.5429,4) node[below,pos=0,black] {$15$};
\draw[black!13] (4.4286,0)--(4.4286,4) node[below,pos=0,black] {$31$};
\draw[black!13] (5.3143,0)--(5.3143,4) node[below,pos=0,black] {$63$};
\draw[black!13] (6.2000,0)--(6.2000,4) node[below,pos=0,black] {$127$};
\draw[black!13] (0,0.0000)--(6.2,0.0000) node[left,pos=0,black] {$0\%$};
\draw[black!13] (0,0.9524)--(6.2,0.9524) node[left,pos=0,black] {$25\%$};
\draw[black!13] (0,1.9048)--(6.2,1.9048) node[left,pos=0,black] {$50\%$};
\draw[black!13] (0,2.8571)--(6.2,2.8571) node[left,pos=0,black] {$75\%$};
\draw[black!13] (0,3.8095)--(6.2,3.8095) node[left,pos=0,black] {$100\%$};
\node at (3.1,-.74) {$\nu=\omega/G$};
\draw[sea,line width=1.15pt] (1.60,4.40)--(2.08,4.40) node[right] {$H_R$};
\draw[sea,line width=1.15pt] plot coordinates {
(0.00000,0.00000)
(0.02768,0.12692)
(0.05536,0.25634)
(0.08304,0.38804)
(0.11071,0.52173)
(0.13839,0.65712)
(0.16607,0.79386)
(0.19375,0.93159)
(0.22143,1.06991)
(0.24911,1.20841)
(0.27679,1.34663)
(0.30446,1.48412)
(0.33214,1.62040)
(0.35982,1.75500)
(0.38750,1.88742)
(0.41518,2.01720)
(0.44286,2.14387)
(0.47054,2.26698)
(0.49821,2.38611)
(0.52589,2.50088)
(0.55357,2.61093)
(0.58125,2.71596)
(0.60893,2.81571)
(0.63661,2.90997)
(0.66429,2.99859)
(0.69196,3.08147)
(0.71964,3.15857)
(0.74732,3.22989)
(0.77500,3.29552)
(0.80268,3.35556)
(0.83036,3.41018)
(0.85804,3.45957)
(0.88571,3.50398)
(0.91339,3.54367)
(0.94107,3.57893)
(0.96875,3.61009)
(0.99643,3.63745)
(1.02411,3.66133)
(1.05179,3.68208)
(1.07946,3.70000)
(1.10714,3.71541)
(1.13482,3.72859)
(1.16250,3.73983)
(1.19018,3.74939)
(1.21786,3.75749)
(1.24554,3.76436)
(1.27321,3.77018)
(1.30089,3.77511)
(1.32857,3.77931)
(1.35625,3.78290)
(1.38393,3.78599)
(1.41161,3.78865)
(1.43929,3.79097)
(1.46696,3.79300)
(1.49464,3.79479)
(1.52232,3.79638)
(1.55000,3.79779)
(1.57768,3.79906)
(1.60536,3.80019)
(1.63304,3.80121)
(1.66071,3.80213)
(1.68839,3.80295)
(1.71607,3.80368)
(1.74375,3.80434)
(1.77143,3.80493)
(1.79911,3.80546)
(1.82679,3.80593)
(1.85446,3.80635)
(1.88214,3.80672)
(1.90982,3.80705)
(1.93750,3.80734)
(1.96518,3.80759)
(1.99286,3.80782)
(2.02054,3.80803)
(2.04821,3.80820)
(2.07589,3.80836)
(2.10357,3.80850)
(2.13125,3.80863)
(2.15893,3.80874)
(2.18661,3.80883)
(2.21429,3.80892)
(2.24196,3.80899)
(2.26964,3.80906)
(2.29732,3.80912)
(2.32500,3.80917)
(2.35268,3.80921)
(2.38036,3.80925)
(2.40804,3.80929)
(2.43571,3.80932)
(2.46339,3.80934)
(2.49107,3.80937)
(2.51875,3.80939)
(2.54643,3.80941)
(2.57411,3.80942)
(2.60179,3.80944)
(2.62946,3.80945)
(2.65714,3.80946)
(2.68482,3.80947)
(2.71250,3.80947)
(2.74018,3.80948)
(2.76786,3.80949)
(2.79554,3.80949)
(2.82321,3.80950)
(2.85089,3.80950)
(2.87857,3.80950)
(2.90625,3.80951)
(2.93393,3.80951)
(2.96161,3.80951)
(2.98929,3.80951)
(3.01696,3.80951)
(3.04464,3.80952)
(3.07232,3.80952)
(3.10000,3.80952)
(3.12768,3.80952)
(3.15536,3.80952)
(3.18304,3.80952)
(3.21071,3.80952)
(3.23839,3.80952)
(3.26607,3.80952)
(3.29375,3.80952)
(3.32143,3.80952)
(3.34911,3.80952)
(3.37679,3.80952)
(3.40446,3.80952)
(3.43214,3.80952)
(3.45982,3.80952)
(3.48750,3.80952)
(3.51518,3.80952)
(3.54286,3.80952)
(3.57054,3.80952)
(3.59821,3.80952)
(3.62589,3.80952)
(3.65357,3.80952)
(3.68125,3.80952)
(3.70893,3.80952)
(3.73661,3.80952)
(3.76429,3.80952)
(3.79196,3.80952)
(3.81964,3.80952)
(3.84732,3.80952)
(3.87500,3.80952)
(3.90268,3.80952)
(3.93036,3.80952)
(3.95804,3.80952)
(3.98571,3.80952)
(4.01339,3.80952)
(4.04107,3.80952)
(4.06875,3.80952)
(4.09643,3.80952)
(4.12411,3.80952)
(4.15179,3.80952)
(4.17946,3.80952)
(4.20714,3.80952)
(4.23482,3.80952)
(4.26250,3.80952)
(4.29018,3.80952)
(4.31786,3.80952)
(4.34554,3.80952)
(4.37321,3.80952)
(4.40089,3.80952)
(4.42857,3.80952)
(4.45625,3.80952)
(4.48393,3.80952)
(4.51161,3.80952)
(4.53929,3.80952)
(4.56696,3.80952)
(4.59464,3.80952)
(4.62232,3.80952)
(4.65000,3.80952)
(4.67768,3.80952)
(4.70536,3.80952)
(4.73304,3.80952)
(4.76071,3.80952)
(4.78839,3.80952)
(4.81607,3.80952)
(4.84375,3.80952)
(4.87143,3.80952)
(4.89911,3.80952)
(4.92679,3.80952)
(4.95446,3.80952)
(4.98214,3.80952)
(5.00982,3.80952)
(5.03750,3.80952)
(5.06518,3.80952)
(5.09286,3.80952)
(5.12054,3.80952)
(5.14821,3.80952)
(5.17589,3.80952)
(5.20357,3.80952)
(5.23125,3.80952)
(5.25893,3.80952)
(5.28661,3.80952)
(5.31429,3.80952)
(5.34196,3.80952)
(5.36964,3.80952)
(5.39732,3.80952)
(5.42500,3.80952)
(5.45268,3.80952)
(5.48036,3.80952)
(5.50804,3.80952)
(5.53571,3.80952)
(5.56339,3.80952)
(5.59107,3.80952)
(5.61875,3.80952)
(5.64643,3.80952)
(5.67411,3.80952)
(5.70179,3.80952)
(5.72946,3.80952)
(5.75714,3.80952)
(5.78482,3.80952)
(5.81250,3.80952)
(5.84018,3.80952)
(5.86786,3.80952)
(5.89554,3.80952)
(5.92321,3.80952)
(5.95089,3.80952)
(5.97857,3.80952)
(6.00625,3.80952)
(6.03393,3.80952)
(6.06161,3.80952)
(6.08929,3.80952)
(6.11696,3.80952)
(6.14464,3.80952)
(6.17232,3.80952)
(6.20000,3.80952)
};
\draw[berry,line width=1.1pt,dash pattern=on 3.5pt off 1.65pt] (3.55,4.40)--(4.03,4.40) node[right] {$H_L$};
\draw[berry,line width=1.1pt,dash pattern=on 3.5pt off 1.65pt] plot coordinates {
(0.00000,0.00000)
(0.02768,0.01807)
(0.05536,0.03652)
(0.08304,0.05536)
(0.11071,0.07458)
(0.13839,0.09418)
(0.16607,0.11416)
(0.19375,0.13451)
(0.22143,0.15523)
(0.24911,0.17630)
(0.27679,0.19773)
(0.30446,0.21949)
(0.33214,0.24159)
(0.35982,0.26401)
(0.38750,0.28673)
(0.41518,0.30976)
(0.44286,0.33307)
(0.47054,0.35665)
(0.49821,0.38048)
(0.52589,0.40457)
(0.55357,0.42889)
(0.58125,0.45342)
(0.60893,0.47816)
(0.63661,0.50310)
(0.66429,0.52822)
(0.69196,0.55350)
(0.71964,0.57894)
(0.74732,0.60454)
(0.77500,0.63026)
(0.80268,0.65612)
(0.83036,0.68209)
(0.85804,0.70818)
(0.88571,0.73436)
(0.91339,0.76065)
(0.94107,0.78702)
(0.96875,0.81347)
(0.99643,0.84000)
(1.02411,0.86661)
(1.05179,0.89328)
(1.07946,0.92001)
(1.10714,0.94680)
(1.13482,0.97365)
(1.16250,1.00055)
(1.19018,1.02750)
(1.21786,1.05449)
(1.24554,1.08153)
(1.27321,1.10861)
(1.30089,1.13573)
(1.32857,1.16288)
(1.35625,1.19006)
(1.38393,1.21727)
(1.41161,1.24451)
(1.43929,1.27178)
(1.46696,1.29907)
(1.49464,1.32637)
(1.52232,1.35370)
(1.55000,1.38104)
(1.57768,1.40840)
(1.60536,1.43576)
(1.63304,1.46313)
(1.66071,1.49051)
(1.68839,1.51789)
(1.71607,1.54527)
(1.74375,1.57264)
(1.77143,1.60001)
(1.79911,1.62737)
(1.82679,1.65472)
(1.85446,1.68205)
(1.88214,1.70937)
(1.90982,1.73666)
(1.93750,1.76393)
(1.96518,1.79117)
(1.99286,1.81838)
(2.02054,1.84556)
(2.04821,1.87269)
(2.07589,1.89979)
(2.10357,1.92684)
(2.13125,1.95384)
(2.15893,1.98078)
(2.18661,2.00767)
(2.21429,2.03450)
(2.24196,2.06127)
(2.26964,2.08797)
(2.29732,2.11459)
(2.32500,2.14114)
(2.35268,2.16761)
(2.38036,2.19399)
(2.40804,2.22028)
(2.43571,2.24648)
(2.46339,2.27258)
(2.49107,2.29858)
(2.51875,2.32447)
(2.54643,2.35025)
(2.57411,2.37592)
(2.60179,2.40147)
(2.62946,2.42689)
(2.65714,2.45218)
(2.68482,2.47734)
(2.71250,2.50236)
(2.74018,2.52724)
(2.76786,2.55197)
(2.79554,2.57654)
(2.82321,2.60096)
(2.85089,2.62522)
(2.87857,2.64931)
(2.90625,2.67324)
(2.93393,2.69698)
(2.96161,2.72055)
(2.98929,2.74393)
(3.01696,2.76712)
(3.04464,2.79012)
(3.07232,2.81292)
(3.10000,2.83551)
(3.12768,2.85790)
(3.15536,2.88007)
(3.18304,2.90203)
(3.21071,2.92377)
(3.23839,2.94529)
(3.26607,2.96657)
(3.29375,2.98762)
(3.32143,3.00843)
(3.34911,3.02900)
(3.37679,3.04933)
(3.40446,3.06941)
(3.43214,3.08923)
(3.45982,3.10880)
(3.48750,3.12810)
(3.51518,3.14714)
(3.54286,3.16592)
(3.57054,3.18442)
(3.59821,3.20266)
(3.62589,3.22061)
(3.65357,3.23829)
(3.68125,3.25568)
(3.70893,3.27279)
(3.73661,3.28961)
(3.76429,3.30614)
(3.79196,3.32238)
(3.81964,3.33833)
(3.84732,3.35398)
(3.87500,3.36933)
(3.90268,3.38439)
(3.93036,3.39915)
(3.95804,3.41360)
(3.98571,3.42776)
(4.01339,3.44161)
(4.04107,3.45516)
(4.06875,3.46840)
(4.09643,3.48134)
(4.12411,3.49398)
(4.15179,3.50632)
(4.17946,3.51835)
(4.20714,3.53008)
(4.23482,3.54151)
(4.26250,3.55264)
(4.29018,3.56346)
(4.31786,3.57400)
(4.34554,3.58423)
(4.37321,3.59417)
(4.40089,3.60382)
(4.42857,3.61318)
(4.45625,3.62225)
(4.48393,3.63104)
(4.51161,3.63954)
(4.53929,3.64777)
(4.56696,3.65572)
(4.59464,3.66339)
(4.62232,3.67080)
(4.65000,3.67794)
(4.67768,3.68483)
(4.70536,3.69145)
(4.73304,3.69782)
(4.76071,3.70395)
(4.78839,3.70983)
(4.81607,3.71547)
(4.84375,3.72088)
(4.87143,3.72605)
(4.89911,3.73101)
(4.92679,3.73574)
(4.95446,3.74026)
(4.98214,3.74457)
(5.00982,3.74868)
(5.03750,3.75259)
(5.06518,3.75630)
(5.09286,3.75984)
(5.12054,3.76319)
(5.14821,3.76636)
(5.17589,3.76937)
(5.20357,3.77221)
(5.23125,3.77489)
(5.25893,3.77742)
(5.28661,3.77981)
(5.31429,3.78205)
(5.34196,3.78416)
(5.36964,3.78613)
(5.39732,3.78799)
(5.42500,3.78972)
(5.45268,3.79134)
(5.48036,3.79285)
(5.50804,3.79426)
(5.53571,3.79557)
(5.56339,3.79679)
(5.59107,3.79792)
(5.61875,3.79897)
(5.64643,3.79993)
(5.67411,3.80083)
(5.70179,3.80165)
(5.72946,3.80241)
(5.75714,3.80310)
(5.78482,3.80374)
(5.81250,3.80432)
(5.84018,3.80485)
(5.86786,3.80534)
(5.89554,3.80578)
(5.92321,3.80618)
(5.95089,3.80655)
(5.97857,3.80687)
(6.00625,3.80717)
(6.03393,3.80744)
(6.06161,3.80768)
(6.08929,3.80790)
(6.11696,3.80809)
(6.14464,3.80826)
(6.17232,3.80842)
(6.20000,3.80856)
};
\end{scope}
\end{tikzpicture}
\par\smallskip\small Figure 3. Outgoing power fractions and cumulative integrals in the incident experiment.
\end{minipage}\end{center}
\noindent
The right panel gives the fraction of each spatial trace $\pi\int l^2/|p'|\,dX$ accounted for by integrating $\log H_R$ or $\log H_L$ up to $G\nu$. At $\nu=1$ the fractions are $92\%$ on the right and $19\%$ on the left. At $\nu=31$ the left trace still has about $5\%$ to come.

The program \texttt{scattering.py} integrates the regular column in $\log|X|$ after removing the common phase $e^{i\omega s_-}$. Increasing the dressing order from $32$ to $64$, the interpolation degree from $24$ to $40$ and the number of spline intervals from $8192$ to $16384$, with a smaller starting distance and tighter integration tolerance, changes the complex amplitudes on the common grid through $\nu=63$ by less than $3\cdot10^{-10}$. Direct spatial quadrature gives $0.02636852865$ and $0.43641906685$ on the right and left. In Simpson quadrature through $\nu=1023$, halving the mesh in $\log_2(1+\nu)$ from $1/32$ to $1/64$ reduces the larger absolute discrepancy from about $1.2\cdot10^{-9}$ to below $8\cdot10^{-11}$. These are floating point comparisons with a finite frequency cutoff.

The second identity of Theorem \ref{trace} is more sensitive to the upper cutoff. At $\nu=31$ we have only $38.64\%$ of the second integral on the left, compared with $94.85\%$ of the first. To compute the spatial side put $A(Q)=(c^2-u^2)(1-\alpha)/(4c^2)$ at fixed current. Since $d\log n/dQ=1/c$ and $D_p=((c^2-u^2)/(2c))\partial_X$, we get
$$\lambda=A(Q)Q',\qquad D_p\lambda=\frac{c^2-u^2}{2c}\left(\frac{dA}{dQ}(Q')^2+A(Q)Q''\right)$$
where the primes on $Q$ denote position derivatives. At the Gauss nodes \texttt{scattering.py} evaluates $dA/dQ$ by taking the imaginary part of $A(Q+ih)$ divided by $h=10^{-20}$ in the discretized dressing equations. This gives $\pi I_3$ about $0.02245409712$ on the right and $225.17956539$ on the left. Integrating $\omega^2\log H_s(\omega)$ for $s=R,L$ through $\nu=2047$ with the finer mesh gives relative discrepancies below $5\cdot10^{-9}$ on both sides.

We can also use this experiment to try to recover $G$ from the right alone. The program \texttt{delay.py} takes the reflected fraction $|r|^2$, forms $|r|^2/(1-|r|^2)$ and takes its cosine transform divided by $\pi$. The transformation uses physical frequency in the dimensionless gas units. The delay step is $1$. The exact gradient from the density derivative is $1.55679620$ to the precision shown.

\begin{center}\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|rrr|}
\hline
$s$&$K(s)$&$\log(K(s)/K(s+1))$&Absolute change\\
\hline
$2$&$2.245\cdot10^{-3}$&$1.33532429$&$9.9\cdot10^{-10}$\\
$4$&$1.319\cdot10^{-4}$&$1.54380445$&$1.3\cdot10^{-8}$\\
$6$&$5.956\cdot10^{-6}$&$1.55620948$&$1.4\cdot10^{-7}$\\
$8$&$2.649\cdot10^{-7}$&$1.55676996$&$4.2\cdot10^{-8}$\\
$10$&$1.177\cdot10^{-8}$&$1.55679219$&$4.5\cdot10^{-5}$\\
$11$&$2.482\cdot10^{-9}$&$1.55678683$&$2.8\cdot10^{-4}$\\
\hline
\end{tabular}\par\smallskip
\small Table~4. Estimation of the gradient from the reflected fraction.
\end{minipage}\end{center}

The last column compares the estimates on $2$ grids. We use Simpson integration on $0\le\nu\le24$ with $1024$ intervals and on $0\le\nu\le32$ with $3072$ intervals, respectively, with the corresponding changes in the gas calculation used for Figure 3. At delay $8$ the error in the estimate of $G$ is about $0.000026$. The true transform has an exponentially small tail. Eventually the change in resolution matters more than the error of the asymptotic approximation, as the last $2$ rows illustrate.

\section{Recovering the guide}

We now keep the phase of each measured wave. In the regular incident problem the ratios within the right and left pairs are $r$ and $e/d$, respectively. Both are of the form $\varrho=b/a$. We need the phase differences within the pairs as functions of frequency. We can allow an arbitrary time origin for each difference.

Uniqueness for the scattering problem with potential $\lambda$ belongs to the inverse theory of the Zakharov-Shabat system, see for instance Frayer et al. \cite{F}. Here we prove a local estimate directly. It indicates which part of the reflected signal carries the information on a given piece of the guide. Continue data to negative frequencies by complex conjugation and write $\mathcal F^{-1}$ for inverse Fourier transformation with the factor $1/(2\pi)$.

\begin{samepage}
\begin{lem}\label{causal}
For the partial column of Lemma \ref{column} each of $C(p)$ and $\Psi(p)-1$ has a representation
$$\int_0^\infty e^{i\omega t}k(p,t)\,dt,\qquad
 \|k(p,\cdot)\|_1\le e^{\|\lambda\|_1},\quad
 \|k(p,\cdot)\|_\infty\le\|\lambda\|_\infty e^{\|\lambda\|_1}$$
for real $\omega$, with the bounds uniform in $p$.
\end{lem}
\end{samepage}

\begin{proof}
In each nonconstant term of the iterated equation the delay is a sum of disjoint gaps between consecutive points of the ordered integration region. For $C$ the final gap ends at $p$. In both cases the first point occurs with coefficient $-1$. Use the delay as integration variable in place of that point. The $L^1$ bound follows from the full simplex majorant. For the uniform bound take the first factor in the supremum norm, leaving the simplex estimate of one lower degree for the other factors. Summation gives both bounds.
\end{proof}

Compare $2$ potentials vanishing for $p\ge p_*$. With $a_j,b_j,\varrho_j$ their end data let
$$g=\mathcal F^{-1}(a_1a_2(\varrho_1-\varrho_2)),\qquad \Delta\lambda=\lambda_1-\lambda_2$$
using $g$ temporarily for a function of delay. Lemmas~\ref{column} and~\ref{beta} show that this inverse transform is square integrable on the line.

\begin{samepage}
\begin{thm}\label{local}
There is a bounded kernel $K_0(y,t)$, $t\ge0$, such that
$$g(x)=\Delta\lambda(x)+\int_x^{p_*} K_0(y,y-x)\Delta\lambda(y)\,dy$$
for almost all $x\le p_*$, and $g=0$ on $x>p_*$. For $x_0<p_*$ one has
$$\|\Delta\lambda\|_{L^2(x_0,p_*)}
 \le e^{M(p_*-x_0)}\cosh\|\lambda_1\|_1\cosh\|\lambda_2\|_1
 \frac{\|\varrho_1-\varrho_2\|_2}{\sqrt{2\pi}}$$
where $M$ can be chosen in terms of the $L^1$ and supremum norms of the potentials alone.
\end{thm}
\end{samepage}

\begin{proof}
Using the differential equations of the columns, differentiate their determinant with the phase removed. The result is
$$\frac{d}{dp}\left[e^{-i\omega p}(C_1 \Psi_2-\Psi_1 C_2)\right]
=e^{-i\omega p}\Delta\lambda(p)(\Psi_1\Psi_2-C_1C_2)$$
where the derivative of the phase cancels the diagonal terms. The bracket tends to zero at $-\infty$ and at $p_*$ it equals $b_1a_2-a_1b_2$. By Lemma \ref{causal} the final factor on the right is
$$1+\int_0^\infty e^{i\omega t}K_0(p,t)\,dt$$
where $K_0$ is a sum of $2$ kernels and $2$ signed convolutions in $t$. It is uniformly integrable in $t$ and bounded by some $M$ by the lemma and the convolution inequality. Integrate in $p$ and use Fubini with $x=p-t$. The resulting Fourier transform gives the asserted identity.

On $[x_0,p_*]$ the $j$th iterate of the integral operator for $j\ge1$ has kernel bounded by $M^j(y-x)^{j-1}/(j-1)!$ on $x<y$. Its $L^2$ norm as an operator is therefore at most $M^j(p_*-x_0)^j/j!$ by convolution. Sum the inverse series and use Plancherel with the upper bounds on $a_1,a_2$.
\end{proof}

The comparison also works with a restricted time signal. In fact $a_1a_2$ is the transform of a unit mass at $0$ plus an integrable function supported in $(-\infty,0]$, by Lemma \ref{causal}. Its convolution with $\mathcal F^{-1}(\varrho_1-\varrho_2)$ at $x$ uses only values at arguments at least $x$. Consequently the right side of the estimate can use the $L^2(x_0,\infty)$ norm of this inverse transform in place of the full frequency norm divided by $\sqrt{2\pi}$, with the same constants. Indeed the variation of each measure is at most $\cosh\|\lambda_j\|_1$ by summing just the even terms. Equality of the signals there implies equality of the potentials on $[x_0,\infty)$.

\begin{samepage}
\begin{thm}\label{guide}
On any open frequency interval the complex reflection $r$ alone determines $G$. Given the atomic mass and the subsonic end speeds $u_R,c_R$, it also determines $g,J$ and the profile for $X\ge0$. The additional ratio $e/d$ on any open frequency interval determines the remaining profile for $X<0$. Each ratio may be given up to a factor $e^{i\omega t_s}$ for an arbitrary real constant $t_s$. The crossing is at $X=0$ and the potential is determined up to an additive constant.
\end{thm}
\end{samepage}

\begin{proof}
On each side $a,b$ extend analytically across the real axis. For $b$ use Lemma~\ref{beta}. In the even series for $a$ the sum of gaps is at most $p_*-p_1$ for first point $p_1$, so for $|Im\,\omega|\le\eta<G$ the first integration costs at most $\int e^{\eta(p_*-p_1)}|\lambda(p_1)|\,dp_1$. The other integrations retain their factorial bound. Since $|a|\ge1$ on the real axis the ratios are real analytic. Thus exact data extend along that axis. A translation $\lambda(p)\mapsto\lambda(p-t)$ leaves $a$ unchanged and multiplies $b$ by $e^{-i\omega t}$ by the phase equations. Theorem \ref{local} now determines $\lambda_R$ from $r$ and $\lambda_L$ from $e/d$, each up to translation. By Lemma \ref{tails} we have in fixed units
$$G=\lim_{p\to-\infty}\frac{\log|\lambda_R(p)|}{p}$$
since the leading coefficient there is nonzero. This limit is independent of the translation and uses no speed calibration, even for the guides of Theorem \ref{darboux}.

From $M_R=u_R/c_R$ and $\mathcal T(0)=1-|r(0)|^2$, Theorem \ref{filter} gives $j$. At the end we have
$$\frac{\mathcal C(\gamma_R)}{\gamma_R}=\frac{j}{M_R},\qquad
 g=\frac{\hbar c_R}{\mathcal C(\gamma_R)},\qquad J=\frac{mg^2}{\hbar^3}j$$
by the definitions. The first equation has exactly one solution because $nc$ increases from zero to infinity. This fixes the physical scales and the unique $n_h$ with $n_hc_h=J$.

For each arm recover the density and position in the order
$$q(p)=q_h\exp\left(\int_{-\infty}^p\lambda_s(t)\,dt\right),\qquad
 \sqrt{n(p)/c(n(p))}=q(p),\qquad
 X(p)=\int_{-\infty}^p\frac{w(t)z(t)}{z(t)-w(t)}\,dt$$
using $v=-J/n$ for the last step. The middle equation is one-to-one since $\alpha<1$. The last integral converges at $-\infty$ by Lemma \ref{tails}. Translating $\lambda_s$ merely translates the parameter in both $n(p)$ and $X(p)$, leaving $n(X)$ unchanged. Finally Bernoulli gives the potential.
\end{proof}

The speed calibration fixes a genuine freedom. For example take a number $a>0$, multiply $g$ by $a$, $J$ by $a^2$ and set $n_{\rm new}(X)=a n(X/a)$. Then $c,u$ both acquire the factor $a$ at corresponding points, while $q$ is unchanged. The travel differences change at most by translations. All the above ratios up to their allowed phases agree, although the lengths and the speeds have changed.

\section{The outgoing power}

Impose $U_-=0$ far out on the subsonic side. To solve the forced problem start with any regular solution at the crossing. Adding a multiple of $R$ makes the incoming amplitude zero in exactly one way since $T_{22}\ne0$. Continue the solution towards the supersonic end by Lemma \ref{regular} and ordinary integration. There is no further incoming condition there.

There is also a time interpretation of these boundary conditions. Turn on the drive slowly from the remote past by multiplying its complex amplitude by $e^{\eta t}$ for $\eta>0$. This amounts to replacing $\omega$ by $\omega+i\eta$.

\begin{samepage}
\begin{prop}
At each $\eta>0$ the driven system has a unique solution with bounded physical fields at the crossing and decay at the $2$ constant ends. As $\eta\downarrow0$ this solution tends locally smoothly to the regular solution with zero incoming amplitude.
\end{prop}
\end{samepage}

\begin{proof}
The construction of Lemma \ref{regular} still applies because the first diagonal entry of $t^{-\mathsf A_0}$ in that proof now has modulus $t^{\eta/G}$, at most $1$ on the integration interval. For the homogeneous regular solution in the exterior,
$$\frac{d}{dX}(|R_+|^2-|R_-|^2)
 =-2\eta\left(\frac{|R_+|^2}w-\frac{|R_-|^2}z\right)\le0$$
since $w>0>z$. The difference starts at $-1$. In particular $R_-$ never vanishes there. Beyond both the source and the transition, the $-$ component grows exponentially with $X$ unless its coefficient is zero, while the $+$ component decays. A unique multiple of $R$ cancels the growing wave. On the other end both components decay towards $-\infty$.

The cancellation uses division at a fixed exterior point by a number of modulus at least $1$, uniformly up to $\eta=0$. Continuous dependence in the integral equation and in the regular system off zero gives the stated convergence. At real frequency the canceled coefficient is precisely the incoming one.
\end{proof}

In particular we do not choose a contour for continuing a singular homogeneous wave in $X$. The response is obtained with regular fields on the real axis. The slow turn-on limit here is a statement about the complex frequency solutions of the linear system.

The following identity computes the outgoing amplitude by integrating only on the subsonic side. Define
$$\begin{aligned}
 \mathcal L(X)&=\frac{q(X)}{q_h}(R_-(X)-R_+(X))e^{-i\omega b(X)}\\
 b(X)&=\int_0^X\left(\frac1w-\frac1{GY}+\frac1z\right)dY
\end{aligned}$$
where the velocities in the integral are evaluated at $Y$. In particular $\mathcal L$ is smooth at zero and $\mathcal L(0)=1$.

\begin{samepage}
\begin{thm}\label{source}
For a smooth compactly supported drive $F$ the mean outgoing power is
$$P[F]=\frac{m q_h^2}{8}\mathcal T(\omega)
 \left|\int_0^\infty X^{-i\nu}\mathcal L(X)F'(X)\,dX\right|^2$$
where $\nu=\omega/G$. The integral is absolutely convergent at the horizon.
\end{thm}
\end{samepage}

\begin{proof}
The determinant $W=U_+R_--U_-R_+$ obeys
$$W'=i\omega(1/w+1/z)W-\frac q2(R_--R_+)F'$$
by Lemma \ref{modes}. The integrating factor is $X^{-i\nu}e^{-i\omega b(X)}$. Since $W=O(X)$ at zero, the product has limit zero there. At a point beyond the drive and the variable part of the gas we have $W=U_+R_-$. The integrating factor has modulus $1$ and $|R_-|^2=1/\mathcal T(\omega)$. Integration and multiplication of $|U_+|^2$ by $m/2$ prove the formula.
\end{proof}

The derivative on $F$ matters. Moving it onto $X^{-i\nu}$ by ordinary integration by parts would introduce a boundary value which does not exist when $F(0)\ne0$. We keep both terms of the differentiated drive.

For $k>0$ take $F_\sigma(X)=\chi(X)e^{i\sigma kX}$ with $\sigma=\pm1$ and $\chi$ smooth, real and compactly supported. We use $P_\sigma=P[F_\sigma]$. The sign $+$ denotes a pattern traveling towards increasing $X$, against the current. Reversing the pattern keeps the angular frequency positive.

\begin{samepage}
\begin{lem}\label{endpoint}
Put $\lambda=1-i\nu$. For smooth $f$ of compact support on the closed half-line and integer $N\ge1$ we have
$$\int_0^\infty X^{-i\nu} f(X)e^{i\sigma kX}\,dX
=\sum_{r=0}^{N-1}\frac{f^{(r)}(0)}{r!}
 \frac{\Gamma(\lambda+r)e^{i\sigma\pi(\lambda+r)/2}}{k^{\lambda+r}}
 +O(k^{-N-1})$$
as $k\to\infty$, uniformly for $\nu$ in compact real intervals and bounded smooth families with common compact support.
\end{lem}
\end{samepage}

\begin{proof}
Subtract the Taylor polynomial through degree $N-1$ times a smooth cutoff equal to one near zero. For each monomial use the integral with a factor $e^{-\eta X}$ on the whole half-line, giving $\Gamma(\lambda+r)(\eta-i\sigma k)^{-\lambda-r}$. The part removed by the cutoff is $O(k^{-j})$ for arbitrarily large $j$. Indeed integrate by parts $j>r+1$ times against $e^{(i\sigma k-\eta)X}$, so the remaining derivative is integrable uniformly as $\eta\downarrow0$.

For the remainder, the interval $0<X<2/k$ costs $O(k^{-N-1})$. Cut off smoothly at this scale. On the rest integrate $N+2$ times by parts, using the derivative bounds $O(X^{N-j})$ at order $j$ near zero. This costs $O(k^{-N-2}\int_{1/k}^1 X^{-2}\,dX)$ plus $O(k^{-N-2})$ away from zero. These estimates give the stated error.
\end{proof}

The phase in this elementary formula is responsible for a real exponential, since the exponent $\lambda$ has an imaginary part. Its sign is fixed by the direction of the applied pattern.

\section{Reversing the drive}

Write $\chi_0=\chi(0)\ne0$. We distinguish the effect of the envelope from that of the background by putting
$$\mathcal D=\frac{w''(0)}{2G}-l(0)-\frac{\chi'(0)}{\chi_0}$$
in units of inverse length. We use the ratio $\mathcal R(k)=P_-/P_+$ at fixed $\omega$.

\begin{samepage}
\begin{thm}\label{ratio}
With the regularity and incoming conditions of Theorem \ref{source}, put $C=m q_h^2\chi_0^2\mathcal T(\omega)/8$. We have
$$P_\sigma=C\,\frac{\pi\nu e^{\sigma\pi\nu}}{\sinh(\pi\nu)}
 \left(1-\frac{2\sigma\nu \mathcal D}{k}+O(k^{-2})\right)$$
for $\sigma=\pm1$. Moreover
$$\log\mathcal R(k)=-2\pi\nu+\frac{4\nu \mathcal D}{k}+O(k^{-3})$$
with a full expansion after the constant in odd powers of $1/k$. These formulas hold locally uniformly for $\omega>0$.
\end{thm}
\end{samepage}

\begin{proof}
Denote the integral in Theorem \ref{source} by $I_\sigma$ for the drive $F_\sigma$. Its amplitude after removing $X^{-i\nu}e^{i\sigma kX}$ is $i\sigma k \mathcal L\chi+\mathcal L\chi'$. Apply Lemma \ref{endpoint} to both terms. Since $e^{i\sigma\pi\lambda/2}=i\sigma e^{\sigma\pi\nu/2}$ we obtain
$$I_\sigma=-\chi_0\Gamma(\lambda)e^{\sigma\pi\nu/2}k^{i\nu}
 \left[1+\frac{i\sigma}{k}
 \left(\lambda \mathcal L'(0)-i\nu\frac{\chi'(0)}{\chi_0}\right)+O(k^{-2})\right]$$
including the contribution of the derivative of the envelope. By Lemma \ref{regular} and $b'(0)=1/z(0)-w''(0)/(2G^2)$ we have
$$\mathcal L'(0)=l(0)-\frac{l(0)}{1-i\nu}+i\nu\frac{w''(0)}{2G}$$
because the terms involving $1/z(0)$ cancel. Thus the imaginary part of the inner parenthesis is $\nu \mathcal D$. Taking the squared modulus and using $|\Gamma(1-i\nu)|^2=\pi\nu/\sinh(\pi\nu)$ proves the first assertion.

After removing the common factors and $e^{\sigma\pi\nu/2}$ the full amplitude expansion has coefficients independent of $\sigma$ in powers of $i\sigma/k$. Indeed each extra Taylor degree in Lemma \ref{endpoint} contributes one such factor, and the term from $\chi'$ has one extra power from division by $i\sigma k$. The real logarithm of the squared modulus therefore has equal even coefficients for both signs. Subtraction gives the last assertion.
\end{proof}

In particular the limiting powers are $2\pi\nu C/(1-e^{-2\pi\nu})$ and $2\pi\nu C/(e^{2\pi\nu}-1)$, respectively. Their ratio and the contrast formed by dividing the smaller power by the difference give
$$\lim_{k\to\infty}\mathcal R(k)=e^{-2\pi\nu},\qquad
\lim_{k\to\infty}\frac{P_-}{P_+-P_-}=\frac1{e^{2\pi\nu}-1}$$
independently of the exterior transmission. The second expression has the Planck form. It was obtained from an externally driven classical equation. In particular these measurements alone do not establish spontaneous emission.

The result also tells us how to remove the leading error. At a single $k$ one could arrange $\chi'(0)/\chi_0=w''(0)/(2G)-l(0)$, for instance by choosing $\chi$ proportional to $w/(Xq)$ near the crossing. The following alternative requires no knowledge of the gas.

\begin{samepage}
\begin{cor}
For the same envelope at wave numbers $k,2k$, put
$$\mathcal R_2(k)=\frac{\mathcal R(2k)^2}{\mathcal R(k)}$$
using $4$ power readings. Then $\mathcal R_2(k)=e^{-2\pi\nu}(1+O(k^{-3}))$.
\end{cor}
\end{samepage}

\begin{proof}
In $2\log\mathcal R(2k)-\log\mathcal R(k)$ the terms of order $1/k$ cancel. By Theorem~\ref{ratio} each logarithm already has zero coefficient at order $1/k^2$.
\end{proof}

The power ratio tends to $1$ at small frequency, so an absolute error estimate alone can lose the exponent. The following uniform version uses the symmetry of the real drive.

\begin{samepage}
\begin{cor}
For $\chi(0)\ne0$ and each $\nu_0>0$ we have
$$-\frac{\log\mathcal R(k)}{2\pi\omega}=\frac1G\left(1-\frac{2\mathcal D}{\pi k}+O(k^{-3})\right)$$
uniformly on $0<\nu\le\nu_0$ as $k\to\infty$.
\end{cor}
\end{samepage}

\begin{proof}
Extend the frequency parameter to $|\nu|\le\nu_0$. Lemma \ref{regular} gives smooth dependence of $\mathcal L$ through zero. After factoring out $k^{i\nu}$, the expansion in Theorem \ref{ratio} holds also with one $\nu$ derivative. Indeed the differentiated remainder estimate in Lemma \ref{endpoint} costs at most $1+\log k$ from $\log X$ at the lower end and differentiation of $k^{i\nu}$. Expanding one order further absorbs this loss. The normalized amplitudes in brackets are uniformly close to $1$, so taking their logarithmic moduli preserves this estimate.

Changing the sign of $\nu$ and conjugating interchanges the $2$ drives. Thus the log ratio is odd and the remainder after the term in $1/k$ vanishes at $\nu=0$. Its derivative is $O(k^{-3})$, so the remainder is $O(\nu k^{-3})$ by integration. This proves the assertion.
\end{proof}

One can also check whether the signal comes from the sonic point by moving the envelope. If it vanishes in a neighborhood of zero, both powers decay faster than every power of $1/k$ by Lemma \ref{endpoint}. If it has just a finite order zero the situation is different.

\begin{samepage}
\begin{prop}
Suppose $\chi(X)=aX^r+O(X^{r+1})$ at zero, with $a\ne0$ and $r\ge1$ an integer. The $2$ powers are then of order $k^{-2r}$ and their ratio still tends to $e^{-2\pi\nu}$ for each $\nu>0$.
\end{prop}
\end{samepage}

\begin{proof}
The terms from $\chi'$ and $i\sigma k\chi$ in the integral have sum
$$a\,[r-(r-i\nu)]\Gamma(r-i\nu)e^{i\sigma\pi(r-i\nu)/2} k^{-r+i\nu}
 +O(k^{-r-1})$$
by Lemma \ref{endpoint}. The bracket is $i\nu\ne0$. Taking squared moduli gives the result.
\end{proof}

It is instructive to compare the $2$ drives with a different calculation giving the same exponential. Take a homogeneous wave at fixed positive frequency and allow singular physical fields. There is then an extra choice in relating the $2$ sides of the sonic point. For the selection by analyticity and its role in the near horizon modes see Coutant et al. \cite{CF}. The following version uses only smoothness and a local Fourier transform.

\begin{samepage}
\begin{prop}
Consider the homogeneous equations of Lemma \ref{modes} with the first equation multiplied by $w$, in the sense of distributions near zero. There are bounded amplitudes of the form
$$U(X)=aR(X)+\begin{cases}
 b_+ X^{i\nu} H(X)&X>0\\
 b_- |X|^{i\nu} H(X)&X<0
\end{cases}$$
for arbitrary $a,b_+,b_-$, where $H$ is smooth with $H(0)=(1,0)^t$. Let $\psi$ be a smooth cutoff supported near zero and equal to $1$ there. Use the Fourier kernel $e^{-ikX}$. Then
$$\widehat{(\psi U_+)}(-k)=o(k^{-1})\quad(k\to+\infty)
 \quad\Longleftrightarrow\quad b_-=e^{-\pi\nu}b_+$$
with $U_+$ the first component.
\end{prop}
\end{samepage}

\begin{proof}
Substituting $|X|^{i\nu}H$ changes the diagonal residue in Lemma \ref{regular} to $\mathrm{diag}(0,-i\nu)$. The same integral construction gives $H$ on both sides. The second component of the singular term is $O(|X|)$, so its derivative has no jump mass. For the first component use $wU_+'=(wU_+)'-w'U_+$. The product $wU_+$ vanishes at zero and the equation holds distributionally for independent coefficients.

The smooth term has rapidly decaying transform after the cutoff. By Lemma \ref{endpoint} with $\nu$ replaced by $-\nu$ the other terms give
$$i\Gamma(1+i\nu)k^{-1-i\nu}
 \left(e^{-\pi\nu/2}b_+-e^{\pi\nu/2}b_-\right)+O(k^{-2})$$
at frequency $-k$. The coefficient must vanish for the indicated decay and this suffices.
\end{proof}

Thus a condition on the sign of the large wave numbers selects the squared amplitude ratio $e^{-2\pi\nu}$ for these singular modes. The homogeneous equations in this class alone leave the ratio free. In the driven experiment all physical perturbations are regular. The measurable ratio there compares $2$ different forcings at the same detector.

The size of the first correction has a use of its own. Work in physical units, with the atomic mass $m$, the potential coefficients $a_0,a_1$, the angular frequency $\omega$ and the envelope known. No calibration of the absolute power scale is required provided the same scale is used in both directions. Define the data
$$\eta_0=\lim_{k\to\infty}\log\mathcal R(k),\qquad \eta_1=\lim_{k\to\infty}k(\log\mathcal R(k)-\eta_0)$$
with $\mathcal R=P_-/P_+$. Recall $a_0>0$ and take $\chi(0)\ne0$.

\begin{samepage}
\begin{thm}\label{inverse}
The map from $(g,J)$ to $(\eta_0,\eta_1)$ is a real analytic diffeomorphism of the positive quadrant onto the region given by
$$\eta_0<0,\qquad \frac12<\frac{mG^2}{a_0}-1<1,\qquad
 E=\frac{a_1}{2a_0}-\frac{\chi'(0)}{\chi(0)}-\frac{\eta_1}{4\nu}>0$$
where $G=-2\pi\omega/\eta_0$ and $\nu=\omega/G$. The data are independent of the completion of the guide away from the sonic point.
\end{thm}
\end{samepage}

\begin{proof}
Theorem \ref{ratio} gives $\eta_0=-2\pi\omega/G$ and $\eta_1=4\nu \mathcal D$. By Proposition \ref{gradient} we have
$$\alpha_h=\frac{mG^2}{a_0}-1,\qquad
 E=\frac{G}{c_h}\frac{2(1-\alpha_h^2)-\dot\alpha_h}{3(1+\alpha_h)^2}$$
which proves necessity, since $\dot\alpha_h<0$. The sound law determines $\gamma_h$ uniquely and analytically from $\alpha_h$. Thus $\dot\alpha_h=-\gamma_h\partial_\gamma\alpha(\gamma_h)$ is known. The equation for $E$ gives $c_h>0$, and we recover
$$g=\frac{\hbar c_h}{\mathcal C(\gamma_h)},\qquad
 n_h=\frac{mg}{\hbar^2\gamma_h},\qquad J=n_h c_h$$
by scaling. Conversely these formulas realize every pair of data in the stated region. Indeed for any $g,J>0$ there is exactly one $n_h$ with $n_hc_h=J$ by the sound law. At this density the Bernoulli expression has a nondegenerate minimum as a function of $\log n$ by the expansion in Proposition \ref{gradient}. Its signed square root after subtracting the minimum is a local analytic coordinate. Equating it to $X\sqrt{(V(0)-V(X))/X^2}$ gives the smooth crossing with increasing density. This local profile can be continued to constant ends with no other crossing by extending the density on the appropriate sides of $n_h$ and using Bernoulli to define $V$. Both maps are analytic by the explicit formulas and the implicit function theorem.
\end{proof}

For $a_1=\chi'(0)=0$ the condition $E>0$ is simply $\eta_1<0$. Thus the ratio approaches its limit from below in this case. The inverse uses a subleading term, so a fixed error in $\log\mathcal R$ can matter more at large $k$. For example, an estimator for $\eta_1$ is
$$2k(\log\mathcal R(k)-\log\mathcal R(2k))=\eta_1+O(k^{-2})$$
by Theorem \ref{ratio}. An absolute error at most $\delta$ in each logarithm costs at most $4k\delta$. Taking $k$ of order $\delta^{-1/3}$ gives an error $O(\delta^{2/3})$ for fixed guide and frequency. The inverse is locally Lipschitz inside the data region.

For a drive test at the sonic state of Table~3 put $\hbar=m=g=1$ and choose the occupied endpoint $Q(X)=1+X$ on $[-1/2,1]$. Extend it smoothly and monotonically to positive constants outside a larger interval. Take $J=n(1)c(1)$ where these functions have argument $Q$, and define $V$ by Bernoulli. The sonic point is at zero. Use $\nu=1/2$ and
$$\chi(X)=\exp\left(-\frac{8X^2}{1-X^2}\right)\quad (|X|<1)$$
with $\chi=0$ elsewhere. The subsonic calculation only needs $0\le X\le1$ because the common transmission cancels exactly.

The program \texttt{drive.py} computes the regular solution and the integral of Theorem \ref{source} directly for both signs. The sound data give $G\simeq1.56574819$ and $\mathcal D\simeq-1.07846429$. The predicted limits for the last $2$ columns of Table~5 are $e^{-\pi}\simeq0.0432139183$ and $4\nu\mathcal D\simeq-2.15692858$, respectively.

\begin{center}\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|rr|}
\hline
$k$&$\mathcal R(k)$&$k(\log\mathcal R(k)+\pi)$\\
\hline
64&0.041777302&$-2.163805$\\
128&0.042491253&$-2.158641$\\
256&0.042851277&$-2.157356$\\
512&0.043032243&$-2.157035$\\
1024&0.043122988&$-2.156955$\\
\hline
\end{tabular}\par\smallskip
\small Table~5. Driven power ratios for the sonic state of Table~3 at $\omega=G/2$.
\end{minipage}\end{center}

We solve for $Z$, the dressed rapidity and the opposite resolvent column by Gauss-Legendre quadrature as in \cite{III}, using $d\log n/dQ=1/c$ and $dc/dQ=\alpha$. Polynomial division of the interpolated functions removes the apparent singularity in $b'$. We start the regular equation at $10^{-8}$ by its linear Taylor polynomial. For the oscillatory integral put $X=t^6$ and use a composite $24$ point Gauss-Legendre rule. Increasing the dressing order from $40$ to $64$, the interpolation degree from $20$ to $28$ and the panel count from $256$ to $512$, while tightening the differential equation tolerance from $10^{-11}$ to $10^{-13}$, changes the ratios by less than $5\cdot10^{-13}$. These are floating point checks. The values of $k^3(\log\mathcal R_2(k)+\pi)$ at $k=64,128,256,512$ are about $21.15,21.05,21.02,21.01$.

\section{Power and work}

The signed balance in Theorem \ref{three} suggests a way to remove the finite wavelength corrections. We still use the regular driven solution with no incident wave. The extra readings are the $2$ outgoing powers on the left. To compute them we extend $b(X),\mathcal L(X)$ in Theorem \ref{source} smoothly to the whole line by the same formulas. Thus $s_++s_-=G^{-1}\log|X|+b(X)$ on both sides. Define
$$Y(X)=e^{i\omega(s_++s_-)}(\bar R_-(X),\bar R_+(X))^t$$
off zero. By conjugating the homogeneous equations and interchanging the components we see that $Y$ is the solution with phase amplitudes $(1,0)^t$ at the crossing. In particular $Y=|X|^{i\nu}H(X)$ with the smooth column $H$ used in the Fourier test.

\begin{samepage}
\begin{lem}\label{variation}
For a smooth drive of compact support define
$$B_s=-\frac{q_h}2\int_0^{X_s}|X|^{-i\nu} \mathcal L(X) F'(X)\,dX,\qquad
\delta=\frac12\int_{\mathbb R} q(X)\overline{(R_--R_+)}F'(X)\,dX$$
where $X_R=+\infty$, $X_L=-\infty$ in these integrals. The outgoing column satisfies
$$(O,D,N)^t=\mathsf S(0,B_R,B_L)^t+\delta(0,a_L,b_L)^t$$
with $\mathsf S$ acting on the indicated column. The $B_s$ here are effective coefficients at the ends of the forced region.
\end{lem}
\end{samepage}

\begin{proof}
Write $U=B_*Y+h_*R$ on each open half-line. The determinant of the columns $Y,R$ is $e^{i\omega(s_++s_-)}$ because $|R_-|^2-|R_+|^2=1$. Variation of constants gives
$$B_*'=-\frac{q_h}2 |X|^{-i\nu}\mathcal L F',\qquad
 h_*'=-\frac q2\overline{(R_--R_+)}F'$$
and regularity gives $B_*(0)=0$ and common $h_*(0)$. Thus the constant coefficients outside the drive are $(B_R,h_R)$ and $(B_L,h_L)$ with $h_L-h_R=\delta$. The condition at the right fixes $h_R=-\bar b_R B_R/a_R$. Multiplying on the left by $T_L$ proves the formula.
\end{proof}

The crucial point is that the second integral uses the entire line and a smooth multiplier. In the first integral the multiplier is singular, but it has exactly the same smooth factor on the $2$ sides.

\begin{samepage}
\begin{thm}\label{paired}
Take $F_\sigma=\chi e^{i\sigma kX}$ with $\chi$ smooth and real of compact support, $\chi(0)\ne0$. At each fixed $\nu>0$ the outgoing column $V_\sigma=(O_\sigma,D_\sigma,N_\sigma)^t$ satisfies
$$V_\sigma=B_{R\sigma}\mathsf S(0,1,e^{-\sigma\pi\nu})^t+O(k^{-j})$$
for every integer $j\ge1$. Here
$$B_{R\sigma}=\frac{q_h}2\chi(0)\Gamma(1-i\nu)e^{\sigma\pi\nu/2} k^{i\nu}(1+O(k^{-1}))$$
is the exact integral of Lemma \ref{variation} with the indicated leading asymptotic. The remainders are uniform on compact frequency intervals including zero.
\end{thm}
\end{samepage}

\begin{proof}
Integration by parts on the whole line gives $\delta_\sigma=O(k^{-j})$ for every $j$, the single factor $k$ from $F_\sigma'$ costing one extra integration. In $B_{L\sigma}$ put $X=-x$. Because the integral is oriented from the crossing, the derivative and the differential together become the derivative of $\chi(-x)e^{-i\sigma kx}$ times $dx$. Thus the left integral is the right integral with $(\mathcal L,\chi,\sigma)$ replaced by $(\mathcal L(-x),\chi(-x),-\sigma)$.

Apply Lemma \ref{endpoint}. After removing $e^{\sigma\pi\nu/2}k^{i\nu}$ from the right integral, the coefficient of $(i\sigma/k)^r$ is a linear combination of derivatives of $\mathcal L\chi$ of order $r$ and, for $r\ge1$, of $\mathcal L\chi'$ of order $r-1$. Reflection multiplies both by $(-1)^r$, which cancels the change of $(i\sigma)^r$. Every coefficient therefore agrees after removal of the respective exponential and common phase. It follows that
$$B_{L\sigma}-e^{-\sigma\pi\nu}B_{R\sigma}=O(k^{-j})$$
for every $j$. The first coefficient was computed in the proof of Theorem \ref{ratio}. Use Lemma \ref{variation} and boundedness of the transfer matrices on compact frequency intervals.
\end{proof}

Here is a useful interpretation. Put $\rho=e^{-\pi\nu}$, $0<\rho<1$. After division by $B_{R+}\sqrt{1-\rho^2}$ and $B_{R-}\sqrt{1-\rho^2}/\rho$ respectively, the $2$ driven columns agree to all algebraic orders with the images under $\mathsf S$ of
$$\frac{(0,1,\rho)^t}{\sqrt{1-\rho^2}},\qquad
\frac{(0,\rho,1)^t}{\sqrt{1-\rho^2}}$$
respectively. These vectors are orthogonal for the signed form, with squared norms $1,-1$. Together with $(1,0,0)^t$ they form a basis. For example $O_+\bar O_-+D_+\bar D_--N_+\bar N_-=O(k^{-j})$ for every $j$. The regular drives thereby reproduce, on the constant ends beyond the drives, the $2$ singular inputs selected by opposite Fourier signs, up to scale and errors smaller than any inverse power. The fields remain regular inside the forced region.

Phases are unnecessary for the following consequence. Define the signed balance in units of upstream power by
$$Z_\sigma=\frac{|O_\sigma|^2+|D_\sigma|^2-|N_\sigma|^2}{|O_\sigma|^2}$$
when $O_\sigma\ne0$. The minus sign refers to the slower transmitted wave. Relative calibration of the $3$ powers within each experiment is needed, but the overall scale can differ between experiments.

\begin{samepage}
\begin{cor}\label{balance}
At fixed $\nu>0$ and for every $j\ge1$, we have
$$Z_\sigma=H_R(1-e^{-2\sigma\pi\nu})+O(k^{-j}),\qquad
 -\frac{Z_+}{Z_-}=e^{-2\pi\nu}+O(k^{-j})$$
as $k\to\infty$. The second estimate is uniform for $0<\nu\le\nu_0$ with any fixed $\nu_0$. With a separate measurement of the regular reflection power one drive suffices, since
$$1-(1-|r|^2)Z_+=e^{-2\pi\nu}+O(k^{-j})$$
under the same conditions.
\end{cor}
\end{samepage}

\begin{proof}
The first component satisfies $O_\sigma=B_{R\sigma}/a_R$ exactly. Its modulus stays bounded away from zero for all sufficiently large $k$ on the specified interval by Theorem \ref{paired}. Apply the preserved form in Theorem \ref{three} to the main column in Theorem \ref{paired} and divide by $|O_\sigma|^2$. This gives the first identity. The other formulas follow by division at fixed $\nu>0$ and $H_R^{-1}=1-|r|^2$.

For uniformity at zero we check the error before division by $Z_-$. At $\omega=0$ the regular solution satisfies $R_--R_+=q_h/q$. Thus $\mathcal L=1$, both $B_s=q_h F_\sigma(0)/2$ and $\delta_\sigma=0$. The signed balance vanishes exactly. The error in the first identity and its first $\nu$ derivative are $O(k^{-j})$ for every $j$ on $[0,\nu_0]$. Indeed the differentiated endpoint estimate costs at most a logarithm as in the proof of the small frequency formula for $\mathcal R$. The estimates for $\delta$ allow the same differentiation by smooth dependence, and the transfer matrices are analytic near the real axis. Extra factors $\log k$ from the leading phase are absorbed by taking more terms. The error is therefore $O(\nu k^{-j})$. Since $H_R(e^{2\pi\nu}-1)\ge2\pi\nu$, division is uniform as asserted.
\end{proof}

The signed ratio can lose precision at small frequency in the presence of measurement errors. For example if the $3$ individual powers have relative errors at most $\varepsilon<1/2$, the induced error in each $Z_\sigma$ is at most
$$\frac{2\varepsilon}{1-\varepsilon}
 \frac{|D_\sigma|^2+|N_\sigma|^2}{|O_\sigma|^2}$$
by bounding each quotient separately. This is $O(\varepsilon)$ on compact frequency intervals for large $k$. Forming the signed ratio can therefore cost $O(\varepsilon/\nu)$ when $\varepsilon$ is small relative to $\nu$. The cancellation of deterministic corrections and the effect of measurement noise are separate issues.

One can estimate the remainder without truncating an asymptotic series. The relevant quantity is the part of a Fourier transform on the side opposite to the imposed wave number. This estimate also explains the cancellation when the wavelength varies along the guide.

\begin{samepage}
\begin{prop}\label{leak}
For a smooth compactly supported drive $F$ put $f=\mathcal L F'$ with $\mathcal L$ as in Theorem \ref{source}. At $\nu>0$ the effective coefficients of Lemma \ref{variation} obey
$$B_L-e^{-\sigma\pi\nu} B_R=
 \frac{q_h\Gamma(1-i\nu)}{4\pi\nu}
 (e^{\sigma\pi\nu/2}-e^{-3\sigma\pi\nu/2})
 \int_{\sigma\xi<0}|\xi|^{i\nu}\partial_\xi\widehat f(\xi)\,d\xi$$
for either sign $\sigma$. The formula extends continuously to zero frequency.
\end{prop}
\end{samepage}

\begin{proof}
Regularize the integrals on each side by $e^{-\eta|X|}$ with $\eta>0$. Fourier inversion gives the multipliers $\Gamma(1-i\nu)(\eta-i\xi)^{-1+i\nu}$ and $-\Gamma(1-i\nu)(\eta+i\xi)^{-1+i\nu}$ for the right and left oriented integrals, before multiplication by $-q_h/2$. These are $\Gamma(1-i\nu)/\nu$ times the $\xi$ derivatives of $(\eta-i\xi)^{i\nu}$ and $(\eta+i\xi)^{i\nu}$, respectively. Integrate by parts against $\widehat f$. Both undifferentiated powers are bounded by $e^{\pi\nu/2}$ and at $\xi\ne0$ have limits
$$|\xi|^{i\nu}e^{\pi\nu\,{\rm sgn}(\xi)/2},\qquad
 |\xi|^{i\nu}e^{-\pi\nu\,{\rm sgn}(\xi)/2}$$
respectively. Dominated convergence applies. In the indicated difference the terms with $\sigma\xi>0$ cancel exactly. The coefficient on the other half-line is the one stated, with a removable singularity in the prefactor at $\nu=0$.
\end{proof}

For the traveling patterns the differentiated transform is a sum of translates of the Fourier transforms of $-iX\mathcal L\chi'$ and $-iX\mathcal L\chi$, the latter multiplied by $i\sigma k$. This gives a direct bound in terms of ordinary Fourier tails. For instance, suppose the guide is analytic on an interval containing the support of the envelope and the crossing. Assume the envelope belongs to a Gevrey class of order $s>1$, meaning here that $\|\chi^{(j)}\|_\infty\le C A^j(j!)^s$ for all $j$ and some $C,A$.

\begin{samepage}
\begin{cor}\label{gevrey}
Under these assumptions with $\chi(0)\ne0$, for each fixed $\nu>0$ there is $c>0$ such that
$$-\frac{Z_+}{Z_-}=e^{-2\pi\nu}+O\left(\exp(-c k^{1/s})\right)$$
as $k\to\infty$.
\end{cor}
\end{samepage}

\begin{proof}
The regular solution $R$ is analytic at the crossing. Indeed the integral iteration of Lemma \ref{regular} is a contraction also on bounded holomorphic functions in a small disk, by the same norm estimate with real $0<t<1$. Away from zero use the analytic ordinary differential equations. Thus $\mathcal L$ and the multiplier of $F'$ in $\delta$ are real analytic on the interval. Products with $\chi$ or $\chi'$ have the same Gevrey order by the Leibniz rule and analytic derivative bounds. For such a compactly supported product $h$, integration by parts $j$ times gives
$$|\widehat h(\xi)|\le C_1 A_1^j(j!)^s|\xi|^{-j}$$
for $\xi\ne0$. Taking $j$ equal to the integer part of $(|\xi|/(2A_1))^{1/s}$ and using $j!\le j^j$ gives a bound $C_2\exp(-c_2|\xi|^{1/s})$ at large frequency. On $\sigma\xi<0$ one has $|\xi-\sigma k|=k+|\xi|$. Hence the bound in Proposition \ref{leak} and the integral for $\delta$ both give the claimed error, reducing the constant in the exponential to absorb polynomial factors. Use the exact outgoing formula of Lemma \ref{variation} as in Corollary \ref{balance}.
\end{proof}

The comparison also permits a change of the phase of the drive. Suppose $\phi$ is real and smooth on an interval containing $0$ and the support of $\chi$, with $\phi(0)=0$ and $\phi'>0$ there. Put $a=\phi'(0)$ and $b_2=\phi''(0)$. For the drive $\chi(X)e^{i\sigma k\phi(X)}$ the physical wave number at the crossing is $\sigma ka$.

\begin{samepage}
\begin{prop}\label{chirp}
With this drive and $\chi(0)\ne0$, the signed ratio of Corollary \ref{balance} still has error $O(k^{-j})$ for all $j$ at each fixed $\nu>0$. With $\mathcal D$ as in Theorem \ref{ratio}, the upstream powers satisfy
$$\log\frac{P_-}{P_+}=-2\pi\nu+\frac{4\nu}{k}
 \left(\frac{\mathcal D}a+\frac{b_2}{2a^2}\right)+O(k^{-3})$$
as $k\to\infty$.
\end{prop}
\end{samepage}

\begin{proof}
Set $x=\phi(X)$, $X=X(x)$. The differential $F'(X)dX$ transforms exactly to the differential of $\chi(X(x))e^{i\sigma kx}$. The new smooth factor multiplying $|x|^{-i\nu}$ in the oriented integrals is
$$\mathcal L_*(x)=\mathcal L(X(x))\left(\frac{X(x)}x\right)^{-i\nu},\qquad
 \frac{\mathcal L_*'(0)}{\mathcal L_*(0)}=\frac{\mathcal L'(0)}a+\frac{i\nu b_2}{2a^2}$$
because $X(x)/x=1/a-b_2 x/(2a^3)+O(x^2)$. It is common to both sides, so the proof of Theorem \ref{paired} applies and the transformed whole line integral for $\delta$ still decays rapidly. For the upstream formula $|\mathcal L_*(0)|=1$. The imaginary part of $(1-i\nu)\mathcal L_*'(0)/\mathcal L_*(0)$ changes by the indicated extra term $\nu b_2/(2a^2)$ in addition to scaling by $1/a$. The envelope derivative scales by $1/a$ and the odd expansion is unchanged in form.
\end{proof}

In particular the correction seen at a single end contains a contribution from spatial variation of the imposed wave number. The signed ratio eliminates this contribution along with those from the gas and the envelope.

The scaling of the experiment deserves attention. For a fixed microscopic gas it would take the drive outside the acoustic range. There is a second way to realize the same dimensionless problem.

\begin{samepage}
\begin{prop}\label{stretch}
Given a reference guide, replace the static potential and the drive by
$$V_\ell(X)=V(X/\ell),\qquad
 F_{\sigma \ell}(X,t)=\chi(X/\ell)\cos(\sigma kX/\ell-\omega t/\ell)$$
with dimensionless $\ell>0$. Keep the coupling and current. Both outgoing powers are unchanged in the linearized Euler problem, and the sonic gradient is $G/\ell$.
\end{prop}
\end{samepage}

\begin{proof}
The stationary solution is the old one evaluated at $X/\ell$. Substituting $X/\ell,t/\ell$ in the linearized equations multiplies every term by $1/\ell$. The incident and regularity conditions are preserved. The flux in Lemma \ref{modes} has no derivative, so the powers agree.
\end{proof}

For example, take $k=k_0\ell^{1/4}$ for fixed $k_0>0$. The physical wave number $k/\ell$ goes to zero, the number of cycles in a fixed fraction of the stretched envelope tends to infinity and the ratio of frequency to gradient stays fixed. Even the ratio of a quadratic dispersion correction at the imposed wave number to the imposed frequency is of order $k^2/\ell\to0$. This comparison controls only the imposed scales. It does not bound the momenta generated by the response near the sonic point.

For a second drive test at the tube coupling, use the interval $[-1/2,1/2]$, with $Q=1+X$, $J=n(1)c(1)$ and $\nu=1/2$ as in the preceding drive test. Impose $U_-(1/2)=0$ and read the $2$ transmitted modes at $-1/2$. This finite interval version simply stops both transfer matrices at the detectors. Put
$$\chi(X)=\exp\left(-\frac{8X^2}{1/4-X^2}\right)\qquad (|X|<1/2)$$
and extend by zero. The program \texttt{paired.py} evaluates the $2$ integrals from the horizon with their respective orientations. It forms the $3$ outgoing amplitudes before taking squared moduli.

\begin{center}\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|rrr|}
\hline
$k$&$P_-/P_+$&$-Z_+/Z_-$&$|-Z_+/Z_- -e^{-\pi}|$\\
\hline
32&0.040331606&0.043341141929&$1.27\cdot10^{-4}$\\
64&0.041764197&0.043214964064&$1.05\cdot10^{-6}$\\
96&0.042248365&0.043213942175&$2.39\cdot10^{-8}$\\
128&0.042489512&0.043213919224&$9.60\cdot10^{-10}$\\
160&0.042634085&0.043213918286&$2.24\cdot10^{-11}$\\
256&0.042851059&0.043213918264&$<10^{-12}$\\
\hline
\end{tabular}\par\smallskip
\small Table~6. Comparing the upstream powers and the signed balances.
\end{minipage}\end{center}

Increasing the dressing order from $40$ to $64$, the interpolation degree from $24$ to $36$ and the panel count on each side from $256$ to $512$, with the same change in tolerance as for Table~5, changes either ratio by less than $4\cdot10^{-13}$. As a separate check at $k=64$, integrating the forced equations directly from zero and adjusting the regular homogeneous solution to cancel the incident wave gives both signed balances within $2\cdot10^{-10}$ of the integral calculation. The small discrepancy in the last row is near the resolution of this test.

For instance, take $\ell=200$ in Proposition \ref{stretch} and the gas units of Table~3. In both drive tests $k=64$ then means a physical wave number $64/(\ell\ell_g)\simeq1.225\ \mu{\rm m}^{-1}$, with frequency $1.56574819\,v_g/(4\pi\ell\ell_g)\simeq6.67$ Hz. These are conversions of an acoustic calculation.

There is a way to dispense with the left detector altogether. The drive can exchange energy with the moving gas. Its mean work per unit time has a sign, and the density oscillation in the driven region gives this sign. Let $\widehat n_\sigma$ be the complex amplitude of the line density perturbation for $F_\sigma$ in the convention $e^{-i\omega t}$. We work throughout in the frame of the stationary guide.

\begin{samepage}
\begin{thm}\label{work}
In the absence of incident sound put $\mathcal I_\sigma=\int\widehat n_\sigma\overline{F_\sigma}\,dX$. The mean power supplied to the gas by the drive is
$$\mathcal W_\sigma=-\frac{m\omega}2 Im\,\mathcal I_\sigma=P_\sigma Z_\sigma$$
at every frequency for which $P_\sigma>0$. At fixed $\nu>0$, for the drives of Theorem \ref{paired},
$$\mathcal W_\sigma=\sigma\frac{m q_h^2\chi(0)^2\pi\nu}4
\left(1-\frac{2\sigma\nu\mathcal D}k+O(k^{-2})\right)$$
as $k\to\infty$. At a single point $X_R$ in the uniform right end beyond the drive the reading
$$-\frac{Im\, \mathcal I_+}{Im\, \mathcal I_-}
 \frac{|\widehat n_-(X_R)|^2}{|\widehat n_+(X_R)|^2}
 =-\frac{Z_+}{Z_-}=e^{-2\pi\nu}+O(k^{-j})$$
has this accuracy for every $j\ge1$.
\end{thm}
\end{samepage}

\begin{proof}
By Lemma \ref{modes} the integrated power input is $-(m/2)Re\int I\overline{F_\sigma'}\,dX$. Integrate by parts and use $I'=i\omega\widehat n_\sigma$. The crossing contributes no boundary term by regularity. The flux on the right minus the flux on the left is $P_\sigma Z_\sigma$. Multiply Theorem \ref{ratio} by Corollary \ref{balance} and use $\mathcal T H_R=1$. Finally $\widehat n=q(U_+/w-U_-/z)$ and only $U_+$ remains on the right, so $P_\sigma=m w_R^2|\widehat n_\sigma(X_R)|^2/(2q_R^2)$. This proves the reading formula.
\end{proof}

A stable overall gain in each of the $2$ measurements cancels, even when the gains are different. The drive profile must be known, including its phase relative to the measured density. A common phase error $\theta$ multiplying both density amplitudes by $e^{i\theta}$ multiplies the reading by
$$\frac{1+\lambda_+\tan\theta}{1+\lambda_-\tan\theta},\qquad
\lambda_\sigma=\frac{Re\,\mathcal I_\sigma}{Im\,\mathcal I_\sigma}$$
for small $\theta$. In particular the work by itself gives opposite signs and asymptotically equal magnitudes. The right density supplies essential information.

If the guide moves in the laboratory at signed speed $V_s$, putting $X=x_{\rm lab}-V_s t$ gives laboratory angular frequencies $\omega+\sigma kV_s$ and a moving envelope. Reversing the pattern at a common laboratory detuning would generally compare different guide frequencies. The negative work refers to energy in the guide frame.

\section{The signed dispersion}

What happens if the quadratic term in the dispersion becomes comparable to the driving frequency? We can do the calculation exactly for a linear crossing with the momentum dependence frozen at the sonic point. This gives a test of the role of the dispersion and of the choice of detector. We specify the evolution separately, since the local energies do not prescribe it.

In the stretched guide use $X,t$ for position and time divided by $\ell$. In Lemma \ref{modes} retain the first equation with $w=GX$, $q=q_h$ and $l=0$. For $a=U_+/w$ this gives
$$-i\omega a+\partial_X(GXa)=-\frac{q_h}2 F'$$
on the line. The order of multiplication and differentiation comes from the acoustic flux. Let $E(p)$ be the signed rest energy in \cite{III} at the sonic point minus $u_hp$, with momentum positive on the particle side and negative on the hole side. We have
$$E(p)=\beta_h p^2+\gamma_* p^3+O(p^4),\qquad
\beta_h=\frac{1+\alpha_h}{4m Z(Q_h)}>0$$
at the crossing, where $Q_h$ is the occupied endpoint there. We keep the analytic function near zero and take a real smooth extension with compact support on the momentum line. The symbol $GX p+E(p)$ retains the gradient and the full local momentum dependence at $X=0$. The variation in $X$ of the curvature and the coupling to the other acoustic mode are omitted.

For this particular symbol the local action of \cite{III} can be evaluated without a remainder. We use the level $-\varepsilon$ for the action, with $\varepsilon>0$.

\begin{samepage}
\begin{prop}\label{signedaction}
For all small $\varepsilon>0$ the equation $GXp+E(p)=-\varepsilon$ has $2$ local turns $X_1<X_2$. Between them the small root $p_+(X)$ with positive imaginary part satisfies
$$\int_{X_1}^{X_2} Im\,p_+(X)\,dX=\frac{\pi\varepsilon}G$$
independently of the higher terms of $E$.
\end{prop}
\end{samepage}

\begin{proof}
A double root requires $GX=-E'(p)$ and
$$pE'(p)-E(p)=\varepsilon$$
by elimination of $X$. The left side is $\beta_h p^2+O(p^3)$, so its signed square root is a local analytic coordinate. There are exactly $2$ such roots, positive at $X_1$ and negative at $X_2$. Each turn is simple since $Gp\ne0$ and $E''(p)>0$ there. A fixed small circle about $p=0$ encloses exactly $2$ roots counted with multiplicity for small $X,\varepsilon$, by continuity from $X=\varepsilon=0$. They are conjugate between the turns since they are nonreal at $X=0$ and cannot meet inside the interval.

Follow $p_+$ from left to right and return along its conjugate. The resulting loop in $p$ goes from positive to negative through the upper half-plane and back through the lower half-plane, winding once positively about zero. Thus
$$2i\int_{X_1}^{X_2} Im\,p_+(X)\,dX=\oint p\,dX
=-\oint X\,dp=\oint\frac{\varepsilon+E(p)}{Gp}\,dp=\frac{2\pi i\varepsilon}G$$
by the residue at zero. At each turn $p$ itself is a regular parameter for the curve.
\end{proof}

Physical length is $\ell$ times the length in $X$. At $\varepsilon=\hbar\omega/\ell$ the physical action multiplied by $2/\hbar$ is therefore $2\pi\nu$. This identity only concerns the curve in phase space. To compute a response we need the wave equation and the way the source enters it.

The physical momentum associated with a Fourier variable $\xi$ is $\hbar\xi/\ell$. Accordingly define
$$d_\ell(\xi)=\frac{\ell}{\hbar} E(\hbar\xi/\ell),\qquad
\Delta(r)=\frac{E(\hbar r)}{G\hbar r},\qquad
\Phi_\ell(\xi)=\int_0^\xi \Delta(s/\ell)\,ds$$
with $\Delta(0)=0$. Thus $G\xi\Phi_\ell'(\xi)=d_\ell(\xi)$. Use subscripts $o,e$ for the odd and even parts in $\xi$, suppressing $\ell$ when taking these parts. We take $\widehat f(\xi)=\int_{\mathbb R}e^{-iX\xi}f(X)\,dX$ and write $D_X=-i\partial_X$.

We ask how much of the response comes back in the component on which the force acts. The even term in the energy can rotate the response into a second component. If the rotation is nearly constant across a Fourier packet, it has little effect on the sum of the powers. The power in the first component alone can nevertheless be close to zero.

A single equation with an added term $i d_\ell(D_X)a$ would fail to preserve real fields because $d_e\ne0$. Take the conjugate branch as well. With $e_1=(1,0)^t$ put
$$K=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
\mathsf H_\ell(\xi)=\frac{d_o(\xi){\rm id}-i d_e(\xi)K}{\xi}$$
using continuity at zero. For a column $a$ with $2$ entries and flux $W$ we study the equation
$$-i\omega a+W'=-\frac{q_h}2 F'e_1,\qquad
W=GXa+\mathsf H_\ell(D_X)a$$
at fixed $\omega>0$. Indeed $\mathsf H_\ell$ is Hermitian and $\mathsf H_\ell(-\xi)=\overline{\mathsf H_\ell(\xi)}$. Replacing $-i\omega$ by $\partial_t$ therefore gives a real evolution. In the combinations $a_1\pm ia_2$ the extra frequencies are $d_\ell(\xi)$ and $-d_\ell(-\xi)$. At $E=0$ only the first entry is driven.

\begin{samepage}
\begin{lem}\label{signedsolve}
For $F$ smooth of compact support the equation has a unique distributional solution in $L^2(\mathbb R,\mathbb C^2)$. It is the limit in $L^2$ obtained by replacing $\omega$ by $\omega+i\eta$ and letting $\eta\downarrow0$. At every $R\ge0$ we have
$$\|\widehat a\|_{L^2(|\xi|>R)}\le\frac{q_h}{G}\|\widehat{F'}\|_{L^2(|\xi|>R)}$$
independently of the dispersion. The solution is smooth and the limits
$$A^{\pm}[F]=\lim_{X\to\pm\infty}|X|^{-i\nu}W(X)$$
exist at both ends.
\end{lem}
\end{samepage}

\begin{proof}
The equation on the Fourier side is
$$-i\omega\widehat a-G\xi\partial_\xi\widehat a+i\xi \mathsf H_\ell(\xi)\widehat a
=-\frac{q_h}2 i\xi\widehat F e_1$$
by the choice of the flux. Define $S(\xi)=e^{i\Phi_o(\xi)}e^{K\Phi_e(\xi)}$. This is unitary and $GS'=i\mathsf H_\ell S$, since all the matrices commute. Writing $a=S(D_X)b$ removes the last term on the left. The new drive $f=S(D_X)^*(F e_1)$ is a Schwartz function. For $\eta\ge0$ the solution of the reduced equation is
$$b(X)=-\frac{q_h}2\int_0^\infty e^{(i\omega-\eta-G)t}f'(e^{-Gt}X)\,dt$$
as follows by differentiation in $t$. This integrates the drive over past times. Its $L^2$ norm converges by the bound $e^{-(G/2+\eta)t}\|f'\|_2$ on the integrand, which also gives continuity at $\eta=0$. A homogeneous solution on either open half-line is a constant column times $|X|^{-1+i\nu-\eta/G}$, excluded by square integrability at zero. An $L^2$ function supported at zero vanishes. These facts give uniqueness.

On the Fourier side the integrand is $e^{(i\omega-\eta)t}\widehat{f'}(e^{Gt}\xi)$. Restriction to $|\xi|>R$ therefore uses only the drive at $|\xi|>e^{Gt}R$. Integrating the norm bound and using unitarity gives the estimate. The same calculation with a weight $|\xi|^j$ adds a factor $e^{-jGt}$, so $a,b$ have square integrable derivatives of all orders.

At real frequency, changing variables in the integral gives
$$GX b(X)=-\frac{q_h}2 |X|^{i\nu}\int_0^X |Y|^{-i\nu} f'(Y)\,dY$$
on both sides. To recover the limits for $W$, first $\mathsf H_\ell(D_X)a$ tends to zero since its Fourier transform is integrable. Also $X(a-b)$ tends to zero. Indeed $(S-{\rm id})\widehat b$ has an integrable first derivative. The term $S'\widehat b$ is integrable by compact support of $S'$, and for the other term use
$$G\xi\partial_\xi\widehat b=-i\omega\widehat b+\frac{q_h}2\widehat{f'}$$
in distributions. Both terms on the right are integrable by the derivative bounds, and $(S-{\rm id})/\xi$ is smooth and bounded. Fourier inversion and the Riemann-Lebesgue lemma now give the assertion.
\end{proof}

In particular the high momenta in this evolution are controlled directly by the drive. The definition of the flux also gives a balance of work. Multiplying $W'=i\omega a-q_hF'e_1/2$ by $W^*$ and taking real parts gives
$$\frac m2\left(\|A^+[F]\|^2-\|A^-[F]\|^2\right)
=-\frac{mq_h}2 Re\int_{\mathbb R}\overline W_1 F'\,dX$$
by first integrating on $[-R,R]$ and then taking $R\to\infty$ after the real part. Indeed $GX a^*a$ is real pointwise, and the integral of $(\mathsf H_\ell(D_X)a)^*a$ is real by self-adjointness. We use $m\|A^+[F]\|^2/2$ for the outgoing power of this model. It agrees with the acoustic normalization for $E=0$.

\begin{samepage}
\begin{prop}\label{signedformula}
Write $A=A^+[F]$ and $v_\ell(\xi)=e^{-i\Phi_o(\xi)}(\cos\Phi_e(\xi),-\sin\Phi_e(\xi))^t$. Then
$$A=\frac{q_h}2\Gamma(1-i\nu)
\int_{\mathbb R}e^{\pi\nu\,{\rm sgn}(\xi)/2}|\xi|^{i\nu}
v_\ell(\xi)\widehat F(\xi)\,\frac{d\xi}{2\pi}$$
for the drive in Lemma \ref{signedsolve}.
\end{prop}
\end{samepage}

\begin{proof}
The proof of Lemma \ref{signedsolve} gives $A=-(q_h/2)\int_0^\infty X^{-i\nu} f'(X)\,dX$, with $\widehat f=v_\ell\widehat F$. Insert $e^{-\eta X}$ and use Fourier inversion. The integral against $i\xi e^{iX\xi}$ gives
$$i\xi\Gamma(1-i\nu)(\eta-i\xi)^{-1+i\nu}
\ \longrightarrow\ -\Gamma(1-i\nu)e^{\pi\nu\,{\rm sgn}(\xi)/2}|\xi|^{i\nu}$$
at $\xi\ne0$. The left side is bounded independently of $\eta>0$ and $\xi$, so dominated convergence proves the formula.
\end{proof}

For the traveling patterns $F_\sigma=\chi e^{i\sigma kX}$ put $\rho=k/\ell$ and
$$Q_\sigma=\frac m2\|A^+[F_\sigma]\|^2,\qquad
W_\rho(x)=\chi(x-\Delta(\rho))^2+\chi(x-\Delta(-\rho))^2$$
with the same real envelope as in Theorem \ref{ratio}. The displacements in $W_\rho$ are derivatives of the dispersive phase. In particular $W_0(0)=2\chi_0^2>0$.

\begin{samepage}
\begin{thm}\label{signedratio}
Uniformly for $\rho$ in a compact subset of $\{\rho\ge0:W_\rho(0)>0\}$ and $\nu$ in compact positive intervals, we have
$$Q_\sigma=\frac{m q_h^2}{16}\frac{\pi\nu e^{\sigma\pi\nu}}{\sinh(\pi\nu)}
\left(W_\rho(0)+\frac{\sigma\nu}{k}W_\rho'(0)+O(k^{-2})\right)$$
as $k\to\infty$. The logarithmic ratio satisfies
$$\log\frac{Q_-}{Q_+}=-2\pi\nu-\frac{2\nu}{k}\frac{W_\rho'(0)}{W_\rho(0)}+O(k^{-3})$$
with a full expansion after the constant in odd powers of $1/k$ with coefficients depending on $\rho,\nu$. In particular the ratio tends to $e^{-2\pi\nu}$ whenever $k\to\infty$ and $k/\ell\to0$, with no bound required on $k^2/\ell$.
\end{thm}
\end{samepage}

\begin{proof}
Write $A=A^+[F_\sigma]$ and take $A_1+i\sigma\varepsilon A_2$ for $\varepsilon=\pm1$. This relabels the $2$ combinations when the drive reverses. In Proposition \ref{signedformula} the multiplier in this combination is $e^{-i\Psi(\xi)}$ where
$$\Psi=\Phi_o+\sigma\varepsilon\Phi_e,\qquad
\Psi'(\xi)=\Delta(\sigma\varepsilon\xi/\ell)$$
by even and odd decomposition. Set $y=\xi-\sigma k$. The contribution from $|y|>k/2$ is $O(k^{-N})$ for every $N$ since $\widehat\chi$ decreases rapidly. Remove the factor
$$C_\sigma e^{-i\Psi(\sigma k)},\qquad
C_\sigma=\frac{q_h}2\Gamma(1-i\nu)e^{\sigma\pi\nu/2}k^{i\nu}$$
from the combination. With $t=\sigma/k$ the remaining integral on $|y|\le k/2$ is
$$\int_{|y|\le k/2}(1+ty)^{i\nu}
\exp\left(-iy\int_0^1\Delta(\varepsilon\rho(1+sty))\,ds\right)
\widehat\chi(y)\,\frac{dy}{2\pi}$$
by the fundamental theorem of calculus. All dependence on the direction is now in $t$.

Expand in $t$ at zero. On $|ty|\le1/2$ each derivative of the multiplier is bounded by a polynomial in $|y|$ uniformly for the indicated parameters. Taylor's formula therefore integrates to every order, and extending the coefficients to the whole line costs $O(k^{-N})$ for every $N$. Put $x=-\Delta(\varepsilon\rho)$. The first terms are
$$\chi(x)+t\left(\nu\chi'(x)+\frac i2\varepsilon\rho\Delta'(\varepsilon\rho)\chi''(x)\right)+O(t^2)$$
by Fourier inversion. The last term in parentheses is purely imaginary. The sum of the $2$ squared moduli before division by the carrier factors is $2\|A\|^2$. Restoring those factors gives the first assertion. Taking logarithms after removing $e^{\sigma\pi\nu}$ is uniform by the lower bound on $W_\rho(0)$. Subtracting the expansions at $t=-1/k$ and $t=1/k$ cancels every even degree.
\end{proof}

In the limit $\rho\to0$ the correction becomes $-4\nu\chi'(0)/(k\chi_0)+O(\rho^2/k)$ by evenness of $W_\rho$. This recovers the part of Theorem \ref{ratio} due to the envelope. The expansion at each fixed $\rho$ uses only derivatives of $\Delta$ at $\pm\rho$. In particular the extension of $E$ outside the interval of local data has no effect to any order when $\pm\hbar\rho$ stay in its interior.

The total power sums $2$ squared amplitudes. Suppose instead that we detect only the driven entry, with intensity $Q_\sigma^{(1)}=m|A^+[F_\sigma]_1|^2/2$. Write
$$\Delta(r)=a_*r+b_*r^2+O(r^3),\qquad
a_*=\frac{\hbar\beta_h}{G}>0,\qquad b_*=\frac{\hbar^2\gamma_*}{G}$$
near zero. If $\rho\to0$, the proof of Theorem \ref{signedratio} gives
$$\frac{A^+[F_\sigma]_1}{C_\sigma}
=e^{-i\sigma\Phi_o(k)}\left(\chi_0\cos\Phi_e(k)+O(\rho+1/k)\right)$$
as $k\to\infty$. Thus at $k^2/\ell\to s<\infty$ the fraction $Q_\sigma^{(1)}/Q_\sigma$ tends to $\cos^2(a_*s/2)$. In fact $\Phi_e(k)=a_*k\rho/2+O(k\rho^3)$. Where the cosine vanishes, this estimate alone gives no ratio for the first entry.

\begin{samepage}
\begin{prop}\label{signedzero}
Take $\chi_0\ne0$, $\chi'(0)=0$, $\chi''(0)\ne0$ and fix $T>0$. There are sequences with $k\to\infty$, $\rho=k/\ell\to0$, $k\rho^2=T$ and $\Phi_e(k)=\pi(n+1/2)$ for successive large integers $n$. Along them
$$\lim\frac{Q_-^{(1)}}{Q_+^{(1)}}=e^{-2\pi\nu}
\frac{1/4+(\nu-TD_*)^2}{1/4+(\nu+TD_*)^2},\qquad
D_*=\frac{a_*^2\chi'''(0)}{6\chi''(0)}-b_*$$
for the intensity of the first entry.
\end{prop}
\end{samepage}

\begin{proof}
With $k=T/\rho^2$ and $\ell=k/\rho$, the phase $\Phi_e(k)=a_*T/(2\rho)+O(\rho)$ is continuous and tends to infinity at zero. This proves existence by the intermediate value theorem. Denote by $I_\varepsilon$ the combination in the proof of Theorem \ref{signedratio} divided by $C_\sigma e^{-i\Psi(\sigma k)}$. At the chosen phase we have exactly
$$\frac{A^+[F_\sigma]_1}{C_\sigma}
=(-1)^n e^{-i\sigma\Phi_o(k)}(-i\sigma)\frac{I_+-I_-}2$$
by adding the combinations. Write $\chi_j=\chi^{(j)}(0)$. For $x=-\Delta(\varepsilon\rho)$ we have
$$\chi(x)=\chi_0+\frac{a_*^2\chi_2}2\rho^2+
\varepsilon\left(a_*b_*\chi_2-\frac{a_*^3\chi_3}6\right)\rho^3+O(\rho^4)$$
and $\chi'(x)=-\varepsilon a_*\chi_2\rho+O(\rho^2)$. Substitution in the expansion for $I_\varepsilon$ gives
$$(-i\sigma)\frac{I_+-I_-}2=
\frac{a_*\rho\chi_2}k\left(\frac12+i\nu+i\sigma TD_*\right)+O(k^{-2})$$
since $k\rho^2=T$. The leading term has order $k^{-3/2}$ with nonzero real part. Taking squared moduli gives the stated limit.
\end{proof}

For example, one can prescribe $\chi_3$ freely by taking a cubic polynomial near zero times a smooth cutoff. Thus the extra factor can differ from $1$. Both detected intensities in this example tend to zero, while the total powers stay bounded away from zero. The example uses a specific real evolution, a choice of forcing and a choice of measured field. None of these choices follows from the signed dispersion alone. In particular this calculation gives no identification of either entry with the microscopic density response of a Lieb-Liniger gas.

Measuring at both ends for a single drive gives a stronger cancellation. It works even when the detector selects just one entry of the field.

\begin{samepage}
\begin{prop}\label{signedends}
At fixed $\nu>0$ the $2$ amplitudes satisfy
$$A^-[F_\sigma]=e^{-\sigma\pi\nu}A^+[F_\sigma]+O(k^{-N})$$
for every $N$, uniformly in $\ell>0$. In particular for any fixed projection $\Pi$ with $\|\Pi A^+[F_\sigma]\|\ge c k^{-j}$ along a sequence, where $c>0$ and $j$ is fixed, we have
$$\frac{\|\Pi A^-[F_\sigma]\|^2}{\|\Pi A^+[F_\sigma]\|^2}
=e^{-2\sigma\pi\nu}+O(k^{-N})$$
along that sequence for every $N$.
\end{prop}
\end{samepage}

\begin{proof}
Integrating from $0$ to $-\infty$ in the proof of Proposition \ref{signedformula} replaces $i\xi(\eta-i\xi)^{-1+i\nu}$ by $-i\xi(\eta+i\xi)^{-1+i\nu}$. This reverses the sign in the real exponential. On $\sigma\xi>0$ the resulting integrand is exactly $e^{-\sigma\pi\nu}$ times the old one. On $\sigma\xi<0$ both integrals are bounded in norm by a constant times
$$\int_{|y|\ge k} |\widehat\chi(y)|\,dy$$
since $y=\xi-\sigma k$ and $\|v_\ell(\xi)\|=1$. Rapid decrease gives the first assertion. Projecting and dividing by the indicated lower bound costs only a fixed power of $k$.
\end{proof}

Thus even in Proposition \ref{signedzero}, where the first entry has size of order $k^{-3/2}$ at the right end, its comparison between the ends retains the exponential to every order. The loss of the simple ratio there concerns reversal of the drive at one detector.

We test the signed dispersion model with $\hbar=m=g=G=Q_h=1$ and $\nu=1/2$. We use the signed Lieb energy of \cite{III} on $|p|\le1.4$. For rapidity $s$, dress $1,s$ to obtain $Z(s),Y(s)$ by the integral equation of Section 1 with the respective source terms. Invert $p=\int_1^s Z(t)\,dt$ by Newton iteration. The derivatives of the dispersion are then given by
$$E'(p)=\frac{Y(s)}{Z(s)}-c_h,\qquad
 E''(p)=\frac{Y'(s)Z(s)-Y(s)Z'(s)}{Z(s)^3}$$
by the chain rule. The program \texttt{dispersion.py} integrates a Chebyshev approximation of $E''$ twice with zero initial data and divides by $p$ to obtain $\Delta$. This gives $a_*\simeq0.23872549$ and $b_*\simeq0.03465988$. The envelope is
$$\chi(X)=(1+\eta X+X^3)\exp\left(-\frac{8X^2}{1-X^2}\right)\qquad(|X|<1)$$
and zero elsewhere. With $\eta=0.8$ we evaluate the Fourier integral of Proposition \ref{signedformula} and compare the total power ratio with Theorem \ref{signedratio}.

\begin{center}\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|rrr|r|}
\hline
$\rho$&$k=512$&$k=2048$&$k=8192$&$-2\nu W_\rho'(0)/W_\rho(0)$\\
\hline
$0.15$&$-1.5655277$&$-1.5654487$&$-1.5654438$&$-1.5654434$\\
$0.30$&$-1.4468181$&$-1.4467418$&$-1.4467371$&$-1.4467368$\\
$0.60$&$-0.7391571$&$-0.7391119$&$-0.7391090$&$-0.7391088$\\
\hline
\end{tabular}\par\smallskip
\small Table~7. Values of $k(\log(Q_-/Q_+)+2\pi\nu)$ and their predicted limits.
\end{minipage}\end{center}

Now take $\eta=0$, so that $\chi'(0)=0$, $\chi''(0)=-16$ and $\chi'''(0)=6$. Put $T=2$ in Proposition \ref{signedzero}. Solve for $\rho$ with $k=T/\rho^2$ and $\Phi_e(k)=\pi(n+1/2)$. In the integrand use this exact central angle and integrate the phase increments from the center $\sigma k$ to avoid loss of precision. The first entry gives
$$e^{2\pi\nu}\frac{Q_-^{(1)}}{Q_+^{(1)}}\simeq 1.35697722,\quad 1.35608488,\quad 1.35604999$$
for $n=1,7,31$, respectively, with predicted limit $1.35604789$. The last wave number is about $343679$.

For a separate check of Proposition \ref{signedends} we keep the Fourier tail of the opposite sign in the numerical integral. With $\rho=0.05$, $\eta=0.8$ and $k=16,32,64,128$ the maximum over the $2$ drives of
$$\left|e^{2\sigma\pi\nu}\frac{\|A^-[F_\sigma]\|^2}{\|A^+[F_\sigma]\|^2}-1\right|$$
is about $0.0031$, $3.9\cdot10^{-5}$, $3.4\cdot10^{-8}$ and $2.1\cdot10^{-13}$, respectively.

We increased the dressing order from $40$ to $64$, the interpolation degree from $32$ to $48$, the trapezoidal grid size for $\widehat\chi$ from $512$ to $768$ and the Gauss order per panel from $12$ to $20$, extending the cutoff on $|\xi-\sigma k|$ from $240$ to $320$. All the displayed comparisons changed by less than $10^{-8}$ in absolute value. No sampled momentum requires the extension of $E$ outside the specified interval.

\section{Two rubidium guides}

At zero frequency the states in Table~1 determine the gain. At positive frequency we must also specify how the gas passes from one state to the other.

A convenient length is
$$W=\frac{c_h}{G},\qquad x=\frac XW,\qquad \nu=\frac{\omega W}{c_h}$$
so the dimensionless upstream velocity $(c-u)/c_h$ has derivative $1$ in $x$ at zero. The end states leave $W$ free. We use $K$ for the number of radians of the spatial pattern in a length $W$. Thus the imposed wave number in physical units is $K/W$.

Here is one explicit choice. Put $f(t)=\exp(-t^2/(1-t^2))$ for $|t|<1$ and zero otherwise. Define
$$I_f=\int_0^1 f(t)\,dt,\qquad
 A_1=\frac{Q_R-Q_L}2,\qquad A_2=\frac{Q_R+Q_L}2-Q_h$$
using the dimensionless endpoints in Table~1. Write $c_0=c_h/v_g$ for the sonic speed in gas units and take
$$d_0=\frac{A_1(1+\alpha_h)}{I_f c_0},\qquad
 y(x)=\frac1{I_f}\int_0^{x/d_0}f(t)\,dt,\qquad
 Q(X)=Q_h+A_1y(x)+A_2y(x)^2$$
so $d_0\simeq1.57590$. The gas is constant beyond $|X|=d_0 W$. Since $A_1\simeq27.1650$ and $A_2\simeq-4.8861$, we have $A_1>2|A_2|$ and the density increases strictly in the transition. Moreover $d((c-u)/v_g)/dQ=1+\alpha_h$ at the crossing by $dc/dQ=\alpha$ in gas units and $d\log n/dQ=1/c_0$ there. Thus $dQ/dx=c_0/(1+\alpha_h)$ at zero gives precisely the prescribed gradient. We define the static potential by Bernoulli.

First send in a unit wave with the current. Table~8 gives the powers of Theorem \ref{three}. The Lieb-Liniger calculation freezes the transverse width. For the radial law we keep the same Mach profile $M(x)$, using the current $J_i$ of Table~2 for each law. We solve $nc(n)=J_i/M(x)$ and adjust the potential by Bernoulli. Doubling $W$ halves the physical frequencies in each case.

\begin{center}\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.2}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{|r|rrr|rrr|}
\hline
&\multicolumn{3}{c|}{Lieb-Liniger}&\multicolumn{3}{c|}{Radial Gross-Pitaevskii}\\
$\nu$&$|r|^2$&$|d|^2$&$|e|^2$&$|r|^2$&$|d|^2$&$|e|^2$\\
\hline
$0$&$0.0131701$&$1.0416707$&$0.0548409$&$0.0219725$&$1.0533220$&$0.0752945$\\
$0.125$&$0.0127552$&$1.0416780$&$0.0544332$&$0.0212762$&$1.0534647$&$0.0747409$\\
$0.25$&$0.0116036$&$1.0416666$&$0.0532702$&$0.0193426$&$1.0538161$&$0.0731587$\\
$0.5$&$0.0080951$&$1.0412559$&$0.0493511$&$0.0134476$&$1.0543486$&$0.0677962$\\
$1$&$0.0023336$&$1.0376034$&$0.0399369$&$0.0037975$&$1.0509598$&$0.0547573$\\
$2$&$0.0000747$&$1.0266423$&$0.0267170$&$0.0001134$&$1.0362241$&$0.0363375$\\
$4$&$0.0000025$&$1.0145975$&$0.0146001$&$0.0000038$&$1.0196942$&$0.0196981$\\
\hline
\end{tabular}\par\smallskip
\small Table~8. Outgoing powers in the broad guide at the same Mach profile.
\end{minipage}\end{center}

At $\nu=1/2$ the Lieb-Liniger gas reflects $0.810\%$ of the power. The fast wave carries $104.13\%$ of the incident power and the slow one contributes $-4.94\%$. The radial gas reflects $1.345\%$. In both models the gain is the difference $|e|^2-|r|^2$.

Return to the Lieb-Liniger guide. Turn off the incident wave and apply the potential per unit mass
$$F_0\exp\left(-\frac{8x^2}{1-x^2}\right)\cos(\sigma Kx-\omega t)\qquad (|x|<1)$$
and zero outside, with $F_0$ a small amplitude. Take $\nu=1/2$. In the Euler equations the limiting factor is $e^{-\pi}\simeq0.0432139183$. Increasing $K$ improves the asymptotic comparison at fixed $W$, but also increases the momentum imposed on the gas. It is useful to quantify both effects.

For this purpose consider the exact signed dispersion of the uniform sonic gas, in physical units. Here $E(p)$ denotes the signed rest energy minus $c_h p$ on the Lieb branches themselves, with no cutoff. We compare this energy at the imposed momenta with one quantum of the drive,
$$\mathcal E_\pm(W,K)=\frac{E(\pm\hbar K/W)}{\hbar\omega},\qquad
 \omega=\frac{\nu c_h}{W}$$
for $K,\nu>0$. The minus sign uses hole momenta in the range $0\le\hbar K/W\le2\pi\hbar n_h$. This comparison involves only the gas at the crossing.

\begin{samepage}
\begin{prop}\label{lengthscale}
At fixed $K,\nu$ each $\mathcal E_\pm(W,K)$ decreases strictly with $W$ on its domain and tends to zero at infinity. For $K>\nu$ the equations $\mathcal E_\pm=1$ have unique solutions $W_\pm$. At fixed $\nu$ these lengths satisfy
$$W_\pm=\frac{\beta_h\hbar}{\nu c_h}K^2
 \ \pm\frac{\gamma_*}{\beta_h}\hbar K+O(1)$$
as $K\to\infty$, with the coefficients of the signed expansion at zero.
\end{prop}
\end{samepage}

\begin{proof}
Write $p=\hbar K/W>0$. The comparison is $K E(\pm p)/(\nu c_h p)$. The signed energy is strictly convex, since the ratio of dressed rapidity to dressed constant is strictly increasing in rapidity and the derivative of momentum in rapidity is positive \cite{III}. Subtracting $c_h p$ leaves a strictly convex function with zero value and derivative at the origin. Hence $E(\pm p)/p$ increases strictly from zero. On the particle side it is unbounded, since the dressed velocity tends to infinity. At the end of the hole branch it equals $c_h$, since the rest energy there vanishes by oddness of the dressed rapidity. This proves the existence and uniqueness assertions.

At either solution $p\to0$ as $K\to\infty$. The equation is
$$\beta_h p\pm\gamma_*p^2+O(p^3)=\frac{\nu c_h}{K}$$
and inversion at zero followed by $W=\hbar K/p$ gives the formula.
\end{proof}

How many atoms pass the crossing in one period? The answer brings out a cost of using a long guide which is independent of the choice of length units. Write
$$\mathcal N=\frac{2\pi J}{\omega}=\frac{2\pi n_h W}{\nu},\qquad
 D_h=\frac{(1+\alpha_h) Z(Q_h)}2$$
and impose a tolerance $\delta>0$ on both local energy ratios. It is the particle branch that sets the more restrictive condition.

\begin{samepage}
\begin{thm}\label{throughput}
Throughout the common momentum range with $K>0$ we have
$$\mathcal E_-<\frac{D_h K^2}{\nu^2\mathcal N}<\mathcal E_+,\qquad D_h>1$$
for the Lieb-Liniger gas. Fix $K,\nu,\delta>0$ with $K>\nu\delta$. The least throughput $\mathcal N_*$ giving $\mathcal E_\pm\le\delta$ depends on the gas only through $j$. It increases strictly with $j$ and satisfies
$$\mathcal N_*>\frac{D_h K^2}{\nu^2\delta},\qquad
 \lim_{j\downarrow0}\mathcal N_*=\frac{K^2}{\nu^2\delta}$$
with the first bound asymptotically sharp at fixed $j,\nu,\delta$ as $K\to\infty$.
\end{thm}
\end{samepage}

\begin{proof}
Use gas units, drop the sonic subscript and write $d=Z(Q)$. Denote the dressed rapidity by $Y$ and set $U=Y/Z$. The momentum $P$ and signed rest energy $H$ vanish at $s=Q$ and have derivatives $Z,Y$ in rapidity $s$. In these units $E(P)=H-cP$. Write $R_-(s)$ for the resolvent column with source $1/(\pi(1+(s+Q)^2))$ and put
$$b(s)=2cd\,R_-(s)/Z(s),\qquad b(Q)=p_0=(1-\alpha)/2$$
in the notation of \cite{III}. We use Lemmas 1.3 and 4.1 there. They give $Z'<0$ on $s>0$ and $b(s)>p_0$ for $0\le s<Q$, with $b(s)<p_0$ for $s>Q$. The differentiation rules give
$$U'=1-b(s)-(U-c)Z'/Z,\qquad
 E''(P)=U'/Z$$
where the prime on $U,Z$ is in $s$. Since $U$ is increasing and $U(Q)=c$, the curvature exceeds $(1-p_0)/d=2\beta_h$ for $s>Q$ and is smaller for $0\le s<Q$. Evenness of $U'/Z$ covers the rest of the hole interval. Integrate twice from $P=0$ and use $d^2=\pi n/c$ to obtain the strict energy bounds.

Also $d\log d/d\log n=p_0$. The strictly negative derivative of $p_0/\sqrt{nc}$ in \cite{III} gives $dp_0/d\log n<p_0(1-p_0)$. Thus $D_h=(1-p_0)d$ increases strictly from $1$.

For strict ordering at finite $K$, hold $\mathcal N$ fixed. The positive carrier has $P/n=2\pi K/(\nu\mathcal N)$ fixed. Since $dn/dQ=n/c$, the partial derivatives at fixed $s$,
$$\partial_Q P=(P-Y)/c,\qquad \partial_Q H=-cZ$$
from \cite{III} give $ds/dQ=U/c$ along this constraint. The derivative of $H/(cP)$ has the sign of
$$F=(U^2-c^2)Z-(1+\alpha)H,\qquad
 \partial_s F=2UZ(p_0-b(s))-(U-c)^2 Z'$$
by the formula for $U'$. Now $F(Q)=0$ and $\partial_s F>0$ for $s>Q$. Hence $\mathcal E_+=(K/\nu)(H/(cP)-1)$ increases strictly with $Q$, equivalently with $j$. The common domain is $\mathcal N\ge K/\nu$, with $\mathcal E_-=K/\nu$ at equality. Proposition \ref{lengthscale} and the particle bound give a unique threshold at $\mathcal E_+=\delta$ and the strict ordering follows.

Finally $Q\downarrow0$ gives $d\to1$, $c\sim Q\sim\pi n$. For fixed $P/n>0$ we have $0<s-Q\le P$, so $E''\to1$ uniformly on the particle segment by the dressing equations. Thus $\mathcal E_+\to K^2/(\nu^2\mathcal N)$. Bracketing the threshold between any $2$ nearby throughputs on opposite sides of its proposed limit proves convergence. The large $K$ equivalent follows from Proposition \ref{lengthscale} with $\nu$ replaced by $\nu\delta$ in the length equation.
\end{proof}

The count is a flux integrated over one period. It gives a necessary supply for a single pass in a closed sample without replenishment. A circulating gas can count the same atoms more than once. Also $\delta$ specifies a local energy comparison. It gives no error bound on propagation or on the outgoing power.

Compare with the positive Bogoliubov frequency $\sqrt{c_h^2 k^2+\hbar^2 k^4/(4m^2)}$ at $k=K/W$, see \cite{MP}. After subtracting $c_h k$ the leading term is $\hbar^2 k^3/(8m^2 c_h)$. Equating just this term to $\omega$, or using just the quadratic term of the signed Lieb energy, gives respectively
$$W_{\rm B}=\frac{\hbar K^{3/2}}{m c_h\sqrt{8\nu}},\qquad
 W_2=\frac{(1+\alpha_h)\hbar K^2}{4m Z(Q_h)\nu c_h}$$
as separate estimates. For $K=64$ and $\nu=1/2$ the estimates are close. The exact signed energies distinguish the $2$ directions.

\begin{center}\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|rr|}
\hline
Comparison at $K=64$&$W$ in mm&Period in seconds\\
\hline
Bogoliubov cubic term&$0.46794$&$14.71$\\
Lieb quadratic term&$0.48323$&$15.19$\\
Full particle branch&$0.63870$&$20.08$\\
Full signed hole branch&$0.36163$&$11.37$\\
\hline
\end{tabular}\par\smallskip
\small Table~9. Equality of the indicated local frequency scale with the drive frequency.
\end{minipage}\end{center}

The period in Table~9 is $2\pi W/(\nu c_h)$. Making the cubic estimate small relative to $\omega$ at $K=64$ requires $W$ well above $0.47$ mm and periods well above $15$ seconds. For the full signed energies, $\mathcal E_+,\mathcal E_-$ are about $0.572,0.424$ at $W=1$ mm and $0.100,0.094$ at $W=5$ mm. In the latter case one period already takes about $157$ seconds.

For comparison the $140$ Hz experiment of Steinhauer \cite{Ste} shows the condensate over a $120\ \mu{\rm m}$ field in Figure 2 of that paper and reports a horizon width of a few healing lengths of about $2\ \mu{\rm m}$. In the later experiment of Mu\~noz de Nova et al. \cite{Nova} the gas contained about $8000$ atoms with $130$ Hz confinement at the focus. For $W=0.5$ mm here the transition alone spans $1.58$ mm and about $148000$ atoms cross per period. The gradient scale $\hbar G/(2\pi k_B)$ is $0.97$ pK, compared with the Hawking temperature of $1.2$ nK inferred from populations in \cite{Ste}. Neither number measures the temperature of the gas.

There is another way to keep these ratios small. Use fewer oscillations and measure both ends. Fix $W=0.5$ mm, so $G\simeq0.800$ per second and the drive period is about $15.72$ seconds. Figure~4 shows the guide and the local energy ratios.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,line join=round,line cap=round]
\begin{scope}[xshift=0.00cm]
\draw[black!20] (0,0) rectangle (6.24,3.9);
\draw[black!13] (0.34667,3.9) -- (0.34667,0) node[below,black] {$-0.8$};
\draw[black!13] (1.73333,3.9) -- (1.73333,0) node[below,black] {$-0.4$};
\draw[black!13] (3.12000,3.9) -- (3.12000,0) node[below,black] {$0$};
\draw[black!13] (4.50667,3.9) -- (4.50667,0) node[below,black] {$0.4$};
\draw[black!13] (5.89333,3.9) -- (5.89333,0) node[below,black] {$0.8$};
\draw[black!13] (6.24,0.00000) -- (0,0.00000) node[left,black] {$0.2$};
\draw[black!13] (6.24,0.86667) -- (0,0.86667) node[left,black] {$0.4$};
\draw[black!13] (6.24,1.73333) -- (0,1.73333) node[left,black] {$0.6$};
\draw[black!13] (6.24,2.60000) -- (0,2.60000) node[left,black] {$0.8$};
\draw[black!13] (6.24,3.46667) -- (0,3.46667) node[left,black] {$1$};
\node at (3.12,-.72) {$X$ in mm};
\node at (3.12,4.24) {Speed in mm/s};
\draw[black!50,dashed] (3.12,0) -- (3.12,3.9);
\draw[sea,line width=1.1pt] plot coordinates {
(0.00000,0.21667)
(0.02600,0.21667)
(0.05200,0.21667)
(0.07800,0.21667)
(0.10400,0.21667)
(0.13000,0.21667)
(0.15600,0.21667)
(0.18200,0.21667)
(0.20800,0.21667)
(0.23400,0.21667)
(0.26000,0.21667)
(0.28600,0.21667)
(0.31200,0.21667)
(0.33800,0.21667)
(0.36400,0.21667)
(0.39000,0.21667)
(0.41600,0.21667)
(0.44200,0.21667)
(0.46800,0.21667)
(0.49400,0.21667)
(0.52000,0.21667)
(0.54600,0.21667)
(0.57200,0.21668)
(0.59800,0.21670)
(0.62400,0.21676)
(0.65000,0.21686)
(0.67600,0.21703)
(0.70200,0.21729)
(0.72800,0.21767)
(0.75400,0.21818)
(0.78000,0.21885)
(0.80600,0.21968)
(0.83200,0.22071)
(0.85800,0.22193)
(0.88400,0.22337)
(0.91000,0.22503)
(0.93600,0.22691)
(0.96200,0.22902)
(0.98800,0.23138)
(1.01400,0.23397)
(1.04000,0.23680)
(1.06600,0.23986)
(1.09200,0.24317)
(1.11800,0.24671)
(1.14400,0.25049)
(1.17000,0.25449)
(1.19600,0.25872)
(1.22200,0.26318)
(1.24800,0.26785)
(1.27400,0.27274)
(1.30000,0.27783)
(1.32600,0.28313)
(1.35200,0.28862)
(1.37800,0.29431)
(1.40400,0.30018)
(1.43000,0.30624)
(1.45600,0.31247)
(1.48200,0.31887)
(1.50800,0.32543)
(1.53400,0.33216)
(1.56000,0.33903)
(1.58600,0.34606)
(1.61200,0.35322)
(1.63800,0.36053)
(1.66400,0.36796)
(1.69000,0.37552)
(1.71600,0.38321)
(1.74200,0.39100)
(1.76800,0.39891)
(1.79400,0.40693)
(1.82000,0.41504)
(1.84600,0.42325)
(1.87200,0.43155)
(1.89800,0.43994)
(1.92400,0.44842)
(1.95000,0.45696)
(1.97600,0.46559)
(2.00200,0.47428)
(2.02800,0.48304)
(2.05400,0.49185)
(2.08000,0.50073)
(2.10600,0.50966)
(2.13200,0.51863)
(2.15800,0.52766)
(2.18400,0.53672)
(2.21000,0.54582)
(2.23600,0.55496)
(2.26200,0.56413)
(2.28800,0.57333)
(2.31400,0.58255)
(2.34000,0.59179)
(2.36600,0.60105)
(2.39200,0.61033)
(2.41800,0.61962)
(2.44400,0.62891)
(2.47000,0.63822)
(2.49600,0.64752)
(2.52200,0.65683)
(2.54800,0.66614)
(2.57400,0.67544)
(2.60000,0.68474)
(2.62600,0.69402)
(2.65200,0.70330)
(2.67800,0.71255)
(2.70400,0.72180)
(2.73000,0.73102)
(2.75600,0.74022)
(2.78200,0.74940)
(2.80800,0.75856)
(2.83400,0.76768)
(2.86000,0.77678)
(2.88600,0.78584)
(2.91200,0.79487)
(2.93800,0.80387)
(2.96400,0.81283)
(2.99000,0.82175)
(3.01600,0.83062)
(3.04200,0.83946)
(3.06800,0.84825)
(3.09400,0.85699)
(3.12000,0.86569)
(3.14600,0.87434)
(3.17200,0.88293)
(3.19800,0.89148)
(3.22400,0.89997)
(3.25000,0.90841)
(3.27600,0.91678)
(3.30200,0.92510)
(3.32800,0.93337)
(3.35400,0.94157)
(3.38000,0.94970)
(3.40600,0.95778)
(3.43200,0.96579)
(3.45800,0.97373)
(3.48400,0.98161)
(3.51000,0.98942)
(3.53600,0.99716)
(3.56200,1.00483)
(3.58800,1.01243)
(3.61400,1.01995)
(3.64000,1.02741)
(3.66600,1.03478)
(3.69200,1.04209)
(3.71800,1.04931)
(3.74400,1.05646)
(3.77000,1.06353)
(3.79600,1.07052)
(3.82200,1.07743)
(3.84800,1.08425)
(3.87400,1.09100)
(3.90000,1.09766)
(3.92600,1.10424)
(3.95200,1.11074)
(3.97800,1.11715)
(4.00400,1.12347)
(4.03000,1.12970)
(4.05600,1.13585)
(4.08200,1.14191)
(4.10800,1.14788)
(4.13400,1.15375)
(4.16000,1.15954)
(4.18600,1.16524)
(4.21200,1.17084)
(4.23800,1.17635)
(4.26400,1.18176)
(4.29000,1.18708)
(4.31600,1.19230)
(4.34200,1.19743)
(4.36800,1.20246)
(4.39400,1.20739)
(4.42000,1.21222)
(4.44600,1.21695)
(4.47200,1.22159)
(4.49800,1.22612)
(4.52400,1.23054)
(4.55000,1.23487)
(4.57600,1.23909)
(4.60200,1.24320)
(4.62800,1.24722)
(4.65400,1.25112)
(4.68000,1.25492)
(4.70600,1.25860)
(4.73200,1.26218)
(4.75800,1.26565)
(4.78400,1.26901)
(4.81000,1.27225)
(4.83600,1.27539)
(4.86200,1.27841)
(4.88800,1.28131)
(4.91400,1.28410)
(4.94000,1.28677)
(4.96600,1.28933)
(4.99200,1.29177)
(5.01800,1.29408)
(5.04400,1.29628)
(5.07000,1.29836)
(5.09600,1.30032)
(5.12200,1.30216)
(5.14800,1.30388)
(5.17400,1.30548)
(5.20000,1.30695)
(5.22600,1.30831)
(5.25200,1.30955)
(5.27800,1.31067)
(5.30400,1.31168)
(5.33000,1.31258)
(5.35600,1.31336)
(5.38200,1.31404)
(5.40800,1.31462)
(5.43400,1.31510)
(5.46000,1.31550)
(5.48600,1.31581)
(5.51200,1.31605)
(5.53800,1.31623)
(5.56400,1.31635)
(5.59000,1.31643)
(5.61600,1.31648)
(5.64200,1.31651)
(5.66800,1.31652)
(5.69400,1.31652)
(5.72000,1.31652)
(5.74600,1.31652)
(5.77200,1.31652)
(5.79800,1.31652)
(5.82400,1.31652)
(5.85000,1.31652)
(5.87600,1.31652)
(5.90200,1.31652)
(5.92800,1.31652)
(5.95400,1.31652)
(5.98000,1.31652)
(6.00600,1.31652)
(6.03200,1.31652)
(6.05800,1.31652)
(6.08400,1.31652)
(6.11000,1.31652)
(6.13600,1.31652)
(6.16200,1.31652)
(6.18800,1.31652)
(6.21400,1.31652)
(6.24000,1.31652)
};
\draw[sea,line width=1.1pt] (4.55,3.41) -- (5.12,3.41) node[right,black] {$c$};
\draw[berry,dashed,line width=1.1pt] plot coordinates {
(0.00000,3.55333)
(0.02600,3.55333)
(0.05200,3.55333)
(0.07800,3.55333)
(0.10400,3.55333)
(0.13000,3.55333)
(0.15600,3.55333)
(0.18200,3.55333)
(0.20800,3.55333)
(0.23400,3.55333)
(0.26000,3.55333)
(0.28600,3.55333)
(0.31200,3.55333)
(0.33800,3.55333)
(0.36400,3.55333)
(0.39000,3.55333)
(0.41600,3.55333)
(0.44200,3.55333)
(0.46800,3.55333)
(0.49400,3.55333)
(0.52000,3.55333)
(0.54600,3.55331)
(0.57200,3.55324)
(0.59800,3.55304)
(0.62400,3.55260)
(0.65000,3.55177)
(0.67600,3.55038)
(0.70200,3.54824)
(0.72800,3.54519)
(0.75400,3.54105)
(0.78000,3.53566)
(0.80600,3.52890)
(0.83200,3.52064)
(0.85800,3.51080)
(0.88400,3.49931)
(0.91000,3.48611)
(0.93600,3.47117)
(0.96200,3.45448)
(0.98800,3.43604)
(1.01400,3.41588)
(1.04000,3.39401)
(1.06600,3.37048)
(1.09200,3.34535)
(1.11800,3.31868)
(1.14400,3.29052)
(1.17000,3.26095)
(1.19600,3.23006)
(1.22200,3.19791)
(1.24800,3.16460)
(1.27400,3.13020)
(1.30000,3.09480)
(1.32600,3.05849)
(1.35200,3.02134)
(1.37800,2.98345)
(1.40400,2.94489)
(1.43000,2.90574)
(1.45600,2.86609)
(1.48200,2.82600)
(1.50800,2.78555)
(1.53400,2.74481)
(1.56000,2.70384)
(1.58600,2.66270)
(1.61200,2.62146)
(1.63800,2.58018)
(1.66400,2.53890)
(1.69000,2.49767)
(1.71600,2.45655)
(1.74200,2.41557)
(1.76800,2.37478)
(1.79400,2.33422)
(1.82000,2.29392)
(1.84600,2.25391)
(1.87200,2.21422)
(1.89800,2.17488)
(1.92400,2.13592)
(1.95000,2.09735)
(1.97600,2.05920)
(2.00200,2.02148)
(2.02800,1.98421)
(2.05400,1.94741)
(2.08000,1.91109)
(2.10600,1.87525)
(2.13200,1.83991)
(2.15800,1.80508)
(2.18400,1.77075)
(2.21000,1.73695)
(2.23600,1.70366)
(2.26200,1.67090)
(2.28800,1.63866)
(2.31400,1.60695)
(2.34000,1.57577)
(2.36600,1.54511)
(2.39200,1.51497)
(2.41800,1.48536)
(2.44400,1.45627)
(2.47000,1.42770)
(2.49600,1.39964)
(2.52200,1.37209)
(2.54800,1.34504)
(2.57400,1.31850)
(2.60000,1.29244)
(2.62600,1.26688)
(2.65200,1.24180)
(2.67800,1.21720)
(2.70400,1.19307)
(2.73000,1.16940)
(2.75600,1.14620)
(2.78200,1.12344)
(2.80800,1.10113)
(2.83400,1.07926)
(2.86000,1.05782)
(2.88600,1.03681)
(2.91200,1.01621)
(2.93800,0.99603)
(2.96400,0.97625)
(2.99000,0.95687)
(3.01600,0.93788)
(3.04200,0.91927)
(3.06800,0.90104)
(3.09400,0.88318)
(3.12000,0.86569)
(3.14600,0.84856)
(3.17200,0.83177)
(3.19800,0.81533)
(3.22400,0.79923)
(3.25000,0.78347)
(3.27600,0.76803)
(3.30200,0.75291)
(3.32800,0.73810)
(3.35400,0.72361)
(3.38000,0.70941)
(3.40600,0.69552)
(3.43200,0.68191)
(3.45800,0.66860)
(3.48400,0.65556)
(3.51000,0.64280)
(3.53600,0.63031)
(3.56200,0.61809)
(3.58800,0.60612)
(3.61400,0.59442)
(3.64000,0.58296)
(3.66600,0.57175)
(3.69200,0.56079)
(3.71800,0.55006)
(3.74400,0.53957)
(3.77000,0.52930)
(3.79600,0.51926)
(3.82200,0.50944)
(3.84800,0.49984)
(3.87400,0.49046)
(3.90000,0.48128)
(3.92600,0.47231)
(3.95200,0.46355)
(3.97800,0.45498)
(4.00400,0.44661)
(4.03000,0.43843)
(4.05600,0.43045)
(4.08200,0.42265)
(4.10800,0.41503)
(4.13400,0.40759)
(4.16000,0.40034)
(4.18600,0.39326)
(4.21200,0.38635)
(4.23800,0.37961)
(4.26400,0.37304)
(4.29000,0.36664)
(4.31600,0.36040)
(4.34200,0.35432)
(4.36800,0.34840)
(4.39400,0.34264)
(4.42000,0.33703)
(4.44600,0.33158)
(4.47200,0.32628)
(4.49800,0.32113)
(4.52400,0.31613)
(4.55000,0.31127)
(4.57600,0.30656)
(4.60200,0.30199)
(4.62800,0.29757)
(4.65400,0.29329)
(4.68000,0.28915)
(4.70600,0.28515)
(4.73200,0.28128)
(4.75800,0.27756)
(4.78400,0.27397)
(4.81000,0.27051)
(4.83600,0.26719)
(4.86200,0.26401)
(4.88800,0.26096)
(4.91400,0.25804)
(4.94000,0.25525)
(4.96600,0.25260)
(4.99200,0.25008)
(5.01800,0.24769)
(5.04400,0.24542)
(5.07000,0.24329)
(5.09600,0.24129)
(5.12200,0.23941)
(5.14800,0.23767)
(5.17400,0.23604)
(5.20000,0.23455)
(5.22600,0.23318)
(5.25200,0.23192)
(5.27800,0.23079)
(5.30400,0.22978)
(5.33000,0.22888)
(5.35600,0.22809)
(5.38200,0.22741)
(5.40800,0.22683)
(5.43400,0.22635)
(5.46000,0.22595)
(5.48600,0.22564)
(5.51200,0.22540)
(5.53800,0.22522)
(5.56400,0.22510)
(5.59000,0.22502)
(5.61600,0.22497)
(5.64200,0.22495)
(5.66800,0.22493)
(5.69400,0.22493)
(5.72000,0.22493)
(5.74600,0.22493)
(5.77200,0.22493)
(5.79800,0.22493)
(5.82400,0.22493)
(5.85000,0.22493)
(5.87600,0.22493)
(5.90200,0.22493)
(5.92800,0.22493)
(5.95400,0.22493)
(5.98000,0.22493)
(6.00600,0.22493)
(6.03200,0.22493)
(6.05800,0.22493)
(6.08400,0.22493)
(6.11000,0.22493)
(6.13600,0.22493)
(6.16200,0.22493)
(6.18800,0.22493)
(6.21400,0.22493)
(6.24000,0.22493)
};
\draw[berry,dashed,line width=1.1pt] (4.55,2.94) -- (5.12,2.94) node[right,black] {$u$};
\fill[night] (3.12,0.86569) circle (1.7pt);
\end{scope}
\begin{scope}[xshift=7.76cm]
\draw[black!20] (0,0) rectangle (6.24,3.9);
\draw[black!13] (0.00000,3.9) -- (0.00000,0) node[below,black] {$0$};
\draw[black!13] (1.56000,3.9) -- (1.56000,0) node[below,black] {$16$};
\draw[black!13] (3.12000,3.9) -- (3.12000,0) node[below,black] {$32$};
\draw[black!13] (4.68000,3.9) -- (4.68000,0) node[below,black] {$48$};
\draw[black!13] (6.24000,3.9) -- (6.24000,0) node[below,black] {$64$};
\draw[black!13] (6.24,0.00000) -- (0,0.00000) node[left,black] {$0$};
\draw[black!13] (6.24,1.30000) -- (0,1.30000) node[left,black] {$0.5$};
\draw[black!13] (6.24,2.60000) -- (0,2.60000) node[left,black] {$1$};
\draw[black!13] (6.24,3.90000) -- (0,3.90000) node[left,black] {$1.5$};
\node at (3.12,-.72) {$K$};
\node at (3.12,4.24) {$E(\pm\hbar K/W)/(\hbar\omega)$};
\draw[black!55,dashed] (0,2.60) -- (6.24,2.60);
\draw[sea,line width=1.1pt] plot coordinates {
(0.00000,0.00000)
(0.04875,0.00015)
(0.09750,0.00062)
(0.14625,0.00139)
(0.19500,0.00248)
(0.24375,0.00388)
(0.29250,0.00560)
(0.34125,0.00764)
(0.39000,0.01000)
(0.43875,0.01269)
(0.48750,0.01571)
(0.53625,0.01905)
(0.58500,0.02273)
(0.63375,0.02674)
(0.68250,0.03109)
(0.73125,0.03578)
(0.78000,0.04081)
(0.82875,0.04619)
(0.87750,0.05191)
(0.92625,0.05799)
(0.97500,0.06441)
(1.02375,0.07120)
(1.07250,0.07834)
(1.12125,0.08584)
(1.17000,0.09371)
(1.21875,0.10194)
(1.26750,0.11055)
(1.31625,0.11953)
(1.36500,0.12888)
(1.41375,0.13861)
(1.46250,0.14873)
(1.51125,0.15923)
(1.56000,0.17012)
(1.60875,0.18140)
(1.65750,0.19307)
(1.70625,0.20514)
(1.75500,0.21762)
(1.80375,0.23049)
(1.85250,0.24378)
(1.90125,0.25748)
(1.95000,0.27159)
(1.99875,0.28612)
(2.04750,0.30107)
(2.09625,0.31644)
(2.14500,0.33225)
(2.19375,0.34848)
(2.24250,0.36516)
(2.29125,0.38227)
(2.34000,0.39982)
(2.38875,0.41782)
(2.43750,0.43628)
(2.48625,0.45518)
(2.53500,0.47455)
(2.58375,0.49437)
(2.63250,0.51466)
(2.68125,0.53543)
(2.73000,0.55666)
(2.77875,0.57837)
(2.82750,0.60057)
(2.87625,0.62325)
(2.92500,0.64642)
(2.97375,0.67008)
(3.02250,0.69425)
(3.07125,0.71891)
(3.12000,0.74408)
(3.16875,0.76977)
(3.21750,0.79596)
(3.26625,0.82268)
(3.31500,0.84992)
(3.36375,0.87769)
(3.41250,0.90599)
(3.46125,0.93483)
(3.51000,0.96421)
(3.55875,0.99414)
(3.60750,1.02462)
(3.65625,1.05565)
(3.70500,1.08724)
(3.75375,1.11940)
(3.80250,1.15212)
(3.85125,1.18542)
(3.90000,1.21930)
(3.94875,1.25376)
(3.99750,1.28881)
(4.04625,1.32445)
(4.09500,1.36069)
(4.14375,1.39753)
(4.19250,1.43498)
(4.24125,1.47304)
(4.29000,1.51172)
(4.33875,1.55102)
(4.38750,1.59095)
(4.43625,1.63151)
(4.48500,1.67271)
(4.53375,1.71455)
(4.58250,1.75703)
(4.63125,1.80017)
(4.68000,1.84397)
(4.72875,1.88842)
(4.77750,1.93355)
(4.82625,1.97935)
(4.87500,2.02583)
(4.92375,2.07299)
(4.97250,2.12084)
(5.02125,2.16938)
(5.07000,2.21862)
(5.11875,2.26857)
(5.16750,2.31923)
(5.21625,2.37060)
(5.26500,2.42269)
(5.31375,2.47551)
(5.36250,2.52906)
(5.41125,2.58335)
(5.46000,2.63838)
(5.50875,2.69415)
(5.55750,2.75068)
(5.60625,2.80797)
(5.65500,2.86602)
(5.70375,2.92484)
(5.75250,2.98444)
(5.80125,3.04482)
(5.85000,3.10598)
(5.89875,3.16794)
(5.94750,3.23069)
(5.99625,3.29425)
(6.04500,3.35862)
(6.09375,3.42380)
(6.14250,3.48979)
(6.19125,3.55662)
(6.24000,3.62428)
};
\draw[sea,line width=1.1pt] (0.49,3.49) -- (1.06,3.49) node[right,black] {$+$};
\draw[berry,dashed,line width=1.1pt] plot coordinates {
(0.00000,0.00000)
(0.04875,0.00015)
(0.09750,0.00061)
(0.14625,0.00137)
(0.19500,0.00243)
(0.24375,0.00379)
(0.29250,0.00545)
(0.34125,0.00739)
(0.39000,0.00964)
(0.43875,0.01217)
(0.48750,0.01499)
(0.53625,0.01810)
(0.58500,0.02149)
(0.63375,0.02516)
(0.68250,0.02912)
(0.73125,0.03335)
(0.78000,0.03787)
(0.82875,0.04266)
(0.87750,0.04772)
(0.92625,0.05305)
(0.97500,0.05866)
(1.02375,0.06453)
(1.07250,0.07067)
(1.12125,0.07708)
(1.17000,0.08375)
(1.21875,0.09069)
(1.26750,0.09788)
(1.31625,0.10534)
(1.36500,0.11305)
(1.41375,0.12102)
(1.46250,0.12924)
(1.51125,0.13772)
(1.56000,0.14645)
(1.60875,0.15543)
(1.65750,0.16466)
(1.70625,0.17414)
(1.75500,0.18386)
(1.80375,0.19383)
(1.85250,0.20404)
(1.90125,0.21450)
(1.95000,0.22520)
(1.99875,0.23613)
(2.04750,0.24731)
(2.09625,0.25873)
(2.14500,0.27038)
(2.19375,0.28226)
(2.24250,0.29438)
(2.29125,0.30674)
(2.34000,0.31932)
(2.38875,0.33214)
(2.43750,0.34518)
(2.48625,0.35846)
(2.53500,0.37196)
(2.58375,0.38569)
(2.63250,0.39964)
(2.68125,0.41382)
(2.73000,0.42822)
(2.77875,0.44284)
(2.82750,0.45768)
(2.87625,0.47275)
(2.92500,0.48803)
(2.97375,0.50353)
(3.02250,0.51925)
(3.07125,0.53518)
(3.12000,0.55133)
(3.16875,0.56770)
(3.21750,0.58427)
(3.26625,0.60106)
(3.31500,0.61807)
(3.36375,0.63528)
(3.41250,0.65270)
(3.46125,0.67033)
(3.51000,0.68817)
(3.55875,0.70622)
(3.60750,0.72448)
(3.65625,0.74294)
(3.70500,0.76160)
(3.75375,0.78047)
(3.80250,0.79955)
(3.85125,0.81882)
(3.90000,0.83830)
(3.94875,0.85798)
(3.99750,0.87786)
(4.04625,0.89794)
(4.09500,0.91822)
(4.14375,0.93870)
(4.19250,0.95937)
(4.24125,0.98025)
(4.29000,1.00131)
(4.33875,1.02258)
(4.38750,1.04404)
(4.43625,1.06569)
(4.48500,1.08753)
(4.53375,1.10957)
(4.58250,1.13180)
(4.63125,1.15423)
(4.68000,1.17684)
(4.72875,1.19964)
(4.77750,1.22264)
(4.82625,1.24582)
(4.87500,1.26919)
(4.92375,1.29275)
(4.97250,1.31650)
(5.02125,1.34043)
(5.07000,1.36455)
(5.11875,1.38886)
(5.16750,1.41335)
(5.21625,1.43802)
(5.26500,1.46288)
(5.31375,1.48792)
(5.36250,1.51315)
(5.41125,1.53855)
(5.46000,1.56414)
(5.50875,1.58991)
(5.55750,1.61586)
(5.60625,1.64199)
(5.65500,1.66831)
(5.70375,1.69480)
(5.75250,1.72146)
(5.80125,1.74831)
(5.85000,1.77534)
(5.89875,1.80254)
(5.94750,1.82992)
(5.99625,1.85747)
(6.04500,1.88520)
(6.09375,1.91311)
(6.14250,1.94119)
(6.19125,1.96944)
(6.24000,1.99787)
};
\draw[berry,dashed,line width=1.1pt] (0.49,3.01) -- (1.06,3.01) node[right,black] {$-$};
\end{scope}
\end{tikzpicture}
\par\smallskip
\small Figure~4. Rubidium speeds and local energy ratios at a fixed gradient length of $0.5$ mm. The horizontal dashed line on the right marks equality with $\hbar\omega$.
\end{minipage}\end{center}

Table~10 compares the $2$ Euler readings at each $K$ with the independent local energy calculation. The last $2$ columns use the prescribed carrier wave number. They contain no information on momentum redistribution by the drive.

\begin{center}\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|rr|rr|}
\hline
$K$&$P_-/P_+$&$-Z_+/Z_-$&$\mathcal E_+$&$\mathcal E_-$\\
\hline
$8$&$0.03522406$&$0.04093013$&$0.01570$&$0.01456$\\
$12$&$0.03779433$&$0.04295924$&$0.03604$&$0.03221$\\
$16$&$0.03952903$&$0.04334031$&$0.06543$&$0.05633$\\
$20$&$0.04021708$&$0.04317506$&$0.10446$&$0.08661$\\
$24$&$0.04075649$&$0.04322554$&$0.15378$&$0.12282$\\
$32$&$0.04137119$&$0.04321513$&$0.28619$&$0.21205$\\
$48$&$0.04198472$&$0.04321395$&$0.70922$&$0.45263$\\
$64$&$0.04229099$&$0.04321392$&$1.39395$&$0.76841$\\
\hline
\end{tabular}\par\smallskip
\small Table~10. Reversing the force at $\nu=1/2$ in the guide of Figure~4.
\end{minipage}\end{center}

At $K=16$ the signed comparison is within $0.30\%$ of $e^{-\pi}$ and the upstream comparison differs by about $8.5\%$. Both local energy ratios are below $0.07$. At $K=64$ the Euler signed comparison is exceptionally accurate, while the particle energy correction exceeds the drive energy. Minimizing the error in an acoustic formula alone would favor the latter setting. The $2$ local energy comparisons give a reason to investigate the former.

In \texttt{guide.py} we interpolate the gas data in $Q$ and integrate $d(c-u)/dQ$ in natural units from $Q_h$ to enforce the exact sonic zero. We solve the homogeneous and forced equations of Lemma \ref{modes} by direct integration on both sides. For the forced solution we start with zero data for $U$ at the crossing and add the same multiple of the regular solution on both sides to cancel the incident wave. We use the linear Taylor data at the starting points. Increasing the dressing order from $1536$ to $2048$, the interpolation degree from $18$ to $26$, reducing the starting distance in $x$ from $10^{-8}$ to $10^{-10}$ and tightening the relative tolerance from $10^{-10}$ to $2\cdot10^{-12}$ changes the Lieb-Liniger powers in Table~8 by less than $2\cdot10^{-11}$ and both power ratios of Table~10 by less than $3\cdot10^{-10}$.

For the comparison in Table~8, \texttt{matched.py} integrates $d\log(nc/J)/dQ$ from $Q_h$ in the Lieb-Liniger gas. We interpolate the radial speed as a function of $-\log M$ and solve the same wave equations. With the same refinements and $18$ then $30$ Laguerre modes, the powers change by less than $2\cdot10^{-11}$.

In \texttt{rubidium.py} we integrate the dressed columns using the arctangent primitive of the kernel, then invert the momentum or the ratio of energy to momentum. The change between the $2$ dressing orders is below $10^{-8}$ in relative value for the lengths and the local energy ratios. The program \texttt{profile.py} produces Figure~4. These are floating point checks of a stationary model. The chosen smooth profile, transverse approximation and applied potential are assumptions. In particular Table~9 gives scales at the imposed wave number, with no claim of an experimental lower bound on length or duration.

Measuring both ends has a price. The $3$ power channels need a relative calibration. We can put a number on this requirement without assigning an error distribution to the detectors. Denote the positive power readings before calibration errors by
$$P_\sigma=|O_\sigma|^2,\qquad P_\sigma^{\rm f}=|D_\sigma|^2,\qquad P_\sigma^{\rm s}=|N_\sigma|^2$$
in units suppressing the common factor $m/2$ within each run. Write $T_\sigma=P_\sigma+P_\sigma^{\rm f}-P_\sigma^{\rm s}$ and suppose that $P_\pm>0$ and $T_+>0>T_-$. Put
$$A_\sigma=\frac{P_\sigma+P_\sigma^{\rm f}+P_\sigma^{\rm s}}{|T_\sigma|},\qquad
 b=-\frac{Z_+}{Z_-}=-\frac{T_+P_-}{T_-P_+}$$
so $A_\sigma$ measures the cancellation in each signed sum.

\begin{samepage}
\begin{prop}\label{accuracy}
Multiply the $3$ channel powers by arbitrary factors in $[1-\delta,1+\delta]$, fixed across runs for each channel. If $\delta\max(A_+,A_-)<1$, the exact range of the resulting reading $\widehat b$ is
$$b\,\frac{1-\delta A_+}{1+\delta A_-}\ \le\ \widehat b\ \le\
 b\,\frac{1+\delta A_+}{1-\delta A_-}$$
even if the overall power unit changes between runs.
\end{prop}
\end{samepage}

\begin{proof}
The overall units cancel separately in $Z_+$ and $Z_-$. The factor multiplying $P_\sigma$ cancels in $P_-/P_+$. The changes in $T_\sigma$ are at most $\delta A_\sigma|T_\sigma|$, so the signs are preserved. Raising the first $2$ gains to $1+\delta$ and lowering the last to $1-\delta$ increases both $T_\sigma$ by the full amounts simultaneously. This gives the upper endpoint since $T_-<0$. Reversing the choices gives the lower endpoint, and continuity gives all intermediate values.
\end{proof}

For a desired interval $[l_0,h_0]$ with $0<l_0\le b\le h_0$, the largest allowed error is therefore
$$\delta_*=\min\left(\frac{b-l_0}{bA_++l_0 A_-},\frac{h_0-b}{bA_++h_0 A_-}\right)$$
by solving the $2$ inequalities. Take $l_0=0.99e^{-\pi}$ and $h_0=1.01e^{-\pi}$. At $K=16$ the computed values are $A_+\simeq1.11232$ and $A_-\simeq1.21097$, giving $\delta_*\simeq0.003025$. With $\delta=0.003$ the range is about $[0.04303933,0.04364349]$. The values of $\delta_*$ at $K=12,20,64$ are about $0.001783,0.003939,0.004282$, respectively. At $K=8$ even the exact Euler reading is outside the interval.

Thus at $K=16$ a fixed calibration error of $0.3\%$ per channel leaves the signed reading within $1\%$ of the target in this calculation. This statement concerns the choice of finite wave number and the relative power calibration. It makes no allowance for drift between runs, uncertainty in $G$ or the error of the Euler description. In particular the energy ratios in Table~10 are not bounds on the error in a power measurement.

One can also ask how precisely the gradient must be known to set the target. At fixed $\omega$ a relative shift $\varepsilon$ in $G$ gives
$$\frac{\exp(-2\pi\omega/(G(1+\varepsilon)))}{\exp(-2\pi\omega/G)}
=\exp\left(\frac{2\pi\nu\varepsilon}{1+\varepsilon}\right)$$
at the nominal $\nu$. For $\nu=1/2$ a shift of $0.3\%$ in $G$ alone moves the target by about $0.94\%$. A comparison at this precision needs an independent estimate of the gradient.

Can one resolve the $2$ powers on the left in a density image? On a uniform segment of length $L$ the complex density amplitude is a sum of exponentials with wave numbers $\omega/w_L,\omega/z_L$. With uniform sampling in the continuum, the normalized columns have a Gram matrix with diagonal $1$ and off-diagonal modulus $s=|\sin a/a|$, where $a=L|\omega/w_L-\omega/z_L|/2$. Thus the condition number for fitting the amplitudes and the first orthogonal length are
$$\sqrt{\frac{1+s}{1-s}},\qquad L_0=\frac{\pi c_L(M_L^2-1)}{\omega}$$
respectively. For $W=500\ \mu{\rm m}$ in Table~1 and $W=100\ \mu{\rm m}$ in Table~3 at $\nu=1/2$, the lengths $L_0$ are $30.74$ and $5.84$ mm. A hypothetical $100\ \mu{\rm m}$ uniform segment gives condition numbers about $339$ and $64$. This is a difficulty with a density fit. Measuring the velocity as well separates the modes locally.

The work measurement of Theorem \ref{work} avoids this fit. Use the same rule for $Q(X)$ with the states in Table~3, giving $d_0\simeq1.55345$ and a monotone transition. In Table~11 we give the work per unit time in units $m q_h^2 F_0^2/2$. The column $b$ uses only the density in the drive and on the right. The last columns give the length in micrometers and throughput from Theorem \ref{throughput} for $\delta=0.1$. The Euler columns are independent of $W$ at fixed $K,\nu$.

\begin{center}\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|rrr|rr|}
\hline
Guide&$K$&$\mathcal W_+$&$\mathcal W_-$&$b$&$W_*$&$\mathcal N_*$\\
\hline
$140$ Hz&$8$&$0.72962$&$-0.62790$&$0.040930$&$95.0$&$28106$\\
&$12$&$0.80992$&$-0.71254$&$0.042959$&$199.1$&$58893$\\
&$16$&$0.80966$&$-0.73846$&$0.043340$&$340.7$&$100808$\\
\hline
$42$ kHz&$8$&$0.72429$&$-0.63162$&$0.041317$&$118.2$&$3295$\\
&$12$&$0.80543$&$-0.71610$&$0.042948$&$265.7$&$7407$\\
&$16$&$0.80654$&$-0.74116$&$0.043337$&$472.1$&$13162$\\
\hline
\end{tabular}\par\smallskip
\small Table~11. Work in the guide frame and cost of a local dispersion tolerance.
\end{minipage}\end{center}

In \texttt{work.py} we evaluate $\widehat n=q(U_+/w-U_-/z)$ on the $2$ halves of the drive. With $320$ Gauss nodes per half the work agrees with the independent difference of end fluxes within $2\cdot10^{-12}$ in the displayed units. With $160$ nodes and the coarser wave and gas solves the work and ratios change by less than $10^{-9}$. The thresholds come from \texttt{tube.py} by solving the particle equation for $\mathcal E_+=0.1$. At $K=12$ the tube gives a relative deviation of $0.62\%$ from $e^{-\pi}$ and costs about $7407$ atoms per period of $1.76$ seconds at the threshold. In particular a shorter period in the tube can require a longer guide.

The drive must also remain weak. Using $U_+'(0)$ from the forced equation and $U_-(0)$ from the no incidence condition gives the exact linear response
$$\frac{\widehat n_\sigma(0)}{n_h}=\frac{F_0}{c_h^2}
\left(\frac{Wl(0) a_\sigma-i\sigma K/2}{1-i\nu}+\frac{a_\sigma}2\right),
\qquad a_\sigma=\frac{U_-(0)}{q_h F_0}$$
at the crossing. Setting the larger of the $2$ moduli to $0.01$ gives $mF_0/h\simeq0.048$ Hz at $K=16$ in the broad guide and $1.42$ Hz at $K=12$ in the tube. These are local amplitude scales. They do not control the nonlinear response elsewhere.

Phase calibration matters even when the gain cancels. In the broad guide at $K=16$, $\lambda_+\simeq0.027$ and $\lambda_-\simeq-0.339$ in Theorem \ref{work}. A $0.001$ radian phase shift moves $b$ from $0.0433403$ to $0.0433562$. A frame error can be much larger. At the step speed $0.18$ mm/s of \cite{Ste} and $W=0.5$ mm the magnitude of the carrier frequency shift is $5.76$ per second in angular units, compared with $\omega\simeq0.400$ per second.

For comparison take $K=8$ and $W=100\ \mu{\rm m}$ in the tube. The period is $0.663$ seconds and the local ratios are $0.1182,0.1175$. The carrier $0.08\ \mu{\rm m}^{-1}$ and frequency $1.51$ Hz are far from the Bragg grating of \cite{Fab}, with wave number $7.3\pm0.2\ \mu{\rm m}^{-1}$ and a $3$ ms pulse. In a separate experiment Palzer et al. \cite{Pal} reported about $50$ atoms per central tube. The throughput in Table~11 is per tube. Averaging over tubes cannot supply the missing atoms.

Finally the axial scales $mc^2/k_B$ at $L,h,R$ are about $0.65,1.67,2.65$ nK for Table~1 and $13.2,37.5,61.6$ nK for Table~3. The zero temperature calculation calls for a gas cold compared with the relevant local scales, especially on the dilute side. Freezing the transverse motion alone does not ensure this. The array in \cite{Fab} had reduced temperature $2mk_BT/(\hbar n)^2$ of order $1$. A quantitative comparison needs a finite temperature response and the distribution of line densities.

At $\nu=1/2$ the change of sound law in Table~8 raises the reflected power by $66\%$. For the reversed drive at $K=16$ the work reading $b$ changes from $0.04334031$ to $0.04334467$, a relative shift of $0.010\%$. Both readings still exceed $e^{-\pi}$ by about $0.3\%$.

With $M_R$ known, reflection can therefore test the sound law. For either law Theorem \ref{work} gives $b\to e^{-2\pi\omega/G}$ as $K\to\infty$ in the Euler model. For each law the smooth factor in the drive integral is the same on both sides of the crossing. This gives a way to measure $G$, subject to the constraints on flux and duration illustrated in Table~11.

How accurately does the microscopic gas reproduce this limit? Even with the drive scales separated, the Euler result concerns a regular solution with a prescribed incoming condition. The local dispersion and density spectrum alone do not give a propagator through the crossing.

\begin{samepage}
\begin{question}
For a specified stationary incoming state of the inhomogeneous Lieb-Liniger gas, does the retarded density response to the $2$ stretched drives have the upstream power ratio $e^{-2\pi\omega/G}$ when $\ell\to\infty$ at fixed $k,\omega$, followed by $k\to\infty$?
\end{question}
\end{samepage}

This question concerns the response to a drive. To decide whether the gas emits spontaneously we also need correlations measured with the drive switched off.

\Needspace{10\baselineskip}
\phantomsection
\end{document}